\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathrsfs,mathtools,microtype,booktabs,array,hyperref}
\usepackage[margin=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{needspace}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage{hyperref}
\usepackage[nameinlink,capitalise,noabbrev]{cleveref}

\hypersetup{
  hypertexnames=false,
  hidelinks,
  pdfauthor={Haoyu Sun},
  pdftitle={Phase-Labeled Doubles and Disjoint Handleslide Cubes with Complete Markings}
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{headlinetheorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\crefname{equation}{equation}{equations}
\Crefname{equation}{Equation}{Equations}
\crefname{headlinetheorem}{theorem}{theorems}
\Crefname{headlinetheorem}{Theorem}{Theorems}

\setlist[enumerate]{itemsep=0.35ex,topsep=0.6ex}
\setlist[itemize]{itemsep=0.35ex,topsep=0.6ex}

\hypersetup{
	colorlinks = true,
	linkcolor  = blue,
	citecolor  = blue,
	urlcolor   = blue
}

\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}

\title[{\protect\parbox{0.9\textwidth}{\protect\centering Phase-Labeled Doubles and Disjoint Handleslide Cubes with Complete Markings}}]{Phase-Labeled Doubles and Disjoint Handleslide Cubes with Complete Markings}
\author{Hao-Yu Sun}
\address{Weinberg Institute, The University of Texas at Austin, 2515 Speedway, C1600, Austin, Texas 78712, USA}
\address{SpaceXAI, USA}
\email{hkdavidsun@utexas.edu}
\date{25 August 2026}

\hypersetup{pdfkeywords={marked cobordism, handleslide, Walker weight, phase double, disjoint coherence cube}}

\begin{document}

\begin{abstract}
We prove two exact coherence results for marked handles in Walker's extended cobordism category.  At fixed disjoint sites, a matching pair of forward and
reverse phases contributes one local \(S^1\times S^2\) summand, whereas a
mismatch contributes an identity cylinder.  Thus the resulting double depends
only on the total Walker weight and the number of phase matches, not on the
orders of attachment.  For positive handleslides supported in pairwise-disjoint
protected sectors, we construct the complete marked Boolean cube and prove
that every two-face commutes with weight zero; consequently every finite route
has the same composite and the endpoint identities telescope.  An optional
odd-prime \(\mathrm{SO}(3)\)-TQFT corollary evaluates the fixed-site double as
\(\kappa_p^N(D_p^{\mathrm{GM}})^b\) times the identity.  Overlapping slides and
their pentagon are treated by a separate companion theorem.
\end{abstract}

\maketitle

\section{Main results}
\label{common:sec-main-results}

This paper studies two operations on marked handles.  First, what is
the composite of forward and reverse attachments when several marked sites
are present?  Second, what extra work is needed when the marking itself
changes along a disjoint handleslide cube with complete markings? We call the composite of forward and reverse attachments a \textit{mixed double}, allowing their phase labels to be chosen independently. The first question is local and fixed-site; the second concerns the vertices of the cube and requires supplied protected slide sectors.

Classical cut-system and Heegaard-diagram complexes already contain square
and pentagon relation cells for handleslides
\cite{HatcherThurston1980,JuhaszThurstonZemke2021}.  The claims here are
therefore limited to the printed refinement: supplied pairwise-disjoint
protected sectors, complete endpoint markings, actual supported maps, a
common Walker Lagrangian, and literal equalities with the declared weights.
No priority claim is made for a square or order relation after those
qualifiers are dropped.  In the case without distinguished disks, Qin's
sutured compression-body complex likewise uses isotopy classes of
cut-systems and triangle, square, and pentagon relations to prove simple
connectivity
\cite[Theorem~1.1, Definition~2.5, and Section~4, especially Definition~4.2]{Qin2025}.  Our disjoint cube instead
keeps the specified complete marking and selected smooth representatives;
it does not supply the full move-complex conclusion.

At fixed sites, the
Boolean coordinate records which handles have been attached, and different
orders are histories with common endpoints in one pulled-back chart.  In the
slide layer, every Boolean coordinate records a completed change of marking;
the source and target rows of later edges therefore depend on the current
vertex.  Commutation on homology alone does not identify the corresponding
Walker morphisms, because endpoint Lagrangians and ordered Maslov corrections
must also agree.

Our fixed-site calculation begins locally.  We retain the actual supported
half-turn and separating-disk twist, calculate the four weighted same-site
composites, and prove every heterogeneous interchange before passing to
order-independent histories.  An independently constructed simultaneous
trace then identifies the topology of the mixed double without retaining an
artificial decomposition in the output.  This yields
\cref{fixed:thm-main-package}.

\begin{headlinetheorem}[Fixed-site phase double]
\label{fixed:thm-conceptual-double}
A matching forward/reverse phase leaves
one local \(S^1\times S^2\) factor, while a mismatching phase leaves an
identity cylinder; the global mixed double is the product of these local
contributions, with the Walker weight carried separately by the
identity-cylinder part.
\end{headlinetheorem}

For the moving layer, one fully specified two-site positive-slide
representative is imported from the companion pentagon theorem
\cite[Theorem~2.2 and Appendix~F]{CompleteMarkedPentagons2026}.  Here a
protected sector is a specified genus-two
neighborhood containing the complete labelled local data for one slide
direction and meeting its complement along a collared interface disk.  The
complete marking includes the oriented curves, framings, collars, and cut-face
data needed by the local representative.  We prove the additional statements
needed to place disjoint copies into those sectors:
compatibility of all completed vertex rows, actual supported edge maps and
inverses, signed integral homology, a common rational Lagrangian, phase-zero
and all-phase Walker covariance, literal two-faces, and finite-route closure.
These arguments produce \cref{slide:thm-complete-marked-disjoint-slide-cube};
none is attributed to the imported two-site construction.

\begin{headlinetheorem}[Disjoint handleslide cube]
\label{slide:thm-conceptual-cube}
A cube edge is
not merely a commuting homology matrix: it is a completed marked Walker
cobordism whose endpoint Lagrangians, phase data, and weights have been
matched.  Once those data are aligned, every two-face is literally equal,
and every finite route has the same composite.
\end{headlinetheorem}

\subsection{Fixed marked sites}
\label{fixed:subsec-main-result}

For a positive integer \(q\), write \([q]=\{1,\ldots,q\}\).
Fix \(g,k\geq 1\), a connected marked outgoing surface
\((\Sigma_g^{\mathrm{out}},\lambda_g)\), and \(k\) pairwise-disjoint,
distinctly labelled disk sites with disjoint closures and complete local
markings.  Fix phase vectors
\(\epsilon,\eta\in\{0,1\}^k\), label-attached weight vectors
\[
 \mathbf c,\mathbf r,\mathbf u^+,\mathbf u^-\in\mathbb Z^k,
\]
and independent attachment orders \(\alpha,\beta\in S_k\).  A coordinate
\(u_t^+\) with \(\epsilon_t=0\), or \(u_t^-\) with \(\eta_t=0\), is
inactive and ignored.  Write
\[
 n_t=c_t+r_t+\epsilon_tu_t^++\eta_tu_t^-,
 \qquad
 N=\sum_{t=1}^k n_t,
\]
and define the Hamming distance by
\[
 d_H(\epsilon,\eta)
 :=\lvert\{t\in[k]:\epsilon_t\neq\eta_t\}\rvert .
\]
Then
\[
 \mathcal M(\epsilon,\eta)
   =\{t\in[k]:\epsilon_t=\eta_t\},
 \qquad
 b=\lvert\mathcal M(\epsilon,\eta)\rvert
   =k-d_H(\epsilon,\eta).
\]
For \(I\subseteq[k]\), let
\(\Sigma_I^{\mathrm{out}}\) be the marked outgoing surface obtained by
attaching exactly the sites in \(I\).  For \(t\notin I\), the constructed
phase arrows have types
\[
 J_{t\mid I}^{e}:\Sigma_I^{\mathrm{out}}
   \longrightarrow\Sigma_{I\cup\{t\}}^{\mathrm{out}},
 \qquad
 R_{t\mid I}^{v}:\Sigma_{I\cup\{t\}}^{\mathrm{out}}
   \longrightarrow\Sigma_I^{\mathrm{out}},
 \qquad e,v\in\{0,1\}.
\]
For \(n\in\mathbb Z\), write \(C(\operatorname{id}_{\Sigma},n)\) for the
identity mapping cylinder of Walker weight \(n\), and
\(\mathcal D_{t\mid I}(n)\) for the preferred
local double of weight \(n\) in
\(\operatorname{End}(\Sigma_I^{\mathrm{out}})\).  At preferred weight zero,
write \(1=C(\operatorname{id}_{\Sigma_I^{\mathrm{out}}},0)\) and
\(\mathcal D=\mathcal D_{t\mid I}(0)\) in that typed endomorphism set.  The
symbols
\(J_\alpha^\epsilon,R_\beta^\eta\) denote the corresponding ordered traces,
\(J_{\mathrm{sim}}^\epsilon,R_{\mathrm{sim}}^\eta\) their independently
constructed simultaneous counterparts, and
\(M_{\alpha,\beta}^{\epsilon,\eta}:=R_\beta^\eta J_\alpha^\epsilon\) their
mixed double.  Fixed weight arguments are suppressed when no ambiguity can
arise, and \((-)^\dagger\) denotes source orientation reversal.  The detailed
constructions appear in
\cref{fixed:sec-local-calculus,fixed:sec-order-traces,fixed:sec-match-dagger}.

The weighted same-site table identifies the local effect of each phase pair
in one pulled-back marked chart.  The heterogeneous interchanges then let
arbitrary histories be reordered and compared with an independently
constructed simultaneous trace.  In that geometric trace, the matching
pieces determine the connected-sum topology, while the accumulated weight
belongs to the identity cylinder.  Source reversal is applied after this
marked source topology has been identified.

\paragraph{Smallest fixed-site picture.}
When there is one active site, the four phase choices already display the
local dichotomy: matching forward and reverse phases produce the preferred
local double, while either mismatch produces an identity cylinder.  This is
the smallest setting in which the phase labels have geometric meaning.  It
also shows why the later multi-site result is not just a permutation of
attachments: the local type is determined before histories are reordered, and
the Walker weight is carried by the resulting cylinder.

\begin{figure}[htbp]
\centering
\[
\begin{array}{c|cc}
 & \eta_t=0 & \eta_t=1\\
\hline
\epsilon_t=0 & \mathcal D_{t\mid I}(n_t) &
 C(\operatorname{id}_{\Sigma_I^{\mathrm{out}}},n_t)\\
\epsilon_t=1 & C(\operatorname{id}_{\Sigma_I^{\mathrm{out}}},n_t) &
 \mathcal D_{t\mid I}(n_t)
\end{array}
\]
\caption{The one-site phase diagram.  Diagonal phase choices match and leave
a local \(S^1\times S^2\) factor; off-diagonal choices leave the identity
cylinder.  The Walker weight \(n_t\) is shown separately from this topological
dichotomy.}
\label{fixed:fig-one-site-phase-diagram}
\end{figure}

\paragraph{A worked \(k=2\) phase choice.}
Take \(\epsilon=(0,1)\) and \(\eta=(1,1)\).  Site \(1\) is a mismatch and
therefore contributes an identity cylinder; site \(2\) is a match and
contributes one local double.  Thus
\[
 d_H(\epsilon,\eta)=1,\qquad
 \mathcal M(\epsilon,\eta)=\{2\},\qquad b=1,
\]
and for arbitrary allowed weights the theorem gives
\[
 M^{\epsilon,\eta}\cong
 C(\operatorname{id}_{\Sigma_g^{\mathrm{out}}},N)
 \mathbin{\#}(S^1\times S^2,0),
 \qquad \beta_1(M^{\epsilon,\eta})=2g+1.
\]
This specialization exposes both local outcomes while leaving the order of
the two attachments irrelevant.

\begin{theorem}[Fixed-site phase choices and completed traces]
\label{fixed:thm-main-package}
Uniformly over the preceding data, the following statements hold.
\begin{enumerate}
\item The Boolean family of attachment states, its Walker Lagrangians, and
      every phase-zero or phase-one forward and reverse handle arrow are fully
      typed in one pulled-back Walker chart.  The local weights are
      \(c_t+\epsilon_tu_t^+\) and \(r_t+\eta_tu_t^-\), respectively, and
      every spectator marking is fixed.

\item For every \(t\in[k]\) and \(I\subseteq[k]\setminus\{t\}\), the
      localized marked half-turn,
      fourth-power separating-disk twist, capping-kernel identity, the two
      reverse-ab\-sorption identities, and the elementary source-reversal
      identities hold with their actual Walker seams.  In particular, source
      reversal inverts the supported slope and negates its weight; it is not a
      Hilbert-space adjoint and is not a slide inverse.

\item The weighted same-site table is
      \[
       R_{t\mid I}^{\eta_t}J_{t\mid I}^{\epsilon_t}
       =
       \begin{cases}
        \mathcal D_{t\mid I}(n_t),&\epsilon_t=\eta_t,\\
        C(\operatorname{id}_{\Sigma_I^{\mathrm{out}}},n_t),
          &\epsilon_t\neq\eta_t,
       \end{cases}
      \]
      for every \(t\in[k]\) and \(I\subseteq[k]\setminus\{t\}\).  Moreover,
      for every \(n\in\mathbb Z\),
      \[
       \mathcal D_{t\mid I}(n)
       \cong C(\operatorname{id}_{\Sigma_I^{\mathrm{out}}},n)
       \mathbin{\#}(S^1\times S^2,0).
      \]
      Hence the preferred-weight table is
      \((\mathcal D,1,1,\mathcal D)\), and a matching-phase entry is not an
      identity cylinder of another weight.

\item All four forward and all four reverse phase interchanges hold, including
      the heterogeneous cases, with subset tags and label-attached weights
      unchanged.  Each fixed
      phase vector therefore has literal order independence.  The associated
      Coxeter-shaped diagrams are diagrams of equality only; they construct
      no comparison cylinder and no permutation action.

\item For every \(\alpha,\beta\in S_k\), the ordered histories agree
      literally with independently constructed simultaneous traces:
      \[
       J_\alpha^\epsilon(\mathbf c,\mathbf u^+)
       =J_{\mathrm{sim}}^\epsilon(\mathbf c,\mathbf u^+),
       \qquad
       R_\beta^\eta(\mathbf r,\mathbf u^-)
       =R_{\mathrm{sim}}^\eta(\mathbf r,\mathbf u^-).
      \]
      Their homology, transported Lagrangians, complete endpoint
      markings, and Walker weights all agree.

\item The mixed double \(M_{\alpha,\beta}^{\epsilon,\eta}\) is independent of
      both attachment orders; denoting its common value by
      \(M^{\epsilon,\eta}\), it satisfies
      \[
       M^{\epsilon,\eta}
       \cong
       C(\operatorname{id}_{\Sigma_g^{\mathrm{out}}},N)
       \mathbin{\#}
       \left(
        \mathop{\#}_{t\in\mathcal M(\epsilon,\eta)}
        (S^1\times S^2,0)
       \right),
       \qquad
       \beta_1(M^{\epsilon,\eta})=2g+b.
      \]
      It is the identity cylinder of weight \(N\) exactly when \(b=0\);
      for \(b>0\) it is not an identity cylinder of any weight.  No
      separating spheres or embedded labelled match set are retained as
      output data.

\item Source reversal is contravariant, reverses products, and negates every\linebreak[4]
      Walker weight.  In the order notation above,
      \[
       (J_\alpha^\epsilon)^\dagger
       =R_\alpha^\epsilon(-\mathbf c,-\mathbf u^+),
       \qquad
       (R_\beta^\eta)^\dagger
       =J_\beta^\eta(-\mathbf r,-\mathbf u^-),
      \]
      and
      \[
       (M_{\alpha,\beta}^{\epsilon,\eta})^\dagger
       =M_{\beta,\alpha}^{\eta,\epsilon}
        (-\mathbf r,-\mathbf c,-\mathbf u^-,-\mathbf u^+).
      \]
\end{enumerate}
Here equality means literal equality in the indicated marked Walker Hom set,
including its integer weight.  The symbol \(\cong\) denotes a
boundary-marking-preserving diffeomorphism retaining the displayed weight
data.  The theorem includes \(g=1\), \(k=1\), empty phase words,
complementary phase vectors, and arbitrary positive, zero, or negative active
weights.
\end{theorem}

\subsection{Disjoint positive-slide sectors}
\label{slide:subsec-main-result}

Now fix \(s\geq1\) and \(k\geq2s\), a connected compression body with
complete marking
\[
 W\colon X=\Sigma_g^{\mathrm{out}}\longrightarrow
 Y=\Sigma_{g+k}^{\mathrm{out}},
\]
and a rational disk-kernel Lagrangian
\(\lambda_g\subset H_1(X;\mathbb Q)\).  The old marking fixes an inclusion
\(H_1(X;\mathbb Q)\hookrightarrow H_1(Y;\mathbb Q)\), through which we
regard \(H_1(X;\mathbb Q)\) and \(\lambda_g\) as subspaces of
\(H_1(Y;\mathbb Q)\).  Supply an injective ordered-pair assignment
\[
 a\longmapsto(i_a,j_a),\qquad a\in[s],
\]
with \(2s\) distinct active labels, and \(s\) pairwise-disjoint protected
genus-two sectors carrying the complete local data and positive
product-zero-framed slide specified in \cref{slide:sec-setup}.  At the
reference chart, assume that the one-holed-torus phase-support collars of all
\(k\) labels are pairwise disjoint.

For \(A\subseteq[s]\), let \(\mathfrak C_A\) be the directly completed vertex.
For \(a\notin A\), let \(F_{a\mid A}\) be the supported compression-body
edge, \(h_{a\mid A}\) its outgoing transition, and
\[
 H_{a\mid A}=C(h_{a\mid A},0)
\]
its marked weight-zero Walker cylinder.  In the complete old marking, declare
\[
 H_1(Y;\mathbb Q)
 =H_1(X;\mathbb Q)\oplus
  \bigoplus_{t=1}^k
  \operatorname{span}_{\mathbb Q}\{[m_t],[\ell_t]\},
\]
and
\[
 \Lambda=\lambda_g\oplus
  \bigoplus_{t=1}^k\langle[m_t]\rangle_{\mathbb Q}.
\]
For later weight formulas, put
\[
 c_\Sigma=\sum_{t=1}^k c_t,
 \qquad r_\Sigma=\sum_{t=1}^k r_t,
 \qquad
 U^+(\epsilon)=\sum_{\epsilon_t=1}u_t^+,
 \qquad
 U^-(\eta)=\sum_{\eta_t=1}u_t^-.
\]

The slide proof first fixes the complete
protected sectors and directly completed vertices.  It then constructs the
actual edge maps with common collars, computes their signed homology actions,
and proves the common rational Lagrangian.  Next it checks Walker covariance
for every phase and weight.  The final step compares disjoint edges pointwise,
which yields literal squares, finite route independence, and telescoping.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  vertex/.style={draw,rounded corners=2pt,inner sep=3pt},
  edge/.style={-{Latex[length=2mm]},thick},
  support/.style={draw,rounded corners=5pt,minimum width=1.65cm,minimum height=2.2cm}
]
  \node[draw,minimum width=4.4cm,minimum height=3.4cm] (W) at (-3.55,0) {};
  \node[anchor=north west] at ($(W.north west)+(.12,-.12)$) {\(W\)};
  \node[support] (Ua) at (-4.45,0) {\(U_a\)};
  \node[support] (Ub) at (-2.65,0) {\(U_b\)};
  \draw[edge] ($(Ua.west)+(.2,-.35)$) -- node[below=2pt] {\(\widehat F_a\)} ($(Ua.east)+(-.2,-.35)$);
  \draw[edge] ($(Ub.west)+(.2,-.35)$) -- node[below=2pt] {\(\widehat F_b\)} ($(Ub.east)+(-.2,-.35)$);
  \node[anchor=north,align=center,font=\small,text width=5.7cm] at (-3.55,-1.95)
    {disjoint protected supports;\\identity on the common complement};

  \node[vertex] (A) at (0.65,-.75) {\(A\)};
  \node[vertex] (Aa) at (2.85,-.75) {\(A\cup\{a\}\)};
  \node[vertex] (Ab) at (0.65,1.0) {\(A\cup\{b\}\)};
  \node[vertex] (Aab) at (2.85,1.0) {\(A\cup\{a,b\}\)};
  \draw[edge] (A) -- node[below,font=\scriptsize] {\(F_{a\mid A}\)} (Aa);
  \draw[edge] (A) -- node[left,font=\scriptsize] {\(F_{b\mid A}\)} (Ab);
  \draw[edge] (Aa) -- node[right,font=\scriptsize] {\(F_{b\mid A\cup\{a\}}\)} (Aab);
  \draw[edge] (Ab) -- node[above=5pt,font=\scriptsize] {\(F_{a\mid A\cup\{b\}}\)} (Aab);
  \node[align=center,font=\small,text width=3.5cm] at (1.75,-1.8)
    {the two-site Boolean \(2\)-cube};
\end{tikzpicture}
\caption{The local-support picture and the smallest disjoint handleslide
cube.  The left panel records only disjoint supports and identity on their
common complement; it encodes no unstated meridian, longitude, framing, or
orientation data.  In the square, the intermediate-set tags are part of every
edge, and the two composites are equal as complete-marked smooth maps before
passing to homology or Walker cylinders.}
\label{slide:fig-two-site-square}
\end{figure}

\begin{theorem}[Disjoint positive handleslide cube with complete markings]
\label{slide:thm-complete-marked-disjoint-slide-cube}
Uniformly over all of the preceding slide data, the following six conclusions
hold.
\begin{enumerate}
\item Every \(\mathfrak C_A\), \(F_{a\mid A}\), \(h_{a\mid A}\), and
      \(H_{a\mid A}\) is well defined with complete marking and
      cube-compatible endpoint rows.  The edge \(F_{a\mid A}\) has a smooth
      inverse, has the identity germ on the full interface collar, and fixes
      pointwise the incoming boundary, the old region, every other protected
      sector, and every unused handle.

\item Every edge fixes the old and spectator homology summands and has active
      integral action
      \begin{align*}
       (h_{a\mid A})_*[m_{i_a}^A]
        &=[m_{i_a}^{A\cup\{a\}}]
          =[m_{i_a}^A]+[m_{j_a}^A],&
       (h_{a\mid A})_*[\ell_{i_a}^A]
        &=[\ell_{i_a}^{A\cup\{a\}}]=[\ell_{i_a}^A],\\
       (h_{a\mid A})_*[m_{j_a}^A]
        &=[m_{j_a}^{A\cup\{a\}}]=[m_{j_a}^A],&
       (h_{a\mid A})_*[\ell_{j_a}^A]
        &=[\ell_{j_a}^{A\cup\{a\}}]
          =[\ell_{j_a}^A]-[\ell_{i_a}^A].
      \end{align*}
      This action is integral symplectic.  Every vertex Lagrangian satisfies
      \(\Lambda_A=\Lambda\), and every edge preserves \(\Lambda\) in both
      directions.  The actual inverse carries the target marked row back to
      the source marked row; it is not the separate operation of expressing
      source classes in target coordinates.

\item For arbitrary \(\mathbf c,\mathbf r\), the forward and reverse ordinary
      phase-zero identities are separately typed, and their Walker lifts are
      \[
       H_{a\mid A}J_A^0(\mathbf c)
       =J_{A\cup\{a\}}^0(\mathbf c),
       \qquad
       R_{A\cup\{a\}}^0(\mathbf r)H_{a\mid A}
       =R_A^0(\mathbf r).
      \]
      The two ordered Maslov corrections vanish independently.  The common
      weights are \(c_\Sigma\) and \(r_\Sigma\), respectively, and the
      completed morphisms retain no intrinsic decomposition of these totals.

\item At each completed vertex, every phase word is defined from its actual
      oriented and framed meridian--longitude row.  The supported labelled
      words are Walker-exact and order independent, agree with the fixed-site
      words at \(A=\varnothing\), and satisfy complete-marking conjugacy
      across an edge.  All four ordered phase-cylinder corrections vanish in
      their actual multiplication orders.  Consequently
      \[
       H_{a\mid A}J_A^\epsilon(\mathbf c,\mathbf u^+)
       =J_{A\cup\{a\}}^\epsilon(\mathbf c,\mathbf u^+),
      \]
      \[
       R_{A\cup\{a\}}^\eta(\mathbf r,\mathbf u^-)H_{a\mid A}
       =R_A^\eta(\mathbf r,\mathbf u^-),
      \]
      with common weights \(c_\Sigma+U^+(\epsilon)\) and
      \(r_\Sigma+U^-(\eta)\).  Weight coordinates remain attached to their
      labels during every replacement; only the displayed totals are
      intrinsic to the completed morphisms.

\item For \(A\subseteq[s]\) and distinct \(a,b\notin A\), the two routes
      around the face first agree as literal smooth maps on \(W\):
      \begin{equation}
       F_{b\mid A\cup\{a\}}F_{a\mid A}
       =F_{a\mid A\cup\{b\}}F_{b\mid A}.
       \label{slide:eq-main-smooth-square}
      \end{equation}
      They therefore induce the same marked outgoing map.  Their two Walker
      corrections vanish separately and give the literal weight-zero square
      \begin{equation}
       H_{b\mid A\cup\{a\}}H_{a\mid A}
       =H_{a\mid A\cup\{b\}}H_{b\mid A}.
       \label{slide:eq-main-walker-square}
      \end{equation}

\item For a slide order \(\omega=(\omega_1,\ldots,\omega_s)\), put
      \(A_q^\omega=\{\omega_1,\ldots,\omega_q\}\),
      \(A_0^\omega=\varnothing\), and
      \[
       H_\omega=
       H_{\omega_s\mid A_{s-1}^\omega}\cdots
       H_{\omega_1\mid\varnothing}.
      \]
      All \(H_\omega\) have one common value \(H_{[s]}\) of Walker weight
      zero.  The involutive, distant, and braid-shaped adjacent-replacement
      diagrams close as equalities, but yield no retained swap morphism or
      permutation action.  The endpoint covariances telescope to
      \begin{align*}
       H_{[s]}J_\varnothing^0(\mathbf c)
        &=J_{[s]}^0(\mathbf c),&
       R_{[s]}^0(\mathbf r)H_{[s]}
        &=R_\varnothing^0(\mathbf r),\\
       H_{[s]}J_\varnothing^\epsilon(\mathbf c,\mathbf u^+)
        &=J_{[s]}^\epsilon(\mathbf c,\mathbf u^+),&
       R_{[s]}^\eta(\mathbf r,\mathbf u^-)H_{[s]}
        &=R_\varnothing^\eta(\mathbf r,\mathbf u^-).
      \end{align*}
\end{enumerate}
\end{theorem}

The terminal subscript \([s]\) in the last clause is the vertex at which all
\(s\) slide directions have been applied; it is not the handle-label set
\([k]\).  Theorem~\ref{slide:thm-complete-marked-disjoint-slide-cube}
includes \(g=1\), \(s=1\), \(k=2s\), empty phase words, arbitrary zero or
negative weight coordinates, the reference and terminal vertices, and every
unused spectator when \(k>2s\).

\subsection{Scope}
\label{common:subsec-theorem-boundary}

The two theorems prove source geometry in Walker's extended cobordism
category.  They do not prove an overlapping-slide relation, an arbitrary
handleslide groupoid, relations among pentagons, stabilization, Cerf
completeness, Heegaard invariance, a TQFT construction, WRT invariance, a
Habiro lift, or a \(\widehat Z\) comparison.  The overlapping three-handle
pentagon remains an independent companion theorem.  A normalized ordinary
\(\mathrm{SO}(3)\)-TQFT scalar for the fixed-site double is recorded only
after all source-topological arguments, in
\cref{common:sec-ordinary-scalar}.

\paragraph{Organization.}
\Cref{common:sec-walker-data} fixes the common Walker conventions and
separates the two Boolean state spaces.
\Cref{fixed:sec-local-calculus,fixed:sec-order-traces,fixed:sec-match-dagger}
prove the fixed-site theorem.
\Cref{slide:sec-setup,slide:sec:vertices-homology-phasezero,slide:sec:phase-walker-covariance,slide:sec:squares-order-closure}
construct and prove the slide cube.  The optional ordinary scalar appears in
\cref{common:sec-ordinary-scalar}; boundary cases, reusable interfaces, and
exact nonclaims are collected in \cref{common:sec-scope-boundary}.

\section{Walker conventions and the two Boolean state spaces}
\label{common:sec-walker-data}

An attachment state records which handles are present; a slide state
records which complete markings have changed after all handles are present.
Both use the same labelled handles, terminal surface, endpoint marking, and
Walker multiplication law.  Their Boolean indices nevertheless describe
different geometric operations.

We first fix the marked surface, its rational Lagrangian, and the Walker
multiplication convention.  The common relative extension then lets later
order and coherence arguments compare routes within each chart while keeping
the two kinds of state distinct.

\subsection{Marked Walker cylinders}

All manifolds and surfaces are oriented.  Composition and mapping-class
products are written right-factor first: in a product \(MN\), the factor
\(N\) is traversed first.  Let \((\Sigma,\lambda)\) be a marked oriented
surface with declared rational Lagrangian
\(\lambda\subset H_1(\Sigma;\mathbb Q)\).  For an orientation-preserving
marked diffeomorphism \(\phi\) of \(\Sigma\), write \(C(\phi,m)\) for its
Walker mapping cylinder of integer weight \(m\).  Our convention is
\begin{equation}
 C(\psi,n)C(\phi,m)
 =C\!\left(
   \psi\phi,\,
   n+m-\mu_\Sigma(\phi_*\lambda,\lambda,
                    \psi_*^{-1}\lambda)
 \right).
 \label{common:eq-walker-product}
\end{equation}
We use the extended-surface convention of
\cite{Walker1991} and
\cite[arXiv v3, \S3, eq.~(2)]{GilmerMasbaum2013}.
We use throughout the direct-sum and
repeated-pair identities
\begin{align}
 \mu(L_1\oplus L_1',L_2\oplus L_2',L_3\oplus L_3')
 &=\mu(L_1,L_2,L_3)+\mu(L_1',L_2',L_3'),
 \label{common:eq-maslov-direct-sum}\\
 \mu(L_1,L_2,L_3)&=0
 \quad\text{if two of the three entries coincide}.
 \label{common:eq-maslov-repeated-pair}
\end{align}
Every later calculation first displays the three Lagrangians in the order
forced by \eqref{common:eq-walker-product} and only then applies these two
identities.

Equality of Walker morphisms means literal equality in one marked Hom set,
with both endpoint markings and the integer weight retained.  The notation
\(M\cong N\) instead records a boundary-marking-preserving diffeomorphism of
the underlying cobordisms retaining the displayed weights.  If an underline
is used, \(\underline M\) forgets only the Walker integer and retains all
marking data.  The symbol \(M^\dagger\) is reserved for source orientation
reversal; it is neither a Hilbert-space adjoint nor the inverse of a slide
map.  For an oriented product-framed simple closed curve \(\gamma\), write
\(T_\gamma\) for the positive right Dehn twist in its specified collar,
extended by the identity outside that collar.

\subsection{The attachment-state Boolean chart}

For a positive integer \(n\), put \([n]=\{1,\ldots,n\}\).  Fix
\(g,k\geq1\), a connected marked outgoing surface
\((\Sigma_g^{\mathrm{out}},\lambda_g)\), and \(k\) pairwise-disjoint,
distinctly labelled disk sites \(d_1,\ldots,d_k\) with disjoint closures and
complete local markings.  A fixed-site \emph{attachment state} is a subset
\begin{equation}
 I\subseteq[k].
 \label{fixed:eq-attachment-state}
\end{equation}
Attaching the labelled one-holed torus at precisely the sites in \(I\) gives
the outgoing surface \(\Sigma_I^{\mathrm{out}}\).  Its marked homology and
declared Lagrangian split as
\begin{align}
 H_1(\Sigma_I^{\mathrm{out}};\mathbb Q)
 &=H_1(\Sigma_g^{\mathrm{out}};\mathbb Q)
   \oplus\bigoplus_{t\in I}
       \operatorname{span}_{\mathbb Q}\{[m_t],[\ell_t]\},
 \label{fixed:eq-attachment-homology}\\
 \lambda_I
 &=\lambda_g\oplus
   \bigoplus_{t\in I}\langle[m_t]\rangle_{\mathbb Q}.
 \label{fixed:eq-attachment-lagrangian}
\end{align}
The marking at site \(t\) includes its ordered attaching feet and joining
band, oriented co-core meridian \(m_t\), oriented product-framed longitude
\(\ell_t\), and separating collar, with
\([m_t]\cdot[\ell_t]=1\).  The old surface, every handle indexed by \(I\),
and every unused disk are labelled spectators for an attachment at a new
site.

Let
\begin{equation}
 Q_{g,k}^{\mathrm{out}}
 :=\operatorname{Mod}\!\left(
   \Sigma_g^{\mathrm{out}}
    \setminus\bigcup_{t=1}^k\operatorname{int}(d_t),\partial
  \right),
 \label{fixed:eq-relative-mapping-class-group}
\end{equation}
and let
\begin{equation}
 e_I:Q_{g,k}^{\mathrm{out}}\longrightarrow
 \Gamma(\Sigma_I^{\mathrm{out}})
 \label{fixed:eq-capping-extension}
\end{equation}
be capping followed by the identity extension over the attached labelled
tori.

\Needspace{4\baselineskip}
\begin{proposition}[Common Boolean Walker extension]
\label{fixed:prop-common-walker-extension}
The Walker two-cocycles pulled back along the maps \(e_I\),
\(I\subseteq[k]\), are equal.  Consequently there is one central extension
\(\widetilde Q_{g,k}^{\mathrm{out}}\) and, for every attachment state \(I\),
a homomorphism
\begin{equation}
 \widetilde e_I:\widetilde Q_{g,k}^{\mathrm{out}}\longrightarrow
 \widetilde\Gamma(\Sigma_I^{\mathrm{out}},\lambda_I),
 \qquad
 \widetilde e_I(q,n)=C(e_I(q),n).
 \label{fixed:eq-common-walker-extension}
\end{equation}
Thus one relative mapping class and its integer weight have compatible images
at every vertex of the attachment-state Boolean chart.
\end{proposition}

\begin{proof}
 Each \(e_I\) fixes the attached torus summands, so its pulled-back cocycle
splits into the old relative term and repeated meridian pairs.  The pairs
contribute zero.  The cocycle is therefore independent of the attachment
state, giving one central extension of the shared relative source.

Let \(f,h\in Q_{g,k}^{\mathrm{out}}\).  At the state \(I\), the correction
for the product of their extensions is
\[
 -\mu\!\left((e_I(f))_*\lambda_I,\lambda_I,
             (e_I(h))_*^{-1}\lambda_I\right).
\]
Both mapping classes are the identity on every attached labelled torus.
Using \eqref{fixed:eq-attachment-homology} and
\eqref{fixed:eq-attachment-lagrangian}, the displayed correction is
\begin{align*}
 &-\mu\!\left((e_\varnothing(f))_*\lambda_g,\lambda_g,
              (e_\varnothing(h))_*^{-1}\lambda_g\right)\\
 &\qquad
 -\sum_{t\in I}
   \mu(\langle[m_t]\rangle,\langle[m_t]\rangle,
       \langle[m_t]\rangle).
\end{align*}
Every term in the sum is zero by
\eqref{common:eq-maslov-repeated-pair}.  The pullback cocycle is therefore
the one at \(I=\varnothing\), independently of \(I\), and
\eqref{fixed:eq-common-walker-extension} respects
\eqref{common:eq-walker-product}.  The common source is the relative group
\(Q_{g,k}^{\mathrm{out}}\); this construction introduces no comparison
homomorphism between unrelated closed Walker groups.
\end{proof}

The terminal attachment state fixes the notation used by the slide layer:
\begin{equation}
 X:=\Sigma_\varnothing^{\mathrm{out}}=\Sigma_g^{\mathrm{out}},
 \qquad
 Y:=\Sigma_{[k]}^{\mathrm{out}}=\Sigma_{g+k}^{\mathrm{out}},
 \qquad
 \Lambda:=\lambda_{[k]}.
 \label{common:eq-terminal-interface-data}
\end{equation}
The terminal attachment trace is a compression body with complete marking
\(W:X\to Y\).  Its complete marking contains more than the symplectic
splitting: it retains the ordered feet and bands, oriented co-core disks,
embedded product-framed meridian--longitude rows, endpoint
parameterizations, signed cut faces and pairings, full product collars, dual
ribbons, and the interface and detector germs used in the slide construction.
The old marking also fixes the inclusion
\(H_1(X;\mathbb Q)\hookrightarrow H_1(Y;\mathbb Q)\), through which we regard
\(H_1(X;\mathbb Q)\) and \(\lambda_g\) as subspaces of
\(H_1(Y;\mathbb Q)\).  In particular,
\begin{align}
 H_1(Y;\mathbb Q)
 &=H_1(X;\mathbb Q)\oplus
   \bigoplus_{t=1}^k
    \operatorname{span}_{\mathbb Q}\{[m_t],[\ell_t]\},
 \label{common:eq-terminal-homology-splitting}\\
 \Lambda
 &=\lambda_g\oplus
   \bigoplus_{t=1}^k\langle[m_t]\rangle_{\mathbb Q}.
 \label{common:eq-terminal-lagrangian}
\end{align}

For an attachment order
\(\alpha=(\alpha_1,\ldots,\alpha_k)\in S_k\), define
\begin{equation}
 I_q^\alpha:=\{\alpha_1,\ldots,\alpha_q\},
 \qquad I_0^\alpha:=\varnothing.
 \label{fixed:eq-attachment-prefix}
\end{equation}
Independent forward and reverse attachment orders will be denoted
\(\alpha,\beta\in S_k\).  These symbols are never used for slide order.

\subsection{The completed slide-state Boolean cube}

The slide enhancement is available only after all \(k\) handles have been
attached.  It requires integers \(s\geq1\) and \(k\geq2s\), together with
the protected data specified in \cref{slide:sec-setup}.  A \emph{slide state}
is a subset
\begin{equation}
 A\subseteq[s].
 \label{slide:eq-slide-state}
\end{equation}
At every such state the underlying outgoing surface is the same surface
\(Y\); the state records which of the \(s\) prescribed positive slides have
been completed in the marking.  We write \(\mathfrak C_A\) for that completed
marking, \(p_A\) for its outgoing parameterization, and
\(m_t^A,\ell_t^A\subset Y\) for its actual oriented product-framed row.  The
associated Lagrangian will be
\begin{equation}
 \Lambda_A:=\lambda_g\oplus
   \bigoplus_{t=1}^k\langle[m_t^A]\rangle_{\mathbb Q}.
 \label{slide:eq:vertex-lagrangian}
\end{equation}
Only the reference identity \(\Lambda_\varnothing=\Lambda\) is immediate
from the old marking.  The equality \(\Lambda_A=\Lambda\) for arbitrary
\(A\) is a later theorem, proved from the signed integral edge formulas in
both directions; it is not part of the definition above.

For a slide order
\(\omega=(\omega_1,\ldots,\omega_s)\in S_s\), put
\begin{equation}
 A_q^\omega:=\{\omega_1,\ldots,\omega_q\},
 \qquad A_0^\omega:=\varnothing.
 \label{slide:eq-slide-prefix}
\end{equation}
Thus \(I=\varnothing\) is the genus-\(g\) attachment state, while
\(A=\varnothing\) is the reference marking on the already completed
genus-\(g+k\) boundary.  In particular,
\begin{equation}
 \Sigma_\varnothing^{\mathrm{out}}=X
 \quad\text{but}\quad
 (W,\mathfrak C_\varnothing)\text{ has outgoing boundary }Y.
 \label{common:eq-two-empty-states}
\end{equation}
No argument may identify these two empty states.

\subsection{Phases, labelled weights, and two reusable lemmas}

Fix phase assignments and independent label-attached weight vectors
\begin{equation}
 \epsilon,\eta\in\{0,1\}^k,
 \qquad
 \mathbf c,\mathbf r,\mathbf u^+,\mathbf u^-\in\mathbb Z^k.
 \label{common:eq-phase-weight-data}
\end{equation}
A coordinate \(u_t^+\) with \(\epsilon_t=0\), or \(u_t^-\) with
\(\eta_t=0\), is inactive and ignored.  Write
\begin{equation}
 \begin{aligned}
 c_\Sigma&:=\sum_{t=1}^k c_t,&
 r_\Sigma&:=\sum_{t=1}^k r_t,\\
 U^+(\epsilon)&:=\sum_{\epsilon_t=1}u_t^+,&
 U^-(\eta)&:=\sum_{\eta_t=1}u_t^-.
 \end{aligned}
 \label{common:eq-phase-weight-totals}
\end{equation}
The coordinates remain attached to their labels during every equality
replacement.  Only the displayed totals are intrinsic to a completed
morphism after the labelled construction has been performed.

The following lemma isolates the one phase-cylinder calculation common to
the two layers.  It does not concern handle arrows or slide edges.

\begin{lemma}[Disjoint phase cylinders]
\label{common:lem-disjoint-phase-cylinders}
Let \((Z,\Lambda_Z)\) be a marked surface with a symplectic splitting
\[
 H_1(Z;\mathbb Q)=H_{\mathrm{old}}\oplus
  \bigoplus_{t\in K}P_t,
 \qquad
 \Lambda_Z=\Lambda_{\mathrm{old}}\oplus
  \bigoplus_{t\in K}\langle[m_t]\rangle_{\mathbb Q},
\]
where \(P_t=\operatorname{span}_{\mathbb Q}\{[m_t],[\ell_t]\}\), and suppose
the corresponding one-holed-torus collars are pairwise disjoint.  Put
\[
 \sigma_t:=T_{m_t}T_{\ell_t}T_{m_t},
 \qquad
 \Theta_t(u):=C(\sigma_t,u).
\]
For distinct \(i,j\in K\) and \(u,v\in\mathbb Z\),
\begin{equation}
 \Theta_j(v)\Theta_i(u)
 =C(\sigma_j\sigma_i,u+v)
 =C(\sigma_i\sigma_j,u+v)
 =\Theta_i(u)\Theta_j(v).
 \label{common:eq-disjoint-phase-swap}
\end{equation}
More generally, every labelled product of distinct \(\Theta_t(u_t)\) is
independent of its order as a Walker morphism and has weight
\(\sum_tu_t\).
\end{lemma}

\begin{proof}
 The calculation separates over the disjoint symplectic planes.  The Walker
correction decomposes into the corresponding Maslov contributions, and each
active plane contributes a triple of meridian/longitude lines whose index is
zero.  The mapping classes commute because their collars are disjoint; the
longer-product statement then follows by adding one untouched plane at a time.

The action of \(\sigma_t\) sends the meridian line in \(P_t\) to the
longitude line and fixes every other summand.  In the first product in
\eqref{common:eq-disjoint-phase-swap}, the correction dictated by
\eqref{common:eq-walker-product} is
\[
 \mu_Z((\sigma_i)_*\Lambda_Z,\Lambda_Z,
       (\sigma_j)_*^{-1}\Lambda_Z).
\]
On \(P_i\) the three lines are
\((\langle\ell_i\rangle,\langle m_i\rangle,
  \langle m_i\rangle)\); on \(P_j\) they are
\((\langle m_j\rangle,\langle m_j\rangle,
  \langle\ell_j\rangle)\); and on every other summand all three entries
agree.  The correction is zero.  Reversing \(i\) and \(j\) gives the
independently ordered triples
\((m_i,m_i,\ell_i)\) and \((\ell_j,m_j,m_j)\), so that correction also
vanishes.  The mapping classes commute pointwise because their collars are
disjoint, proving \eqref{common:eq-disjoint-phase-swap}.

For a longer prefix, the new factor changes one previously untouched
symplectic plane.  Each old active plane contributes a triple of the form
\((\ell,m,m)\), the new plane contributes \((m,m,\ell)\), and every other
plane is constant.  Induction and
\eqref{common:eq-maslov-direct-sum}--
\eqref{common:eq-maslov-repeated-pair} prove the last assertion.
\end{proof}

The second reusable lemma contains only the combinatorics of literal
equalities.  All geometric and Walker hypotheses must be verified before it
is invoked.

\begin{lemma}[Adjacent-equality confluence]
\label{common:lem-adjacent-equality-confluence}
Let \(P\) be a finite set, let \(Z_B\) be an object for every \(B\subseteq P\),
and for \(p\notin B\) let
\(\Phi_{p\mid B}:Z_B\to Z_{B\cup\{p\}}\) be a typed arrow.  Suppose that for
every distinct \(p,q\notin B\) one has the literal equality
\begin{equation}
 \Phi_{q\mid B\cup\{p\}}\Phi_{p\mid B}
 =\Phi_{p\mid B\cup\{q\}}\Phi_{q\mid B}.
 \label{common:eq-abstract-literal-square}
\end{equation}
Then the total composite is independent of the order of \(P\).  Adjacent
equality replacements close around the involutive, distant, and
three-term Coxeter-shaped diagrams.  These diagrams retain no comparison
arrow and define no permutation action.  The same assertion holds in the
opposite category.
\end{lemma}

\begin{proof}
Every two orders of \(P\) are related by adjacent transpositions.  At an
adjacent transposition, the preceding entries determine one subset \(B\),
and the affected two-factor block is exactly one instance of
\eqref{common:eq-abstract-literal-square}; all exterior factors have the same
typed endpoints.  Repeated substitution proves order independence.

Applying the same equality twice gives the involutive loop.  Replacements in
disjoint pairs of positions commute because they produce the same labelled
factors with the same preceding subsets.  For three consecutive labels, the
two sequences of three adjacent replacements begin with the same expression
and end with the same reversed expression; every intermediate edge is an
instance of \eqref{common:eq-abstract-literal-square}.  Transitivity of
literal equality closes the two routes.  No new arrow has been constructed.
Passing to the opposite category proves the final statement.
\end{proof}

\section{Fixed-site local phase calculus and weighted table}
\label{fixed:sec-local-calculus}

The local calculation isolates the only place where the two phase choices can
interact.  Once the old surface and the unused sites are treated as
spectators, the problem becomes a calculation in one marked one-holed torus,
with the Walker weight kept alongside the supported mapping class.

Work in the attachment-state Boolean chart of
\cref{common:sec-walker-data}.  Fix \(I\subseteq[k]\) and a label
\(i\notin I\), and abbreviate
\[
 X_I:=\Sigma_I^{\mathrm{out}},
 \qquad
 Y_{i,I}:=\Sigma_{I\cup\{i\}}^{\mathrm{out}}.
\]
The old surface, the handles indexed by \(I\), and every unused disk are
spectators.  We use the homology and Lagrangian splittings
\eqref{fixed:eq-attachment-homology}--\eqref{fixed:eq-attachment-lagrangian}
and the Walker convention \eqref{common:eq-walker-product}.  Every local
map below is supported in the \(i\)-th handle neighborhood with its complete
marking and is the identity on all spectators.  Products act from the
right, and every displayed integer is a Walker weight rather than a power
of a mapping class.

The elementary compression body and its literal reverse are
\begin{align}
 \mathcal C_{i\mid I}(c)&:
 X_I\longrightarrow Y_{i,I},
 \label{fixed:eq-elementary-forward-local}\\
 \mathcal R_{i\mid I}^{\mathrm{rev}}(r)&:
 Y_{i,I}\longrightarrow X_I.
 \label{fixed:eq-elementary-reverse-local}
\end{align}
Here \(c,r\in\mathbb Z\) are independently assigned weights.  The
superscript on \(\mathcal R^{\mathrm{rev}}\) records the literal reverse family; it
does not say that
\(\mathcal R^{\mathrm{rev}}(r)\) is the actual dagger of
\(\mathcal C(r)\).

Recall that \(T_\gamma\) denotes the right Dehn twist about \(\gamma\).  On the new
one-holed torus fix the exact right-twist word
\begin{equation}
 \varsigma_i=T_{m_i}T_{\ell_i}T_{m_i},
 \qquad
 (\varsigma_i)_*=
 \begin{pmatrix}0&1\\-1&0\end{pmatrix}.
 \label{fixed:eq-exact-slope-local}
\end{equation}
Let \(\sigma_{i\mid I}\) be its extension by the identity over the old
surface and all spectators, and put
\begin{equation}
 \Theta_{i\mid I}(u):=C(\sigma_{i\mid I},u):
 Y_{i,I}\longrightarrow Y_{i,I},
 \qquad
 \mathcal S_{i\mid I}:=\Theta_{i\mid I}(0).
 \label{fixed:eq-slope-cylinder-local}
\end{equation}
Thus
\begin{equation}
 (\sigma_{i\mid I})_*\langle m_i\rangle
 =\langle\ell_i\rangle,
 \qquad
 (\sigma_{i\mid I})_*^{-1}\langle m_i\rangle
 =\langle\ell_i\rangle,
 \label{fixed:eq-slope-lines-local}
\end{equation}
where signs of individual generators disappear only because these are
Lagrangian lines.

Fix the phase and weight vectors
\[
 \begin{aligned}
  &\epsilon,\eta\in\{0,1\}^k,\\
  &\mathbf c,\mathbf r,\mathbf u^+,\mathbf u^-\in\mathbb Z^k.
 \end{aligned}
\]
The weight vectors are independent.  At the chosen label abbreviate
\[
 \begin{aligned}
  e&:=\epsilon_i,&v&:=\eta_i,&c&:=c_i,&r&:=r_i,\\
  u^+&:=u_i^+,&u^-&:=u_i^-.
 \end{aligned}
\]
For these local data define
\begin{align}
 J_{i\mid I}^{0}(c)&:=\mathcal C_{i\mid I}(c),
 \label{fixed:eq-phase-forward-zero}\\
 J_{i\mid I}^{1}(c,u^+)
 &:=
 \Theta_{i\mid I}(u^+)\mathcal C_{i\mid I}(c),
 \label{fixed:eq-phase-forward-one}\\
 R_{i\mid I}^{0}(r)&:=\mathcal R_{i\mid I}^{\mathrm{rev}}(r),
 \label{fixed:eq-phase-reverse-zero}\\
 R_{i\mid I}^{1}(r,u^-)
 &:=
 \mathcal R_{i\mid I}^{\mathrm{rev}}(r)\Theta_{i\mid I}(u^-).
 \label{fixed:eq-phase-reverse-one}
\end{align}
Every \(J_{i\mid I}^{e}\) has type \(X_I\to Y_{i,I}\), and every
\(R_{i\mid I}^{v}\) has type \(Y_{i,I}\to X_I\).
When \(e=0\), the coordinate \(u^+\) is inactive and is ignored; when
\(v=0\), the coordinate \(u^-\) is inactive and is ignored.  The
superscripts \(e,v\) are the only powers in this notation.  Put
\begin{equation}
 \begin{aligned}
  a_i&:=c+eu^+,&
  b_i'&:=r+vu^-,\\
  \text{that is}\qquad
  a_i&=c_i+\epsilon_i u_i^+,&
  b_i'&=r_i+\eta_i u_i^-.
 \end{aligned}
 \label{fixed:eq-elementary-weight-totals}
\end{equation}

\begin{lemma}[Exact elementary phase weights]
\label{fixed:lem-elementary-weights}
The actual Walker weights of
\(J_{i\mid I}^{e}(c,u^+)\) and
\(R_{i\mid I}^{v}(r,u^-)\) are \(a_i\) and \(b_i'\),
respectively.
\end{lemma}

\begin{proof}
 The weight is computed on the one active symplectic plane; all old and
unused summands are spectators.  Phase zero has no internal seam, while phase
one transports the new meridian line through the marked half-turn.  Direct-sum
additivity then reduces the Maslov calculation to the displayed local
correction.

There is no internal seam in a phase-zero arrow.  For a phase-one forward
arrow, direct-sum additivity gives
\begin{align}
 &\mu\!\left(
 \lambda_{I\cup\{i\}},
 \lambda_{I\cup\{i\}},
 (\sigma_{i\mid I})_*^{-1}\lambda_{I\cup\{i\}}
 \right)\notag\\
 &\quad=
 \mu(\lambda_g,\lambda_g,\lambda_g)
 +\sum_{s\in I}
   \mu(\langle m_s\rangle,\langle m_s\rangle,\langle m_s\rangle)
 +\mu(\langle m_i\rangle,\langle m_i\rangle,\langle\ell_i\rangle)
 =0.
 \label{fixed:eq-forward-internal-seam}
\end{align}
For a phase-one reverse arrow the seam is
\begin{align}
 &\mu\!\left(
 (\sigma_{i\mid I})_*\lambda_{I\cup\{i\}},
 \lambda_{I\cup\{i\}},
 \lambda_{I\cup\{i\}}
 \right)\notag\\
 &\quad=
 \mu(\lambda_g,\lambda_g,\lambda_g)
 +\sum_{s\in I}
   \mu(\langle m_s\rangle,\langle m_s\rangle,\langle m_s\rangle)
 +\mu(\langle\ell_i\rangle,\langle m_i\rangle,\langle m_i\rangle)
 =0.
 \label{fixed:eq-reverse-internal-seam}
\end{align}
Every term vanishes by a repeated pair.  Hence the constituent weights add
with no correction, proving the two formulas.
\end{proof}

\subsection{The localized marked half-turn}

Let \(\delta_{i\mid I}\) be the chosen separating curve in the collar of
the \(i\)-th attached one-holed torus.  Let \(d_{i\mid I}\) be the positive
twist about this curve, extended by the identity on the old surface and all
spectators, and write
\begin{equation}
 V_{d_{i\mid I}}:=C(d_{i\mid I},0).
 \label{fixed:eq-retained-disk-twist}
\end{equation}

\begin{proposition}[Relative half-turn localization]
\label{fixed:prop-halfturn}
For every \(I\subseteq[k]\) and \(i\notin I\), the exact relative half-turn
extends across the compression body, fixes the incoming boundary and every
spectator region, and satisfies
\begin{equation}
 \boxed{
 \mathcal S_{i\mid I}^{\,2}\mathcal C_{i\mid I}(0)
 =\mathcal C_{i\mid I}(0).}
 \tag{H1}\label{fixed:eq-H1}
\end{equation}
The equality is literal in the marked Walker Hom set and has weight zero.
\end{proposition}

\paragraph{The local compression model and its reflected reverse.}
Build the compression body in a product neighborhood of the active site,
attach the handle at the two marked feet, and use the explicit reflection to
identify the reverse side.  The co-core supplies the meridian, while the
joining band supplies the framed longitude, so the boundary map and its
marked germ are determined together.

\begin{proof}
Build the local compression body from \(X_I\times[0,1]\) by attaching
\[
 H_i=[-1,1]\times D^2
\]
at the two ordered feet belonging to \(d_i\).  Its co-core is
\(\{0\}\times D^2\), with boundary \(m_i\); the chosen joining band and the
product push-off of the core determine the framed longitude \(\ell_i\).
On \(H_i\) use
\[
 (t,z)\longmapsto(-t,\overline z).
\]
It is orientation preserving, exchanges the ordered feet, preserves the
co-core setwise, and reverses both the core and its product-framed
longitude.  Indeed, reflection of the interval coordinate and complex
conjugation of the disk coordinate each reverse orientation, so their
product preserves the orientation of \(H_i\).  On the two attaching
rectangles these coordinates agree with the prescribed exchange of the
feet.  Extend the map over the joining band by the corresponding
half-turn.  Inside the chosen separating collar, interpolate from this
rotation to the identity while keeping the outer edge of the collar fixed,
and take the identity on \(X_I\times\{0\}\).  The construction is therefore
relative to the incoming boundary and to a full outer collar, rather than
merely up to an unmarked isotopy.  Because the active handle neighborhood
is disjoint from every \(T_s\), \(s\in I\), and from every unused disk, the
extension is pointwise the identity on all spectator regions.

Cutting the outgoing one-holed torus along \(m_i\cup\ell_i\) gives the
marked square determined by the feet and band.  Reading its paired edges in
the fixed positive-twist convention gives the exact relative word
\begin{equation}
 (T_{m_i}T_{\ell_i})^3
 =
 (T_{m_i}T_{\ell_i}T_{m_i})^2
 =\sigma_{i\mid I}^{\,2}.
 \label{fixed:eq-relative-halfturn-word}
\end{equation}
This is stronger than its action on homology.  The homology matrix alone
cannot detect a power of the separating twist.  With the cut square and its
boundary marking fixed, any alternative relative lift with the same
homological action would have the form
\(T_{\delta_{i\mid I}}^q\sigma_{i\mid I}^{\,2}\).  Track one oriented,
product-framed arc crossing the separating collar once.  Squaring the
explicit half-turn rotates the normal framing of this arc through
\(+2\pi\), and hence produces exactly the positive twist
\(T_{\delta_{i\mid I}}\).  The square of the alternative lift would instead
be \(T_{\delta_{i\mid I}}^{2q+1}\).  The separating twist has infinite order
in the relative marked mapping-class group~\cite{FarbMargalit2012}, so
comparison with the constructed square forces \(q=0\).  Thus no
boundary-twist power is hidden in the extension, and the outgoing
restriction is the written relative word, not merely a representative with
the same homology action.

It remains to check the Walker lift.  First, the only correction in the
product defining \(\mathcal S_{i\mid I}^{\,2}\) is
\begin{align}
 &\mu\!\left(
 (\sigma_{i\mid I})_*\lambda_{I\cup\{i\}},
 \lambda_{I\cup\{i\}},
 (\sigma_{i\mid I})_*^{-1}\lambda_{I\cup\{i\}}
 \right)\notag\\
 &\quad=
 \mu(\lambda_g,\lambda_g,\lambda_g)
 +\sum_{s\in I}
   \mu(\langle m_s\rangle,\langle m_s\rangle,\langle m_s\rangle)
 +\mu(\langle\ell_i\rangle,\langle m_i\rangle,\langle\ell_i\rangle)
 =0.
 \label{fixed:eq-halfturn-square-seam}
\end{align}
Thus \(\mathcal S_{i\mid I}^{\,2}\) has weight zero.  Its composition
with the compression body has correction
\begin{align}
 &\mu\!\left(
 \lambda_{I\cup\{i\}},
 \lambda_{I\cup\{i\}},
 (\sigma_{i\mid I})_*^{-2}\lambda_{I\cup\{i\}}
 \right)\notag\\
 &\quad=
 \mu(\lambda_g,\lambda_g,\lambda_g)
 +\sum_{s\in I}
   \mu(\langle m_s\rangle,\langle m_s\rangle,\langle m_s\rangle)
 +\mu(\langle m_i\rangle,\langle m_i\rangle,\langle m_i\rangle)
 =0,
 \label{fixed:eq-forward-halfturn-local-seam}
\end{align}
because \(\sigma_{i\mid I}^{\,2}\) is \(-1\) on the active plane and the
identity on every other summand.  The ordinary relative equality therefore
lifts with no central shift, proving \eqref{fixed:eq-H1}.
\end{proof}

\begin{proposition}[Fourth power and capping-kernel absorption]
\label{fixed:prop-capping}
The exact localized identities
\begin{equation}
 \boxed{\mathcal S_{i\mid I}^{\,4}=V_{d_{i\mid I}}}
 \tag{H2}\label{fixed:eq-H2}
\end{equation}
and
\begin{equation}
 \boxed{
 \mathcal R_{i\mid I}^{\mathrm{rev}}(0)V_{d_{i\mid I}}
 =\mathcal R_{i\mid I}^{\mathrm{rev}}(0)}
 \tag{H3}\label{fixed:eq-H3}
\end{equation}
hold as weight-zero marked Walker morphisms.
\end{proposition}

\paragraph{The two-chain relation and capping.}
The two-chain relation converts the chosen half-turn word into a boundary
twist after taking its fourth power.  The twist bounds the separating disk
that caps the active one-holed torus, so the resulting mapping cylinder is
absorbed by the declared capping kernel.

\begin{proof}
The braid relation for the two curves meeting once and the two-chain
relation in the fixed one-holed-torus marking~\cite{FarbMargalit2012} give
\begin{equation}
 \sigma_{i\mid I}^{\,2}=(T_{m_i}T_{\ell_i})^3,
 \qquad
 \sigma_{i\mid I}^{\,4}
 =(T_{m_i}T_{\ell_i})^6
 =T_{\delta_{i\mid I}}.
 \label{fixed:eq-local-two-chain}
\end{equation}
The first equality is the braid calculation for the three-twist word; the
second is the relative two-chain relation.  The final twist is positive:
the separating curve is unoriented, so the opposite boundary orientations
on its two sides do not invert the ambient right Dehn twist.  Equation
\eqref{fixed:eq-halfturn-square-seam} already shows that the first square
has weight zero.  Squaring it has correction
\begin{align}
 &\mu\!\left(
 (\sigma_{i\mid I})_*^2\lambda_{I\cup\{i\}},
 \lambda_{I\cup\{i\}},
 (\sigma_{i\mid I})_*^{-2}\lambda_{I\cup\{i\}}
 \right)\notag\\
 &\quad=
 \mu(\lambda_g,\lambda_g,\lambda_g)
 +\sum_{s\in I}
   \mu(\langle m_s\rangle,\langle m_s\rangle,\langle m_s\rangle)
 +\mu(\langle m_i\rangle,\langle m_i\rangle,\langle m_i\rangle)
 =0.
 \label{fixed:eq-local-fourth-power-seam}
\end{align}
Hence \eqref{fixed:eq-local-two-chain} lifts exactly to
\eqref{fixed:eq-H2}.

For \eqref{fixed:eq-H3}, take the positive boundary-parallel twist
\(\tau_i\) in the relative \(k\)-disk surface, with weight zero in the
common pulled-back Walker extension of Proposition
\ref{fixed:prop-common-walker-extension}.  Its support is a small
annulus around the \(i\)-th boundary circle.  Capping at the \(i\)-th site
in the high vertex turns this annular twist into the separating twist,
whereas capping by the original disk in the low vertex makes it isotopic to
the identity relative to the remaining marking.  Thus
\[
 e_{I\cup\{i\}}(\tau_i)=d_{i\mid I},
 \qquad
 e_I(\tau_i)=\operatorname{id}_{X_I}.
\]
The twist extends through the literal reverse compression body: the
separating curve bounds the retained compression disk there, and twisting
a collar of that disk realizes the boundary twist in the three-manifold.
After compression the same twist is supported in the capped disk and is
trivial on the lower boundary.  The extension is supported in the active
handle region and fixes both endpoint markings elsewhere.  The equality of
the underlying relative cobordisms is therefore
\[
 \mathcal R_{i\mid I}^{\mathrm{rev}}(0)C(d_{i\mid I},0)
 =
 C(\operatorname{id}_{X_I},0)
 \mathcal R_{i\mid I}^{\mathrm{rev}}(0).
\]
The two Walker interfaces are, respectively,
\begin{align*}
 &\mu\!\left(
 (d_{i\mid I})_*\lambda_{I\cup\{i\}},
 \lambda_{I\cup\{i\}},
 \lambda_{I\cup\{i\}}
 \right)=0,\\
 &\mu(\lambda_I,\lambda_I,\lambda_I)=0.
\end{align*}
Here \(d_{i\mid I}\) is separating and acts trivially on first homology.
Thus the relative covariance equality has no central correction and is
exactly \eqref{fixed:eq-H3}.  This argument localizes the capping-kernel
mechanism at the typed vertex; it does not import an arbitrary-genus
half-turn identity.
\end{proof}

\begin{proposition}[Inverse and positive reverse absorption]
\label{fixed:prop-reverse-absorption}
One has
\begin{equation}
 \boxed{
 \mathcal R_{i\mid I}^{\mathrm{rev}}(0)
 \mathcal S_{i\mid I}^{-2}
 =\mathcal R_{i\mid I}^{\mathrm{rev}}(0)}
 \tag{H4}\label{fixed:eq-H4}
\end{equation}
and
\begin{equation}
 \boxed{
 \mathcal R_{i\mid I}^{\mathrm{rev}}(0)
 \mathcal S_{i\mid I}^{2}
 =\mathcal R_{i\mid I}^{\mathrm{rev}}(0).}
 \tag{H5}\label{fixed:eq-H5}
\end{equation}
The same identities hold after assigning an arbitrary weight \(r\) to the
reverse handle.
\end{proposition}

\begin{proof}
 Reverse the actual marked cobordism, rather than rewriting its homology row.
Contravariance reverses the boundary order, and the interface Maslov term is
zero because the transported active line agrees with the declared line at
the seam.  The same argument handles both phase choices.

Actual orientation reversal of \eqref{fixed:eq-H1} reverses the order,
inverts the outgoing cylinder, and negates the zero weight.  It gives
\eqref{fixed:eq-H4}.  Its interface correction is
\[
 \mu\!\left(
 (\sigma_{i\mid I})_*^{-2}\lambda_{I\cup\{i\}},
 \lambda_{I\cup\{i\}},
 \lambda_{I\cup\{i\}}
 \right)=0
\]
by the same old/spectator/active direct-sum splitting as
\eqref{fixed:eq-forward-halfturn-local-seam}.

Now use the fourth power rather than identifying the half-turn square with
the identity:
\begin{align}
 \mathcal R_{i\mid I}^{\mathrm{rev}}(0)\mathcal S_{i\mid I}^{2}
 &=
 \mathcal R_{i\mid I}^{\mathrm{rev}}(0)
 \mathcal S_{i\mid I}^{-2}\mathcal S_{i\mid I}^{4}\notag\\
 &=
 \mathcal R_{i\mid I}^{\mathrm{rev}}(0)V_{d_{i\mid I}}\notag\\
 &=
 \mathcal R_{i\mid I}^{\mathrm{rev}}(0).
 \label{fixed:eq-positive-absorption-calculation}
\end{align}
All even powers preserve the declared Lagrangian, so the displayed
reassociation introduces no Maslov correction.  The last equality is
\eqref{fixed:eq-H3}.  A central weight shift on the reverse handle passes
unchanged through the same zero-seam calculation, proving the assertion for
arbitrary \(r\).  Neither equation asserts
\(\mathcal S_{i\mid I}^{2}=1\); indeed
\(\mathcal S_{i\mid I}^{4}=V_{d_{i\mid I}}\) retains the nontrivial
separating twist.
\end{proof}

\subsection{Actual elementary source dagger}

Actual source orientation reversal keeps the fixed endpoint Lagrangians
fixed.  It reverses the arrow and negates its Walker weight.  Thus, for the
exact slope cylinder,
\begin{equation}
 \boxed{
 \Theta_{i\mid I}(u)^\dagger
 =C(\sigma_{i\mid I}^{-1},-u).}
 \tag{H6}\label{fixed:eq-H6}
\end{equation}
In particular, the right side is not \(\Theta_{i\mid I}(-u)\).  The two mapping
classes have the same image of the meridian as an unoriented line, but they
are distinct relative marked mapping classes.
The preferred inverse cylinder is nevertheless
\[
 \mathcal S_{i\mid I}^{-1}
 =C(\sigma_{i\mid I}^{-1},0),
\]
because its product with \(\mathcal S_{i\mid I}\) has active correction
\(\mu(\langle\ell_i\rangle,\langle m_i\rangle,
\langle\ell_i\rangle)=0\), while every spectator contribution has a
repeated pair.

\Needspace{4\baselineskip}
\begin{proposition}[Elementary phase-arrow dagger]
\label{fixed:prop-elementary-dagger}
For \(e,v\in\{0,1\}\), with inactive slope coordinates ignored,
\begin{align}
 \boxed{
 \bigl(J_{i\mid I}^{e}(c,u^+)\bigr)^\dagger
 =
 R_{i\mid I}^{e}(-c,-u^+)}
 \tag{H7}\label{fixed:eq-H7}\\
 \boxed{
 \bigl(R_{i\mid I}^{v}(r,u^-)\bigr)^\dagger
 =
 J_{i\mid I}^{v}(-r,-u^-).}
 \tag{H8}\label{fixed:eq-H8}
\end{align}
The weights on the two sides are, respectively, \(-a_i\) and \(-b_i'\).
\end{proposition}

\paragraph{Source reversal and the dagger identities.}
Source reversal is applied only after the elementary compression and reverse
families have been constructed.  The local dagger identities follow from
orientation reversal of the marked product model, with weight negation and
the written factor order retained.

\begin{proof}
For phase zero, actual orientation reversal of the weighted compression
body gives
\[
 \mathcal C_{i\mid I}(c)^\dagger
 =\mathcal R_{i\mid I}^{\mathrm{rev}}(-c),
 \qquad
 \bigl(\mathcal R_{i\mid I}^{\mathrm{rev}}(r)\bigr)^\dagger
 =\mathcal C_{i\mid I}(-r).
\]

For phase one, contravariance and \eqref{fixed:eq-H6} first give the
literal formulas
\begin{align}
 \bigl(\Theta_{i\mid I}(u^+)\mathcal C_{i\mid I}(c)\bigr)^\dagger
 &=
 \mathcal R_{i\mid I}^{\mathrm{rev}}(-c)
 C(\sigma_{i\mid I}^{-1},-u^+),
 \label{fixed:eq-forward-phase-literal-dagger}\\
 \bigl(\mathcal R_{i\mid I}^{\mathrm{rev}}(r)
 \Theta_{i\mid I}(u^-)\bigr)^\dagger
 &=
 C(\sigma_{i\mid I}^{-1},-u^-)
 \mathcal C_{i\mid I}(-r).
 \label{fixed:eq-reverse-phase-literal-dagger}
\end{align}
The proved absorptions, not an equality of slope generators, now give
\begin{align}
 \mathcal R_{i\mid I}^{\mathrm{rev}}(0)\mathcal S_{i\mid I}^{-1}
 &=
 \mathcal R_{i\mid I}^{\mathrm{rev}}(0)\mathcal S_{i\mid I},
 \label{fixed:eq-reverse-inverse-slope-absorption}\\
 \mathcal S_{i\mid I}^{-1}\mathcal C_{i\mid I}(0)
 &=
 \mathcal S_{i\mid I}\mathcal C_{i\mid I}(0).
 \label{fixed:eq-forward-inverse-slope-absorption}
\end{align}
Indeed, the first follows by multiplying
\(\mathcal R^{\mathrm{rev}}\mathcal S^2=\mathcal R^{\mathrm{rev}}\) on the right by
\(\mathcal S^{-1}\), and the second follows by applying
\(\mathcal S^{-1}\) on the left to
\(\mathcal S^2\mathcal C=\mathcal C\).

Both signs of the slope have zero handle seam.  Explicitly, the active
summand in the first equality is
\[
 \mu(\langle\ell_i\rangle,\langle m_i\rangle,
     \langle m_i\rangle)=0,
\]
because both \(\sigma_{i\mid I}\) and
\(\sigma_{i\mid I}^{-1}\) carry the meridian line to the longitude line.
For the second equality it is
\[
 \mu(\langle m_i\rangle,\langle m_i\rangle,
     \langle\ell_i\rangle)=0.
\]
The old and spectator summands contain three equal entries.  Consequently
central shifts may be restored in
\eqref{fixed:eq-reverse-inverse-slope-absorption} and
\eqref{fixed:eq-forward-inverse-slope-absorption} without changing either
weight.  Equations
\eqref{fixed:eq-forward-phase-literal-dagger} and
\eqref{fixed:eq-reverse-phase-literal-dagger} therefore become the
phase-one instances of \eqref{fixed:eq-H7} and
\eqref{fixed:eq-H8}.  Lemma
\ref{fixed:lem-elementary-weights} shows that the common weights are
\(-c-u^+=-a_i\) and \(-r-u^-=-b_i'\).
\end{proof}

\subsection{The complete weighted same-site table}

Define the preferred local double in its actual endpoint Hom set by
\begin{equation}
 \mathcal D_{i\mid I}(0)
 :=
 R_{i\mid I}^{0}(0)J_{i\mid I}^{0}(0)
 =
 \mathcal R_{i\mid I}^{\mathrm{rev}}(0)\mathcal C_{i\mid I}(0)
 \in\operatorname{End}(X_I).
 \tag{L0}\label{fixed:eq-L0}
\end{equation}
For \(n\in\mathbb Z\), \(\mathcal D_{i\mid I}(n)\) denotes the same marked
cobordism with total Walker weight \(n\).  This is a central weight shift
inside \(\operatorname{End}(X_I)\); it is not an operator that has been
identified across different labels or subset vertices.

For the fixed local phases \(e,v\), put
\begin{equation}
 n_i:=a_i+b_i'
 =c+r+eu^++vu^-.
 \tag{L1}\label{fixed:eq-L1}
\end{equation}

\Needspace{4\baselineskip}
\begin{theorem}[Weighted local phase table]
\label{fixed:thm-local-table}
For every \(I\subseteq[k]\), \(i\notin I\), every
\(e,v\in\{0,1\}\), and every active constituent integer weight,
\begin{equation}
 \boxed{
 R_{i\mid I}^{v}(r,u^-)
 J_{i\mid I}^{e}(c,u^+)
 =
 \begin{cases}
  \mathcal D_{i\mid I}(n_i),&e=v,\\
  C(\operatorname{id}_{X_I},n_i),&e\ne v.
 \end{cases}}
 \tag{L2}\label{fixed:eq-L2}
\end{equation}
At preferred weight zero this is
\begin{equation}
 \begin{array}{c|cc}
  &e=0&e=1\\ \hline
  v=0&\mathcal D&1\\
  v=1&1&\mathcal D
 \end{array}.
 \tag{L3}\label{fixed:eq-L3}
\end{equation}
Here the table entries abbreviate
\(\mathcal D=\mathcal D_{i\mid I}(0)\) and
\(1=C(\operatorname{id}_{X_I},0)\).
\end{theorem}

\paragraph{Matching phases in the common seam.}
Transport the low-end and high-end Lagrangian lines into one common seam
calculation.  Matching phases cancel the active slope change and leave the
local double; mismatching phases leave the identity on the spectator surface.
The topology of the matching entry is then determined by the same marked
one-holed-torus model.

\begin{proof}
\emph{Seam and weight.}
We first calculate the gluing seam independently of the topology.  The
line transported to the high endpoint by the forward phase arrow is
\[
 L_J^e=
 \begin{cases}
  \langle m_i\rangle,&e=0,\\
  \langle\ell_i\rangle,&e=1,
 \end{cases}
\]
and the line inverse-transported from the low endpoint by the reverse phase
arrow is
\[
 L_R^v=
 \begin{cases}
  \langle m_i\rangle,&v=0,\\
  \langle\ell_i\rangle,&v=1.
 \end{cases}
\]
These statements use the exact cylinder
\(\sigma_{i\mid I}\); they are not definitions made from the desired
table.  On the old surface and on each \(s\in I\), the corresponding three
entries are \(\lambda_g,\lambda_g,\lambda_g\) and
\(\langle m_s\rangle,\langle m_s\rangle,\langle m_s\rangle\).
The four active-plane seams are therefore
\begin{equation}
 \begin{array}{c|cc}
 &e=0&e=1\\ \hline
 v=0&
 \mu(\langle m_i\rangle,\langle m_i\rangle,\langle m_i\rangle)&
 \mu(\langle\ell_i\rangle,\langle m_i\rangle,\langle m_i\rangle)\\[2pt]
 v=1&
 \mu(\langle m_i\rangle,\langle m_i\rangle,\langle\ell_i\rangle)&
 \mu(\langle\ell_i\rangle,\langle m_i\rangle,\langle\ell_i\rangle)
 \end{array}
 =0.
 \tag{L4}\label{fixed:eq-L4}
\end{equation}
In particular, the \((e,v)=(1,1)\) seam is the two-slope seam
\[
 \mu(\langle\ell_i\rangle,\langle m_i\rangle,
     \langle\ell_i\rangle)=0;
\]
it is not omitted or replaced by a parity slogan.  Together with
\eqref{fixed:eq-forward-internal-seam} and
\eqref{fixed:eq-reverse-internal-seam}, this proves that every
constituent weight contributes exactly once and that the total is \(n_i\).

\emph{Matching phases.}
It remains to identify the four underlying marked cobordisms.  At preferred
weight zero their right-factor-first words are
\begin{equation}
 \begin{array}{c|cc}
 &e=0&e=1\\ \hline
 v=0&
 \mathcal R^{\mathrm{rev}}\mathcal C&
 \mathcal R^{\mathrm{rev}}\mathcal S\mathcal C\\
 v=1&
 \mathcal R^{\mathrm{rev}}\mathcal S\mathcal C&
 \mathcal R^{\mathrm{rev}}\mathcal S^2\mathcal C,
 \end{array}
 \label{fixed:eq-four-local-words}
\end{equation}
where every symbol in this display carries the fixed tag \(i\mid I\).
The first word is \(\mathcal D_{i\mid I}(0)\).  The last word is the same double,
because either
\(\mathcal S^2\mathcal C=\mathcal C\) by
\eqref{fixed:eq-H1}, or
\(\mathcal R^{\mathrm{rev}}\mathcal S^2=\mathcal R^{\mathrm{rev}}\) by
\eqref{fixed:eq-H5}.  Thus the \((1,1)\) entry is \(\mathcal D\), not the
identity.

\emph{Mismatching phases.}
For either mismatch, the common middle word is
\(\mathcal R^{\mathrm{rev}}\mathcal S\mathcal C\).  We now identify it with the
actual product relative to both endpoint markings.  Before the slope is
inserted, the return compression disk has boundary \(m_i\).  Pulling that
boundary through the exact word
\(T_{m_i}T_{\ell_i}T_{m_i}\) gives the actual product-framed longitude, not
only its homology class, and this curve meets the belt meridian once.  Take
a small neighborhood of the ordered feet, joining band, one-handle, and
return compression disk.  In these coordinates the return attaching curve
crosses the belt circle exactly once and its normal framing is the product
framing.  The standard local cancellation deletes the one-handle and the
return two-handle inside this neighborhood while leaving the complement
and both endpoint collars fixed.

\emph{Excluding a boundary twist.}
This is an exact marked cancellation, not a conclusion from the
intersection number alone: the attaching feet, band, co-core, actual
curves, and product normal have all been retained.  To see that no relative
boundary twist remains, cut the local one-holed torus along
\(m_i\cup\ell_i\).  The written three-twist word carries the marked
meridian edge to the marked longitude edge with the collar framing fixed by
the same crossing arc used in the proof of Proposition
\ref{fixed:prop-halfturn}.  A word differing by
\(T_{\delta_{i\mid I}}^q\) would turn that framed arc through an additional
\(2\pi q\), whereas the explicit word has \(q=0\).  The cancellation is
therefore the product \(X_I\times[0,1]\) with its fixed endpoint
parameterizations.  It follows that
\[
 \mathcal R_{i\mid I}^{\mathrm{rev}}(0)
 \mathcal S_{i\mid I}\mathcal C_{i\mid I}(0)
 =C(\operatorname{id}_{X_I},0).
\]
\emph{Restoring the weight.}
Both mismatch entries use this same actual word; only the label-attached
phase bookkeeping says whether the slope belongs to the forward or reverse
constituent.  Restoring the already calculated weight \(n_i\) proves all
four cases of \eqref{fixed:eq-L2}, and
\eqref{fixed:eq-L3} is its zero-weight specialization.
\end{proof}

\begin{proposition}[Bare local topology and first-homology separation]
\label{fixed:prop-local-topology}
For every \(n\in\mathbb Z\),
\begin{equation}
 \boxed{
 \mathcal D_{i\mid I}(n)
 \cong
 C(\operatorname{id}_{X_I},n)
 \mathbin{\#}(S^1\times S^2,0).}
 \tag{L5}\label{fixed:eq-L5}
\end{equation}
Consequently,
\begin{equation}
 \boxed{
 \mathcal D_{i\mid I}(n)
 \ne C(\operatorname{id}_{X_I},m)
 \quad\text{for all }m,n\in\mathbb Z.}
 \tag{L6}\label{fixed:eq-L6}
\end{equation}
\end{proposition}

\paragraph{The separating-sphere identification of the double.}
Close a regular neighborhood of the active forward--reverse pair by its
separating collar.  The exterior remains a product, while the interior is
the genus-one meridian-to-meridian double, which is \(S^1\times S^2\).
This separates the local topological contribution from the boundary
marking and Walker-weight bookkeeping.

\begin{proof}
\emph{The enclosed local piece.}
Use the chosen separating collar to close the boundary of a regular
neighborhood of the active forward--reverse handle pair.  The resulting
two-sphere encloses only the \(i\)-th handle region because the exterior
product structure is fixed throughout the composite.  Outside that sphere
the bare double
\(\mathcal R_{i\mid I}^{\mathrm{rev}}\mathcal C_{i\mid I}\) is the product on
\(X_I\).  Inside it, the forward and return compression disks have the
same marked meridian \(m_i\).  Equivalently, the two punctured solid tori
are glued meridian to meridian.  This is the genus-one Heegaard description
of \(S^1\times S^2\), rather than the meridian-to-longitude gluing that
would give the cancelling local product.  The incoming and outgoing local
interfaces account for the two removed balls, so the enclosed marked piece is
\(S^1\times S^2\) with two open balls removed.  Gluing it back to the
exterior product is precisely an interior connected sum and gives the
ordinary relative cobordism decomposition in \eqref{fixed:eq-L5}.

\emph{Walker weight.}
Its Walker seam is
\[
 \mu(\langle m_i\rangle,\langle m_i\rangle,
     \langle m_i\rangle)=0,
\]
and the old and spectator terms also have three equal entries.  The
separating sphere has zero first homology and creates no further Maslov
term.  Hence the complete weight \(n\) may be placed on the product
cylinder and the closed summand may be recorded at weight zero, proving the
extended statement \eqref{fixed:eq-L5}.

\emph{Homological separation.}
Let \(g_I=g+|I|\) be the genus of \(X_I\).  The underlying identity cylinder
has
\[
 \beta_1(X_I\times[0,1])=2g_I,
\]
whereas connected sum in the interior with \(S^1\times S^2\) gives
\[
 \beta_1\!\left(
 (X_I\times[0,1])\mathbin{\#}(S^1\times S^2)
 \right)=2g_I+1.
\]
Walker weight does not change the underlying three-manifold.  Therefore no
choice of \(m,n\) can make the two marked extended cobordisms equal, which
proves \eqref{fixed:eq-L6}.
\end{proof}

\begin{remark}[Scope of the local calculation]
\label{fixed:rem-local-scope}
Every equality in this section was proved in a fixed marked Walker Hom set
from the handle model, the exact slope word, relative covariance, and
explicit Maslov calculations.  No target matrix, target faithfulness,
finite-dimensional value, or physical TQFT was used.  The argument proves
no interchange between different sites, no order independence, and no
global connected-sum theorem; those questions require the disjoint-support
calculus of the next section.  It makes no statement for repeated,
overlapping, nested, moved, or relabelled sites, and uses no refined
genus-at-least-three carrier.  It also never identifies
\(\mathcal S_{i\mid I}^2\) with the identity or
\(\sigma_{i\mid I}^{-1}\) with \(\sigma_{i\mid I}\).
\end{remark}

\section{Fixed-site interchange, attachment orders, and completed traces}
\label{fixed:sec-order-traces}

The preceding local table answers one site at a time; this section explains
why those local answers can be assembled in any order.  The key issue is not
the commutativity of disjoint supports alone, but the preservation of subset
tags, endpoint markings, and Walker weights while the history is reordered.

First establish the local interchange identities for bare, phased, forward,
and reverse arrows while retaining every site tag and weight.  Next use these
adjacent swaps to compare tagged order words inside their fixed Hom sets; the
result is an equality-only closure, not a new global groupoid assertion.  Then
compute the homological relations and Walker seams for the ordered histories,
including both internal and inter-factor phase corrections.  Finally replace
those ordered histories by the independently constructed simultaneous trace,
which is the geometric input used by the later match-count argument.

Throughout this section composition is right-factor first.  We use the
localized arrows proved in the preceding section, with the types
\[
 J_{i\mid I}^{e}:\Sigma_I^{\mathrm{out}}\longrightarrow
 \Sigma_{I\cup\{i\}}^{\mathrm{out}},
 \qquad
 R_{i\mid I}^{v}:\Sigma_{I\cup\{i\}}^{\mathrm{out}}\longrightarrow
 \Sigma_I^{\mathrm{out}}.
\]
Their actual Walker weights are
\[
 a_i=c_i+e u_i^+,
 \qquad
 b_i'=r_i+v u_i^-,
\]
where an inactive slope coordinate is absent, not a zero-weight additional
arrow.  We also use only the already proved elementary handle-arrow dagger
identities
\[
 \bigl(J_{i\mid I}^{e}(c_i,u_i^+)\bigr)^\dagger
 =R_{i\mid I}^{e}(-c_i,-u_i^+),
 \qquad
 \bigl(R_{i\mid I}^{v}(r_i,u_i^-)\bigr)^\dagger
 =J_{i\mid I}^{v}(-r_i,-u_i^-),
\]
and the already proved weighted same-site table.  In particular, no global
dagger formula and no order-independent trace is an input below.

For a bit \(q\in\{0,1\}\), put
\begin{equation}
 L_s^q:=
 \begin{cases}
  \langle m_s\rangle,&q=0,\\
  \langle\ell_s\rangle,&q=1.
 \end{cases}
 \label{fixed:eq-phase-line}
\end{equation}
The sign with which the half-turn sends \(m_s\) to \(\ell_s\) is irrelevant
for this one-di\-men\-sional subspace.  This notation does not identify the
marked mapping classes \(\sigma_s\) and \(\sigma_s^{-1}\).

\begin{proposition}[Disjoint-support interchange]
\label{fixed:prop-disjoint-support-interchange}
Let \(I\subseteq[k]\) and let \(i,j\notin I\) be distinct.  For arbitrary
independent integers \(r_i,r_j,u_i,u_j\), the following are literal
equalities of marked Walker extended cobordisms.  The bare reverse handles
satisfy
\begin{align}
 &\mathcal R_{i\mid I}^{\mathrm{rev}}(r_i)
  \mathcal R_{j\mid I\cup\{i\}}^{\mathrm{rev}}(r_j)
 \notag\\
 &\qquad=
  \mathcal R_{j\mid I}^{\mathrm{rev}}(r_j)
  \mathcal R_{i\mid I\cup\{j\}}^{\mathrm{rev}}(r_i)
 :\Sigma_{I\cup\{i,j\}}^{\mathrm{out}}
  \longrightarrow\Sigma_I^{\mathrm{out}},
 \label{fixed:eq-disjoint-bare-reverse}
\end{align}
with common weight \(r_i+r_j\).  On the common high surface, the slope
cylinders satisfy
\begin{align}
 &\Theta_{i\mid I\cup\{j\}}(u_i)
  \Theta_{j\mid I\cup\{i\}}(u_j)
 \notag\\
 &\qquad=
  \Theta_{j\mid I\cup\{i\}}(u_j)
  \Theta_{i\mid I\cup\{j\}}(u_i)
 \in\operatorname{End}
  (\Sigma_{I\cup\{i,j\}}^{\mathrm{out}}),
 \label{fixed:eq-disjoint-slopes}
\end{align}
with common weight \(u_i+u_j\).  A slope cylinder also passes through the
reverse compression at the other site:
\begin{align}
 &\Theta_{i\mid I}(u_i)
  \mathcal R_{j\mid I\cup\{i\}}^{\mathrm{rev}}(r_j)
 \notag\\
 &\qquad=
  \mathcal R_{j\mid I\cup\{i\}}^{\mathrm{rev}}(r_j)
  \Theta_{i\mid I\cup\{j\}}(u_i)
 :\Sigma_{I\cup\{i,j\}}^{\mathrm{out}}
  \longrightarrow\Sigma_{I\cup\{i\}}^{\mathrm{out}},
 \label{fixed:eq-disjoint-slope-reverse}
\end{align}
with common weight \(u_i+r_j\).

For a generic attachment state \(I'\subseteq[k]\setminus\{s\}\), define
the slope-corrected reverse at a site by
\[
 \mathcal R_{s\mid I'}^{\sigma}(r_s,u_s)
 :=\mathcal R_{s\mid I'}^{\mathrm{rev}}(r_s)\Theta_{s\mid I'}(u_s).
\]
Then
\begin{align}
 &\mathcal R_{i\mid I}^{\sigma}(r_i,u_i)
  \mathcal R_{j\mid I\cup\{i\}}^{\sigma}(r_j,u_j)
 \notag\\
 &\qquad=
  \mathcal R_{j\mid I}^{\sigma}(r_j,u_j)
  \mathcal R_{i\mid I\cup\{j\}}^{\sigma}(r_i,u_i)
 :\Sigma_{I\cup\{i,j\}}^{\mathrm{out}}
  \longrightarrow\Sigma_I^{\mathrm{out}},
 \label{fixed:eq-disjoint-corrected-reverse}
\end{align}
with common weight \(r_i+r_j+u_i+u_j\).  Every equality fixes the old
surface, every attached spectator, and every unused disk, and it preserves
the label attached to each weight.
\end{proposition}

\paragraph{Disjoint supports and the Walker seam.}
Because the two active neighborhoods are disjoint, the geometric maps commute
on the local pieces.  The remaining issue is the Walker seam: old, attached,
and unused spectators contribute repeated Lagrangian lines, so only the two
active planes require a direct check.

\begin{proof}
All active maps are supported in disjoint neighborhoods of the \(i\)- and
\(j\)-sites.  On an already attached spectator plane, the incoming,
declared, transported, and outgoing lines are all
\(\langle m_s\rangle\), so direct-sum additivity contributes only
\[
 \mu(\langle m_s\rangle,\langle m_s\rangle,
     \langle m_s\rangle)=0.
\]
An unused disk contributes no symplectic plane, and each active map extends
by the identity near its boundary circle.  It is therefore enough to check
the two active sites, while retaining the fixed endpoint parameterizations.

The two bare reverse traces remove handles in disjoint labelled regions.
Exchanging their critical heights gives a diffeomorphism relative to both
boundary parameterizations and preserves each handle label.  In the two
orders the Walker interface triples are, respectively,
\[
 \mu(\lambda_{I\cup\{i\}},\lambda_{I\cup\{i\}},
     \lambda_{I\cup\{i\}})=0,
 \qquad
 \mu(\lambda_{I\cup\{j\}},\lambda_{I\cup\{j\}},
     \lambda_{I\cup\{j\}})=0.
\]
Thus the underlying marked equality lifts with weight \(r_i+r_j\), proving
\eqref{fixed:eq-disjoint-bare-reverse}.

The two slope mapping classes have disjoint supports and commute.  For the
order on the left of \eqref{fixed:eq-disjoint-slopes}, the Walker
correction splits as
\begin{align*}
 &\mu(\lambda_g,\lambda_g,\lambda_g)
 +\sum_{s\in I}
   \mu(\langle m_s\rangle,\langle m_s\rangle,
       \langle m_s\rangle)\\
 &\qquad
 +\mu(\langle m_i\rangle,\langle m_i\rangle,
      \langle\ell_i\rangle)
 +\mu(\langle\ell_j\rangle,\langle m_j\rangle,
      \langle m_j\rangle)=0.
\end{align*}
For the opposite order, the last two terms are
\[
 \mu(\langle\ell_i\rangle,\langle m_i\rangle,
     \langle m_i\rangle)
 +\mu(\langle m_j\rangle,\langle m_j\rangle,
     \langle\ell_j\rangle)=0.
\]
Hence both products retain weight \(u_i+u_j\), proving
\eqref{fixed:eq-disjoint-slopes}.

Because \(i\ne j\), the mapping class supported at \(i\) extends by the
identity across the reverse compression that removes the \(j\)-handle.
This gives the underlying relative-boundary equality in
\eqref{fixed:eq-disjoint-slope-reverse}.  Its two Walker corrections are
\begin{align*}
 &\mu\bigl((\sigma_{i\mid I\cup\{j\}})_*
            \lambda_{I\cup\{i,j\}},
            \lambda_{I\cup\{i,j\}},
            \lambda_{I\cup\{i,j\}}\bigr)=0,\\
 &\mu\bigl(\lambda_{I\cup\{i\}},
            \lambda_{I\cup\{i\}},
            (\sigma_{i\mid I})_*^{-1}
            \lambda_{I\cup\{i\}}\bigr)=0.
\end{align*}
Each has a repeated pair, so both sides have weight \(u_i+r_j\).

Finally, expand both corrected reverses.  The preceding three identities
give the typed calculation
\begin{align*}
 &\mathcal R_{i\mid I}^{\mathrm{rev}}(r_i)\Theta_{i\mid I}(u_i)
  \mathcal R_{j\mid I\cup\{i\}}^{\mathrm{rev}}(r_j)
  \Theta_{j\mid I\cup\{i\}}(u_j)\\
 &\quad=
  \mathcal R_{i\mid I}^{\mathrm{rev}}(r_i)
  \mathcal R_{j\mid I\cup\{i\}}^{\mathrm{rev}}(r_j)
  \Theta_{i\mid I\cup\{j\}}(u_i)
  \Theta_{j\mid I\cup\{i\}}(u_j)\\
 &\quad=
  \mathcal R_{j\mid I}^{\mathrm{rev}}(r_j)
  \mathcal R_{i\mid I\cup\{j\}}^{\mathrm{rev}}(r_i)
  \Theta_{j\mid I\cup\{i\}}(u_j)
  \Theta_{i\mid I\cup\{j\}}(u_i)\\
 &\quad=
  \mathcal R_{j\mid I}^{\mathrm{rev}}(r_j)\Theta_{j\mid I}(u_j)
  \mathcal R_{i\mid I\cup\{j\}}^{\mathrm{rev}}(r_i)
  \Theta_{i\mid I\cup\{j\}}(u_i).
\end{align*}
The first and last steps use
\eqref{fixed:eq-disjoint-slope-reverse}; the middle step uses
\eqref{fixed:eq-disjoint-bare-reverse} and
\eqref{fixed:eq-disjoint-slopes}.  Every interface correction has already
been computed, so the common weight is
\(r_i+r_j+u_i+u_j\).  This proves
\eqref{fixed:eq-disjoint-corrected-reverse}.
\end{proof}

\Needspace{4\baselineskip}
\subsection{Heterogeneous adjacent swaps}

\begin{theorem}[Fixed-site heterogeneous phase interchange]
\label{fixed:thm-interchange}
\textup{(R)} Let \(I\subseteq[k]\) and let \(i,j\notin I\) be distinct.  For every
\((\eta_i,\eta_j)\in\{0,1\}^2\), one has the typed equality
\begin{align}
 &R_{i\mid I}^{\eta_i}
  R_{j\mid I\cup\{i\}}^{\eta_j}
 \notag\\
 &\qquad=
 R_{j\mid I}^{\eta_j}
 R_{i\mid I\cup\{j\}}^{\eta_i}
 :\Sigma_{I\cup\{i,j\}}^{\mathrm{out}}
  \longrightarrow\Sigma_I^{\mathrm{out}}.
 \label{fixed:eq-I0}
\end{align}
The common Walker weight is
\begin{equation}
 b_i'+b_j'=r_i+r_j+\eta_i u_i^-+\eta_j u_j^-.
 \label{fixed:eq-I0-weight}
\end{equation}
Here and below a phase-zero factor has only its handle-weight argument,
whereas a phase-one factor has its handle and active slope-weight arguments.

\par\smallskip
\textup{(F)} Under the same hypotheses, for every
\((\epsilon_i,\epsilon_j)\in\{0,1\}^2\),
\begin{align}
 &J_{j\mid I\cup\{i\}}^{\epsilon_j}
  J_{i\mid I}^{\epsilon_i}
 \notag\\
 &\qquad=
 J_{i\mid I\cup\{j\}}^{\epsilon_i}
 J_{j\mid I}^{\epsilon_j}
 :\Sigma_I^{\mathrm{out}}
  \longrightarrow\Sigma_{I\cup\{i,j\}}^{\mathrm{out}}.
 \label{fixed:eq-I1}
\end{align}
The common Walker weight is
\begin{equation}
 a_i+a_j=c_i+c_j+\epsilon_i u_i^++\epsilon_j u_j^+.
 \label{fixed:eq-I1-weight}
\end{equation}
The phase-dependent argument convention is the one stated after
\eqref{fixed:eq-I0}; in particular no inactive \(u_s^+\) is passed to a
phase-zero arrow.

\end{theorem}

\paragraph{Four local phase cases and source reversal.}
Prove the reverse interchange in the four phase cases, keeping the subset
tags visible.  The mixed cases move a slope cylinder only across the
different-site reverse handle; source reversal then supplies the forward
interchange with the correct factor order and weight.

\begin{proof}[Proof of the reverse relations]
We prove the four cases before using any order theorem.

If \((\eta_i,\eta_j)=(0,0)\), equation
\eqref{fixed:eq-I0} is
\eqref{fixed:eq-disjoint-bare-reverse}, with its full subset tags and
common weight \(r_i+r_j\).

If \((\eta_i,\eta_j)=(1,1)\), expand both phase-one arrows as
\(R^1=\mathcal R^{\mathrm{rev}} \Theta\).  Equation
\eqref{fixed:eq-disjoint-corrected-reverse}, with
\(u_s=u_s^-\), gives the required equality and common weight
\(r_i+r_j+u_i^-+u_j^-\).  Thus this case uses the exact slope words and not
an assertion that a half-turn squares to the identity.

For \((\eta_i,\eta_j)=(0,1)\), all subset tags are visible in the following
calculation:
\begin{align*}
 &\mathcal R_{i\mid I}^{\mathrm{rev}}(r_i)
  \mathcal R_{j\mid I\cup\{i\}}^{\mathrm{rev}}(r_j)
  \Theta_{j\mid I\cup\{i\}}(u_j^-)
 \\
 &\quad=
 \mathcal R_{j\mid I}^{\mathrm{rev}}(r_j)
 \mathcal R_{i\mid I\cup\{j\}}^{\mathrm{rev}}(r_i)
 \Theta_{j\mid I\cup\{i\}}(u_j^-)
 &&\text{by \eqref{fixed:eq-disjoint-bare-reverse}}
 \\
 &\quad=
 \mathcal R_{j\mid I}^{\mathrm{rev}}(r_j)
 \Theta_{j\mid I}(u_j^-)
 \mathcal R_{i\mid I\cup\{j\}}^{\mathrm{rev}}(r_i)
 &&\text{by \eqref{fixed:eq-disjoint-slope-reverse}, read in reverse}
 \\
 &\quad=
 R_{j\mid I}^{1}(r_j,u_j^-)
 R_{i\mid I\cup\{j\}}^{0}(r_i).
\end{align*}
The second equality slides the slope supported at \(j\) only past the
different-site reverse supported at \(i\).  Every line has type
\(\Sigma_{I\cup\{i,j\}}^{\mathrm{out}}\to
\Sigma_I^{\mathrm{out}}\) and exact weight
\(r_i+r_j+u_j^-\).

For \((\eta_i,\eta_j)=(1,0)\), the other mixed calculation is
\begin{align*}
 &\mathcal R_{i\mid I}^{\mathrm{rev}}(r_i)
  \Theta_{i\mid I}(u_i^-)
  \mathcal R_{j\mid I\cup\{i\}}^{\mathrm{rev}}(r_j)
 \\
 &\quad=
 \mathcal R_{i\mid I}^{\mathrm{rev}}(r_i)
 \mathcal R_{j\mid I\cup\{i\}}^{\mathrm{rev}}(r_j)
 \Theta_{i\mid I\cup\{j\}}(u_i^-)
 &&\text{by \eqref{fixed:eq-disjoint-slope-reverse}}
 \\
 &\quad=
 \mathcal R_{j\mid I}^{\mathrm{rev}}(r_j)
 \mathcal R_{i\mid I\cup\{j\}}^{\mathrm{rev}}(r_i)
 \Theta_{i\mid I\cup\{j\}}(u_i^-)
 &&\text{by \eqref{fixed:eq-disjoint-bare-reverse}}
 \\
 &\quad=
 R_{j\mid I}^{0}(r_j)
 R_{i\mid I\cup\{j\}}^{1}(r_i,u_i^-).
\end{align*}
Here the first equality slides the \(i\)-slope only past the different-site
\(j\)-reverse.  Every line again has the required endpoints, now with exact weight
\(r_i+r_j+u_i^-\).  These four calculations prove both
\eqref{fixed:eq-I0} and \eqref{fixed:eq-I0-weight} without a same-site
cancellation, a left-inverse relation, or an order-independence premise.
Indeed, before any surrounding history is added, the outer reverse seam on
the two sides is respectively
\[
 \mu\bigl(\lambda_{I\cup\{i\}},\lambda_{I\cup\{i\}},
           \lambda_I\oplus L_i^{\eta_i}\bigr)=0,
 \qquad
 \mu\bigl(\lambda_{I\cup\{j\}},\lambda_{I\cup\{j\}},
           \lambda_I\oplus L_j^{\eta_j}\bigr)=0.
\]
The phase-one internal seams were proved in the localized phase calculation.
Thus the displayed sums are already the actual weights; the proposition
below computes the additional mixed spectator lines created by a surrounding
history.
\end{proof}

\begin{proof}[Proof of the forward relations]
 The forward relation is not proved by introducing a new local calculation.
Apply source reversal to the already established reverse relation, negate the
constituent weights, and use the elementary dagger identity at each tagged
site.  This preserves the distinction between a slope reversal and a
coordinate rewrite.

Apply the already proved reverse relation \eqref{fixed:eq-I0} with
\(\eta_s=\epsilon_s\), \(r_s=-c_s\), and, when the phase is active,
\(u_s^-=-u_s^+\), for \(s=i,j\).  This is legitimate because the reverse
relations have already been proved in all four cases.  Actual source
orientation reversal reverses the product order and negates its Walker
weight.  The already proved elementary identity
for either \(s\in\{i,j\}\) and its relevant subset tag \(I'\) is
\[
 \bigl(R_{s\mid I'}^{\epsilon_s}\bigr)^\dagger
 =J_{s\mid I'}^{\epsilon_s}
\]
Assign the handle weight \(-c_s\) and the active slope weight \(-u_s^+\);
after dagger these weights are \(c_s,u_s^+\).  With these weights, the
elementary identity turns the dagger of the left side of
\eqref{fixed:eq-I0} into the left side of
\eqref{fixed:eq-I1}, and similarly on the right.  The common reverse
weight \(-a_i-a_j\) becomes \(a_i+a_j\).  No generator-level replacement
of \(\Theta(u)^\dagger\) by \(\Theta(-u)\), and no global dagger theorem, occurs in
this argument.
\end{proof}

\begin{proposition}[Mixed spectator Maslov terms]
\label{fixed:prop-spectator-maslov}
Every Walker interface used in the reverse and forward parts of
Theorem~\ref{fixed:thm-interchange}, including an occurrence inside a longer
phase history, has total Maslov correction zero.  This remains true with
the entire old surface, every attached site in \(I\), and every unused disk
retained.
\end{proposition}

\paragraph{Spectator splitting and Maslov cancellation.}
Decompose every intermediate interface into old, active, spectator, and
unused summands.  Repeated pairs vanish in the old and spectator summands; the
active triples are exactly the local phase triples already calculated.  This
reduces every surrounding-history correction to the local zero calculation.

\begin{proof}
All maps in an active swap are supported in the \(i\)- and \(j\)-regions.
By the chosen splitting of first homology, an interface decomposes into the
old-surface summand, the active \(i,j\) planes that are present at that
interface, and one plane for every attached spectator.  The old-surface
term is
\[
 \mu(\lambda_g,\lambda_g,\lambda_g)=0.
\]
An unused disk has not acquired a torus plane and contributes no symplectic
summand.

We now calculate rather than infer the attached-spectator terms.  A phase
history supported at a spectator \(s\in I\) can put either \(L_s^0\) or
\(L_s^1\) on each transported side, while the declared middle line is
always \(\langle m_s\rangle\): a phase-zero local word fixes the meridian
line, a phase-one local word sends it to the longitude line, and every
different-site factor is the identity on this plane.  Thus the complete
list is
\begin{equation}
\begin{array}{c|c}
 (q,q')&\text{spectator triple}\\ \hline
 (0,0)&(\langle m_s\rangle,\langle m_s\rangle,
         \langle m_s\rangle)\\
 (0,1)&(\langle m_s\rangle,\langle m_s\rangle,
         \langle\ell_s\rangle)\\
 (1,0)&(\langle\ell_s\rangle,\langle m_s\rangle,
         \langle m_s\rangle)\\
 (1,1)&(\langle\ell_s\rangle,\langle m_s\rangle,
         \langle\ell_s\rangle).
\end{array}
\label{fixed:eq-I2-spectator-table}
\end{equation}
Every row has a repeated pair, so every spectator term vanishes.  In
particular, this explicitly includes
\[
 \mu(\langle m_s\rangle,\langle m_s\rangle,\langle\ell_s\rangle),\qquad
 \mu(\langle\ell_s\rangle,\langle m_s\rangle,\langle m_s\rangle),\qquad
 \mu(\langle\ell_s\rangle,\langle m_s\rangle,\langle\ell_s\rangle).
\]

For completeness, the active-plane seams in the displayed reverse words
are also explicit.  A bare reverse gives
\((m,m,m)\).  At a slope--different-site-reverse slide the two sides give
\((\ell,m,m)\) and \((m,m,\ell)\), respectively.  Expanding the corrected
interchange introduces only these triples and the two-slope possibility
\((\ell,m,\ell)\).  The forward seams obtained by orientation reversal have
the same list with first and third entries exchanged.  Hence each active
term also has a repeated pair.  In particular, the mixed \(01\) and \(10\)
  proofs above use only the zero-correction interfaces
  \eqref{fixed:eq-disjoint-slope-reverse} and
  \eqref{fixed:eq-disjoint-bare-reverse}, while the \(11\) proof uses the
  zero-correction expansion of
  \eqref{fixed:eq-disjoint-corrected-reverse}.

Direct-sum additivity now gives, at every interface,
\begin{equation}
 \mu_{\mathrm{total}}
 =\mu_{\mathrm{old}}+\mu_i+\mu_j
   +\sum_{s\in I}\mu_s=0,
 \label{fixed:eq-I2}
\end{equation}
with a missing active plane simply omitted.  Thus the weights used in
\eqref{fixed:eq-I0-weight} and \eqref{fixed:eq-I1-weight} are the actual
Walker weights on the complete chart, not merely the empty-spectator
weights.
\end{proof}

\subsection{Order words and equality-only Coxeter closure}

To pass from one adjacent interchange to arbitrary attachment histories, we
need order words that keep each phase bit and constituent weight attached to
its disk label.  The following notation also makes the fixed source and target
of the two directions explicit.

\begin{definition}[Tagged phased order words]
\label{fixed:def-order-words}
For \(\alpha=(\alpha_1,\ldots,\alpha_k)\in S_k\), set
\begin{equation}
 I_a^\alpha:=\{\alpha_1,\ldots,\alpha_a\},
 \qquad I_0^\alpha:=\varnothing.
 \label{fixed:eq-O0}
\end{equation}
Define
\begin{align}
 J_\alpha^\epsilon(\mathbf c,\mathbf u^+)
 &:={J}_{\alpha_k\mid I_{k-1}^\alpha}^{\epsilon_{\alpha_k}}
 \cdots
 {J}_{\alpha_1\mid\varnothing}^{\epsilon_{\alpha_1}}:
 \Sigma_\varnothing^{\mathrm{out}}\longrightarrow
 \Sigma_{[k]}^{\mathrm{out}},
 \label{fixed:eq-O1}\\
 R_\alpha^\eta(\mathbf r,\mathbf u^-)
 &:={R}_{\alpha_1\mid\varnothing}^{\eta_{\alpha_1}}
 \cdots
 {R}_{\alpha_k\mid I_{k-1}^\alpha}^{\eta_{\alpha_k}}:
 \Sigma_{[k]}^{\mathrm{out}}\longrightarrow
 \Sigma_\varnothing^{\mathrm{out}}.
 \label{fixed:eq-O2}
\end{align}
Every phase bit and every constituent weight in these expressions remains
attached to its disk label.  The tag \(\alpha\) on the reverse word is its
matching attachment word; chronologically, the right-factor-first reverse
word removes \(\alpha_k,\ldots,\alpha_1\).
\end{definition}

\begin{corollary}[Phased order independence]
\label{fixed:cor-order-independence}
For each fixed phase vector and all label-attached weights, the expressions
in Definition \ref{fixed:def-order-words} have literal common values
\begin{align}
 J_\alpha^\epsilon(\mathbf c,\mathbf u^+)
 &=:J_{[k]}^\epsilon(\mathbf c,\mathbf u^+),
 \label{fixed:eq-O3}\\
 R_\alpha^\eta(\mathbf r,\mathbf u^-)
 &=:R_{[k]}^\eta(\mathbf r,\mathbf u^-),
 \label{fixed:eq-O4}
\end{align}
in their two fixed-endpoint Hom sets, for every \(\alpha\in S_k\).
\end{corollary}

\begin{proof}
Any two order words are joined by finitely many adjacent transpositions.
Suppose positions \(a,a+1\) contain \(i,j\), and let \(I\) be the set of
the labels in the preceding positions.  The affected block of the forward
word is exactly
\[
 J_{j\mid I\cup\{i\}}^{\epsilon_j}
 J_{i\mid I}^{\epsilon_i},
\]
so Theorem \ref{fixed:thm-interchange} replaces it by the block with
\(i,j\) interchanged.  The affected algebraic block of the reverse word is
exactly
\[
 R_{i\mid I}^{\eta_i}
 R_{j\mid I\cup\{i\}}^{\eta_j},
\]
so Theorem \ref{fixed:thm-interchange} performs the matching
replacement.  All outside factors have literally matching tagged endpoints.
Proposition \ref{fixed:prop-spectator-maslov} supplies the full Walker
weight calculation when the replacement sits inside the longer history.  A swap
therefore moves labels, phases, and their constituent weights together and
does not change the sum.  Finite induction proves
\eqref{fixed:eq-O3}--\eqref{fixed:eq-O4}.
\end{proof}

\begin{proposition}[Equality-only Coxeter closure]
\label{fixed:prop-coxeter-closure}
For the forward words and reverse words separately, and for each fixed phase
vector, let \(\tau_a\) denote only the equality replacement interchanging the
entries in positions \(a,a+1\).  These replacements close around
\begin{equation}
 \tau_a^2=1,
 \qquad \tau_a\tau_b=\tau_b\tau_a\quad(|a-b|>1),
 \qquad
 \tau_a\tau_{a+1}\tau_a=\tau_{a+1}\tau_a\tau_{a+1}.
 \label{fixed:eq-O5}
\end{equation}
These are loops of literal equalities of expressions.  They retain no swap
cylinder, comparison isotopy, or \(S_k\)-action.
\end{proposition}

\begin{proof}
 Check the three Coxeter-shaped relations at the level of labelled
expressions.  Involutivity reverses one equality, distant swaps involve
disjoint positions, and the braid uses the same three labels with different
subset tags.  Since these are equality paths, no swap cobordism or permutation
action is created.

For \(\tau_a^2\), the second step traverses the same instance of
\eqref{fixed:eq-I0} or \eqref{fixed:eq-I1} backward.  The preceding set,
both phases, and all label-attached weights are unchanged.

If \(|a-b|>1\), the two swaps involve disjoint pairs of positions.  Either
order produces the same four labeled factors.  Every subset tag is the set
of labels preceding a position, not an ordering of that set; consequently
the two routes have identical tagged endpoints and weights.

For the braid, let the three consecutive labels be \(i,j,t\), and let \(I\)
be the set of earlier labels.  The first route has label orders
\[
 (i,j,t)\longrightarrow(j,i,t)\longrightarrow(j,t,i)
 \longrightarrow(t,j,i),
\]
whereas the second has
\[
 (i,j,t)\longrightarrow(i,t,j)\longrightarrow(t,i,j)
 \longrightarrow(t,j,i).
\]
The active pair and exact base tag on the two routes are
\[
\begin{array}{c|ccc}
\text{first route}&(i,j\mid I)&
 (i,t\mid I\cup\{j\})&(j,t\mid I)\\
\text{second route}&(j,t\mid I\cup\{i\})&
 (i,t\mid I)&(i,j\mid I\cup\{t\}).
\end{array}
\]
Thus every edge is a correctly typed
instance of \eqref{fixed:eq-I0} or \eqref{fixed:eq-I1}; phases and
weights follow \(i,j,t\), not the three positions.  Both routes end at the
same expression, so transitivity of literal equality closes the diagram.
For \(k=1\) there is no generator; for \(k=2\) only the involutive loop is
present.
\end{proof}

\subsection{Ordered histories before a common trace}

For a cobordism \(W:\Sigma_-\to\Sigma_+\), write
\begin{equation}
 \mathscr N(W):=\ker\!\left(
 H_1(\overline{\Sigma_-}\sqcup\Sigma_+;\mathbb Q)
 \longrightarrow H_1(W;\mathbb Q)\right)
 \label{fixed:eq-homological-relation}
\end{equation}
for its homological Lagrangian relation, and use
\(\mathscr N(W)_*\) and \(\mathscr N(W)^*\) for relational image and inverse
image.  For a phase assignment \(q\) on \(I\), put
\begin{equation}
 \lambda_I^q:=\lambda_g\oplus
 \bigoplus_{s\in I}L_s^{q_s}.
 \label{fixed:eq-phased-lagrangian}
\end{equation}

\begin{lemma}[One-edge transport and internal phase seams]
\label{fixed:lem-one-edge-history}
For \(i\notin I\) and \(e,v\in\{0,1\}\), the underlying three-manifold of
each phase arrow is the corresponding compression body.  There is an
identification
\begin{equation}
 H_1(J_{i\mid I}^{e};\mathbb Q)
 \cong H_1(\Sigma_I^{\mathrm{out}};\mathbb Q)\oplus\mathbb Qx_i,
 \label{fixed:eq-one-edge-homology}
\end{equation}
and the same statement holds for \(R_{i\mid I}^{v}\).  Put
\[
 P_i:=\operatorname{Span}(m_i,\ell_i),
\]
and let \(j_0:P_i\to\mathbb Qx_i\) be the active-plane part of the bare
high-boundary inclusion.  Under the homology identifications above, the
forward-target and reverse-source inclusions are distinguished by
\begin{equation}
 j_{J,0}=j_0,\qquad
 j_{J,1}=j_0\circ(\sigma_{i\mid I})_*^{-1},
 \qquad
 j_{R,0}=j_0,\qquad
 j_{R,1}=j_0\circ(\sigma_{i\mid I})_*.
 \label{fixed:eq-phase-inclusion-relations}
\end{equation}
Explicitly,
\begin{equation}
\begin{array}{c|cc}
 &m_i&\ell_i\\ \hline
 j_{J,0}&0&x_i\\
 j_{J,1}&x_i&0\\
 j_{R,0}&0&x_i\\
 j_{R,1}&-x_i&0
\end{array}.
 \label{fixed:eq-boundary-map}
\end{equation}
Invariantly,
\begin{equation}
\begin{gathered}
 \ker(j_{J,e})=L_i^e,\qquad \ker(j_{R,v})=L_i^v,\\
 P_i/L_i^e\xrightarrow[\ j_{J,e}\ ]{\ \cong\ }\mathbb Qx_i,\\
 P_i/L_i^v\xrightarrow[\ j_{R,v}\ ]{\ \cong\ }\mathbb Qx_i.
\end{gathered}
 \label{fixed:eq-phased-kernel-quotients}
\end{equation}
The exact one-edge transports are
\begin{align}
 \mathscr N(J_{i\mid I}^{e})_*\lambda_I
 &=\lambda_I\oplus L_i^e,
 &
 \mathscr N(J_{i\mid I}^{e})^*\lambda_{I\cup\{i\}}
 &=\lambda_I,
 \label{fixed:eq-forward-edge-transport}\\
 \mathscr N(R_{i\mid I}^{v})_*\lambda_{I\cup\{i\}}
 &=\lambda_I,
 &
 \mathscr N(R_{i\mid I}^{v})^*\lambda_I
 &=\lambda_I\oplus L_i^v.
 \label{fixed:eq-reverse-edge-transport}
\end{align}
For a phase-one forward or reverse arrow, its sole internal slope/handle
seam has Maslov index zero; hence its actual weights are \(c_i+u_i^+\) and
\(r_i+u_i^-\), respectively.
\end{lemma}

\paragraph{Core classes, phase lines, and seam cancellation.}
The one-edge calculation separates the new handle plane from the old and
spectator summands.  The bare compression relation supplies the core class,
the phase cylinder precomposes the distinguished boundary inclusion by the
slope action, and the resulting kernel and quotient are the displayed phased
lines.  Composing that relation with the compression relation gives the
transport formulas, while the internal Walker seam is reduced separately to a
repeated Lagrangian pair.

\begin{proof}
A slope cylinder changes neither the underlying three-manifold nor its
homology.  For the bare compression body, the handle core contributes
\(x_i\), the co-core bounds \(m_i\), and the framed longitude maps to
\(x_i\).  Thus \(j_0(m_i)=0\) and \(j_0(\ell_i)=x_i\).
The chosen exact slope action is
\[
 (\sigma_{i\mid I})_*m_i=-\ell_i,\qquad
 (\sigma_{i\mid I})_*\ell_i=m_i,
\]
and hence
\[
 (\sigma_{i\mid I})_*^{-1}m_i=\ell_i,\qquad
 (\sigma_{i\mid I})_*^{-1}\ell_i=-m_i.
\]
The forward phase cylinder changes the target inclusion by precomposition
with \((\sigma_{i\mid I})_*^{-1}\), whereas the reverse phase cylinder
changes the source inclusion by precomposition with
\((\sigma_{i\mid I})_*\).  This proves
\eqref{fixed:eq-one-edge-homology},
\eqref{fixed:eq-phase-inclusion-relations}, and the complete table
\eqref{fixed:eq-boundary-map}.  Its kernels are exactly the phased lines
\(L_i^e\) and \(L_i^v\), and each remaining one-dimensional quotient maps
isomorphically to \(\mathbb Qx_i\), proving
\eqref{fixed:eq-phased-kernel-quotients}.

Composing these distinguished inclusions, equivalently the graph relation
of the appropriate slope cylinder, with the compression relation gives
\eqref{fixed:eq-forward-edge-transport} and
\eqref{fixed:eq-reverse-edge-transport}; every old and spectator summand
is fixed.  Notice that this is a statement about Lagrangian lines, not an
equality \(\sigma_i=\sigma_i^{-1}\).

For \(J^1=\Theta\mathcal C\), the internal seam is
\[
 \mu\bigl(\lambda_{I\cup\{i\}},
           \lambda_{I\cup\{i\}},
           \lambda_I\oplus\langle\ell_i\rangle\bigr)=0.
\]
For \(R^1=\mathcal R^{\mathrm{rev}} \Theta\), it is
\[
 \mu\bigl(\lambda_I\oplus\langle\ell_i\rangle,
           \lambda_{I\cup\{i\}},
           \lambda_{I\cup\{i\}}\bigr)=0.
\]
The entries agree on the old and spectator summands, and on the active plane
the displayed triples are respectively \((m,m,\ell)\) and
\((\ell,m,m)\).  Repeated-pair vanishing and direct-sum additivity prove the
claim and recover the active-weight formulas rather than assuming them.
\end{proof}

\begin{proposition}[Every mixed ordered history]
\label{fixed:prop-ordered-histories}
For every phase vector and every order \(\alpha\), calculated separately before
introducing a simultaneous trace,
define the partial words
\begin{align}
 J_{\alpha,\leq a}^\epsilon
 &:=
 J_{\alpha_a\mid I_{a-1}^\alpha}^{\epsilon_{\alpha_a}}
 \cdots J_{\alpha_1\mid\varnothing}^{\epsilon_{\alpha_1}},
 \label{fixed:eq-forward-partial-word}\\
 R_{\alpha,\geq a}^\eta
 &:=
 R_{\alpha_a\mid I_{a-1}^\alpha}^{\eta_{\alpha_a}}
 \cdots R_{\alpha_k\mid I_{k-1}^\alpha}^{\eta_{\alpha_k}}.
 \label{fixed:eq-reverse-partial-word}
\end{align}
At all intermediate interfaces their exact transports are
\begin{align}
 \mathscr N(J_{\alpha,\leq a}^\epsilon)_*\lambda_g
 &=\lambda_g\oplus
   \bigoplus_{t=1}^aL_{\alpha_t}^{\epsilon_{\alpha_t}},
 &
 \mathscr N(J_{\alpha,\leq a}^\epsilon)^*\lambda_{I_a^\alpha}
 &=\lambda_g,
 \label{fixed:eq-forward-partial-transport}\\
 \mathscr N(R_{\alpha,\geq a}^\eta)_*\lambda_{[k]}
 &=\lambda_{I_{a-1}^\alpha},
 &
 \mathscr N(R_{\alpha,\geq a}^\eta)^*\lambda_{I_{a-1}^\alpha}
 &=\lambda_{I_{a-1}^\alpha}\oplus
   \bigoplus_{t=a}^kL_{\alpha_t}^{\eta_{\alpha_t}}.
 \label{fixed:eq-reverse-partial-transport}
\end{align}
Moreover,
\begin{align}
 H_1(J_\alpha^\epsilon;\mathbb Q)
 &\cong H_1(\Sigma_g^{\mathrm{out}};\mathbb Q)
   \oplus\bigoplus_{a=1}^k\mathbb Qx_{\alpha_a},
 &\beta_1(J_\alpha^\epsilon)&=2g+k,
 \label{fixed:eq-forward-ordered-homology}\\
 H_1(R_\alpha^\eta;\mathbb Q)
 &\cong H_1(\Sigma_g^{\mathrm{out}};\mathbb Q)
   \oplus\bigoplus_{a=1}^k\mathbb Qx_{\alpha_a},
 &\beta_1(R_\alpha^\eta)&=2g+k.
 \label{fixed:eq-reverse-ordered-homology}
\end{align}
Writing \(\operatorname{wt}\) for the integer Walker weight, the total
weights are
\begin{equation}
 \operatorname{wt}(J_\alpha^\epsilon)=\sum_{i=1}^k a_i,
 \qquad
 \operatorname{wt}(R_\alpha^\eta)=\sum_{i=1}^k b_i'.
 \label{fixed:eq-T0}
\end{equation}
All intermediate and endpoint markings are the fixed label-preserving
markings.
\end{proposition}

\paragraph{Induction over the labelled sites.}
Compute each ordered history before invoking order independence.  Induction
adds one independent core class per labelled site and transports the phase
line through the next interface; repeated-pair Maslov triples make every
inter-factor correction vanish.  The total weight is therefore the sum of
the independently attached local weights.

\begin{proof}
Iterating \eqref{fixed:eq-one-edge-homology} in the literal order
\(\alpha_1,\ldots,\alpha_k\) adds one independent core class at each distinctly
labeled site and no relation between disjoint sites.  Reversing the
compression bodies leaves the same underlying homology calculation.  This
proves \eqref{fixed:eq-forward-ordered-homology} and
\eqref{fixed:eq-reverse-ordered-homology} separately for each \(\alpha\).
Induction using
\eqref{fixed:eq-forward-edge-transport} and
\eqref{fixed:eq-reverse-edge-transport} gives
\eqref{fixed:eq-forward-partial-transport} and
\eqref{fixed:eq-reverse-partial-transport}; different-site factors fix
every previously created phase line.

We next compute every inter-factor seam.  For \(a=2,\ldots,k\), immediately
before the \(a\)-th forward attachment, the relational image of the initial
Lagrangian is
\[
 \lambda_g\oplus
 \bigoplus_{t<a}L_{\alpha_t}^{\epsilon_{\alpha_t}}.
\]
The declared middle term is \(\lambda_{I_{a-1}^\alpha}\).
By \eqref{fixed:eq-forward-edge-transport}, the next inverse image is the
same term.  Thus an earlier phase-one spectator contributes
\((\ell,m,m)\), while a phase-zero spectator contributes \((m,m,m)\).
The old-surface term also has a repeated pair, so the full seam is zero.

Chronologically the reverse word removes
\(\alpha_k,\ldots,\alpha_1\).  For \(a=2,\ldots,k\), at the seam before removing
\(\alpha_{a-1}\), the
relational image of the already applied higher reverse factor is the
declared \(\lambda_{I_{a-1}^\alpha}\), while the inverse image through the next
reverse factor differs from it only by replacing the line at
\(\alpha_{a-1}\) by \(L_{\alpha_{a-1}}^{\eta_{\alpha_{a-1}}}\).  Its local triple is
therefore \((m,m,\ell)\) in phase one and \((m,m,m)\) in phase zero.  All
remaining spectator and old-surface terms again have a repeated pair.
This calculates every reverse inter-factor correction as zero.

Lemma \ref{fixed:lem-one-edge-history} already calculated every internal
phase-one seam.  Adding its elementary weights across the now-verified zero
inter-factor seams gives \eqref{fixed:eq-T0}.  Finally, every local arrow
fixes all other labels and every composition identifies the exact tagged
intermediate surface.  The slope word is supported inside its labeled torus
and does not relabel an endpoint.  Hence the external markings are exactly
the prescribed markings, with no comparison isotopy retained.  None of these
calculations uses a common trace or order independence.
\end{proof}

\subsection{The independently constructed simultaneous trace}

Order independence gives a common value for every ordered history, but the
next topological argument needs one actual cobordism in which all labelled
local pieces coexist.  The simultaneous trace is therefore constructed
directly in the disjoint product neighborhoods, before any order is chosen,
and is only afterward compared with the ordered traces.  This turns the order
calculation into a geometric object for the match-count argument without
defining that object by a preferred word or retaining a level-moving isotopy.

\begin{proposition}[Geometric simultaneous phase traces]
\label{fixed:prop-simultaneous-traces}
There are marked Walker extended cobordisms
\[
 J_{\mathrm{sim}}^\epsilon(\mathbf c,\mathbf u^+):
 \Sigma_\varnothing^{\mathrm{out}}\longrightarrow
 \Sigma_{[k]}^{\mathrm{out}},
 \qquad
 R_{\mathrm{sim}}^\eta(\mathbf r,\mathbf u^-):
 \Sigma_{[k]}^{\mathrm{out}}\longrightarrow
 \Sigma_\varnothing^{\mathrm{out}},
\]
constructed directly from the \(k\) disjoint labeled neighborhoods, such
that
\begin{equation}
 J_\alpha^\epsilon(\mathbf c,\mathbf u^+)
 =J_{\mathrm{sim}}^\epsilon(\mathbf c,\mathbf u^+),
 \qquad
 R_\beta^\eta(\mathbf r,\mathbf u^-)
 =R_{\mathrm{sim}}^\eta(\mathbf r,\mathbf u^-)
 \label{fixed:eq-ordered-to-simultaneous}
\end{equation}
for every two, independently chosen, order tags \(\alpha,\beta\).  Their
weights are the two sums in \eqref{fixed:eq-T0}.  When no ambiguity can
arise, we suppress these fixed label-attached weight arguments below.
\end{proposition}

\begin{proof}
 Construct the simultaneous trace directly in pairwise-disjoint product
neighborhoods, synchronizing the local critical levels rather than defining
it from an order word.  Separating those levels one at a time invokes the
already proved interchange and spectator identities, while the independent
history calculation verifies the markings, transported lines, homology, and
weight.

Choose, before choosing an order word, pairwise-disjoint product
neighborhoods \(N_i\) of the chosen disks, attaching feet, bands, co-cores,
longitudes, and separating collars.  Outside \(\bigcup_iN_i\), take the
product cobordism.  Inside every \(N_i\), place the local forward handle
trace and, when \(\epsilon_i=1\), its supported slope cylinder in a common
high-boundary collar.  Synchronizing the \(k\) disjoint critical levels
defines \(J_{\mathrm{sim}}^\epsilon\) geometrically.  Similarly, put the
phase-\(\eta_i\) slope collar before the local reverse trace in \(N_i\) and
synchronize the reverse levels to define \(R_{\mathrm{sim}}^\eta\).  This
construction uses the neighborhoods and local arrows only; neither object
is defined as the value of an order word.
Equip the two directly constructed extended cobordisms with the integers
\(\sum_i a_i\) and \(\sum_i b_i'\), respectively.  These are intrinsic
parts of the simultaneous constructions, not values transported from a
chosen order.

Now separate the disjoint critical levels one at a time.  Interchanging two
neighboring levels is the relative-boundary equality already proved in
the forward or reverse part of Theorem~\ref{fixed:thm-interchange}, with
the full correction supplied
by Proposition \ref{fixed:prop-spectator-maslov}.  Any separation
order therefore yields the corresponding ordered trace.  Proposition
\ref{fixed:prop-ordered-histories} independently shows that its core
classes, transported lines, all internal and inter-factor corrections,
endpoint marking, and total weight agree with the simultaneous construction.
This proves \eqref{fixed:eq-ordered-to-simultaneous} without retaining a
chosen level-moving isotopy.
\end{proof}

\section{Fixed-site match-count topology and source dagger}
\label{fixed:sec-match-dagger}

Once order independence is known, the composite can be understood by asking
which local forward and reverse phases match.  This section turns that count
into the topology of the simultaneous double and separately records the
contravariant source-reversal operation.

First use the two
order-independence results to form the forward--reverse double with its two
independent phase records.  Then isolate each labelled neighborhood by a
separating sphere and classify its local double: matching phases retain a
punctured $S^1\times S^2$ piece, while mismatching phases retain the product
piece.  The disjoint connected-sum decomposition turns that local table into
the global match count and Betti-number formula.  The source dagger is a
separate contravariant operation on the marked cobordism, so it is recorded
after the topology of the double has been identified.

\subsection{The global match count}

\begin{definition}[Independent double and match data]
\label{fixed:def-global-double}
For independent order tags \(\alpha,\beta\in S_k\), define
\begin{equation}
 M_{\alpha,\beta}^{\epsilon,\eta}
 (\mathbf c,\mathbf r,\mathbf u^+,\mathbf u^-)
 :=R_\beta^\eta(\mathbf r,\mathbf u^-)
   J_\alpha^\epsilon(\mathbf c,\mathbf u^+)
 \in\operatorname{End}(\Sigma_g^{\mathrm{out}}).
 \label{fixed:eq-G0}
\end{equation}
Set
\begin{align}
 \mathcal M:=\mathcal M(\epsilon,\eta)&:=\{i\in[k]:\epsilon_i=\eta_i\},
 &b:=b(\epsilon,\eta)&:=|\mathcal M|,
 \label{fixed:eq-G1}\\
 N&:=\sum_{i=1}^k
 \bigl(c_i+r_i+\epsilon_i u_i^++\eta_i u_i^-\bigr)
 =\sum_{i=1}^k(a_i+b_i').
 \label{fixed:eq-G2}
\end{align}
Also write
\begin{equation}
 d_H(\epsilon,\eta):=
 |\{i\in[k]:\epsilon_i\ne\eta_i\}|
 \label{fixed:eq-hamming-definition}
\end{equation}
for the Hamming distance.
Inactive slope coordinates do not occur in \(N\).
\end{definition}

\begin{lemma}[Order independence of the double]
\label{fixed:lem-double-order-independence}
The morphism in \eqref{fixed:eq-G0} is independent of \(\alpha\) and
\(\beta\) separately.  Denote its common value by
\[
 M^{\epsilon,\eta}
 (\mathbf c,\mathbf r,\mathbf u^+,\mathbf u^-).
\]
We suppress the fixed label-attached weight arguments below.
\end{lemma}

\begin{proof}
Equations \eqref{fixed:eq-O3} and \eqref{fixed:eq-O4} are literal
equalities in their fixed Hom sets.  Substitute both into
\eqref{fixed:eq-G0} to prove the claim.  No local double is moved between
different Hom sets.
\end{proof}

\begin{theorem}[Simultaneous local pieces and match-count topology]
\label{fixed:thm-match-count}
For every allowed \(g,k\), phase pair, and active constituent weights,
\begin{equation}
 \boxed{
 M^{\epsilon,\eta}
 \cong
 C(\operatorname{id}_{\Sigma_g^{\mathrm{out}}},N)
 \mathbin{\#}
 \left(
  \mathop{\#}_{i\in \mathcal M}(S^1\times S^2,0)
 \right).}
 \label{fixed:eq-G3}
\end{equation}
Writing
\(\beta_1(W):=\dim_{\mathbb Q}H_1(W;\mathbb Q)\), the number of displayed
closed summands is
\begin{equation}
 \boxed{b=k-d_H(\epsilon,\eta),}
 \label{fixed:eq-G4}
\end{equation}
and
\begin{equation}
 \boxed{\beta_1(M^{\epsilon,\eta})=2g+b.}
 \label{fixed:eq-G5}
\end{equation}
Consequently,
\begin{equation}
 b=0\quad\Longrightarrow\quad
 M^{\epsilon,\eta}
 =C(\operatorname{id}_{\Sigma_g^{\mathrm{out}}},N),
 \label{fixed:eq-G6}
\end{equation}
whereas \(b>0\) implies that \(M^{\epsilon,\eta}\) is not an identity
cylinder of any Walker weight.
\end{theorem}

\paragraph{Local doubles and the global match count.}
Use the independently constructed simultaneous traces and surround each
labelled neighborhood by a disjoint separating sphere.  A matching phase
pair gives the local meridian-to-meridian double, hence one punctured
\(S^1\times S^2\); a mismatching pair gives the product piece.  Disjoint
connected-sum decomposition then counts the matching sites, while the
history calculation supplies the global Walker weight.

\begin{proof}
Compose the independently constructed traces
\(R_{\mathrm{sim}}^\eta J_{\mathrm{sim}}^\epsilon\).  In the geometric
construction, choose one auxiliary separating sphere around each \(N_i\).
These spheres are pairwise disjoint and lie in one actual global cobordism.
We inspect the pieces they cut off; we do not form, multiply, or commute the
typed symbols \(\mathcal D_{i\mid I}\) from different endomorphism sets.

Inside the \(i\)-th sphere the local word is the already proved same-site
word \(R_i^{\eta_i}J_i^{\epsilon_i}\), with its actual markings.  If
\(\epsilon_i=\eta_i\), the local table and its topology identify the piece
as punctured \(S^1\times S^2\).  This includes both the \(00\) and the
\(11\) match; in particular an all-one phase pair contributes at every
site.  If \(\epsilon_i\ne\eta_i\), the exact marked slope-word calculation
identifies the local piece as the punctured \(S^3\) product piece.  It
therefore disappears from connected sum with the outside product.

The Walker calculation is equally local but is made in this single global
trace.  Proposition \ref{fixed:prop-ordered-histories} gives the forward
and reverse internal and inter-factor corrections and their weights.
At the middle forward/reverse interface, the chosen direct-sum splitting
and the endpoint cases of
\eqref{fixed:eq-forward-partial-transport} and
\eqref{fixed:eq-reverse-partial-transport} give the exact correction
\begin{equation}
 \mu\bigl(\lambda_{[k]}^\epsilon,\lambda_{[k]},
          \lambda_{[k]}^\eta\bigr)
 =
 \mu(\lambda_g,\lambda_g,\lambda_g)
 +\sum_{i=1}^k
   \mu\bigl(L_i^{\epsilon_i},\langle m_i\rangle,
            L_i^{\eta_i}\bigr)=0.
 \label{fixed:eq-global-middle-seam}
\end{equation}
The four terms in the sum are exactly the four already proved local-table
seams and the four rows of
\eqref{fixed:eq-I2-spectator-table}; every one is zero.  In particular,
the matching \(11\) term is
\[
 \mu(\langle\ell_i\rangle,
     \langle m_i\rangle,
     \langle\ell_i\rangle)=0.
\]
A separating sphere has zero first homology and hence contributes no Maslov
term.  The total Walker weight is therefore exactly
\[
 \sum_i a_i+\sum_i b_i'=N.
\]
The central shift is recorded on the outside cylinder in
\eqref{fixed:eq-G3}; every displayed closed summand has weight zero.
The complement of the local spheres is the product on the old surface.
There is one \(S^1\times S^2\) summand for precisely each \(i\in \mathcal M\), which
proves \eqref{fixed:eq-G3}.

A coordinate is outside \(\mathcal M\) exactly when it contributes one to the
Hamming distance, proving \eqref{fixed:eq-G4}.  The product cylinder has
first Betti number \(2g\), and connected sum with each
\(S^1\times S^2\) adds one independent first-homology generator.  Hence
\eqref{fixed:eq-G5}.  If \(b=0\), every local piece is the exact punctured
\(S^3\) product with the prescribed markings, so removing all auxiliary spheres
leaves the literal identity cylinder of weight \(N\), proving
\eqref{fixed:eq-G6}.  If \(b>0\), then
\(\beta_1(M)=2g+b>2g\), whereas every weighted identity cylinder has first
Betti number \(2g\); no choice of Walker weight can make them equal.

The spheres and the subset \(\mathcal M\) index this proof only.  The construction
neither chooses nor retains a sphere system or an embedded copy of the match
subset as part of its output; the globally detected data here are the count
\(b\) and the independently retained total weight \(N\).
In particular, equal values of \(b\) do not erase different values of \(N\).
For \(k=1\), this is exactly the four-entry local table.  For \(k=2\), the
choice \(\epsilon=(0,1)\), \(\eta=(0,0)\) has \(b=1\).  Equal phase vectors,
including the all-one pair, have \(b=k\); complementary phase vectors have
\(b=0\).  When \(g=1\), formula \eqref{fixed:eq-G5} reads
\(\beta_1=2+b\).
\end{proof}

\begin{remark}[Limitations]
\label{fixed:rem-match-scope}
Every argument above uses one fixed chart of pairwise-disjoint,
distinctly labeled sites.  It does not cover repeated, overlapping, nested,
intersecting, slid, born, canceled, unlabelled, or relabeled sites.  The
elementary dagger used only to derive \eqref{fixed:eq-I1} is not a global
dagger theorem.  No scalar target value, refined finite carrier, physical
handle map, Cerf relation, Heegaard invariant, or \(\widehat Z\) comparison
is asserted here.
\end{remark}

\subsection{Typed global words and orientation reversal}
\label{fixed:subsec-global-dagger}

Fix integers \(g,k\geq1\), the tagged outgoing objects
\(\Sigma_I^{\mathrm{out}}\) for \(I\subseteq[k]\), the two phase vectors
\(\epsilon,\eta\in\{0,1\}^k\), and the four label-attached weight vectors
\[
 \mathbf c,\mathbf r,\mathbf u^+,\mathbf u^-\in\mathbb Z^k.
\]
All products are right-factor first.  An inactive coordinate \(u_i^+\) when
\(\epsilon_i=0\), or \(u_i^-\) when \(\eta_i=0\), is ignored in every
arrow and every formula below.

For an order word \(\alpha=(\alpha_1,\ldots,\alpha_k)\in S_k\), set
\begin{equation}
 I_a^\alpha=\{\alpha_1,\ldots,\alpha_a\},
 \qquad I_0^\alpha=\varnothing.
 \label{fixed:eq-order-subsets-global}
\end{equation}
The two already constructed blocks are
\begin{align}
 J_\alpha^\epsilon(\mathbf c,\mathbf u^+)
 &:=J_{\alpha_k\mid I_{k-1}^\alpha}^{\epsilon_{\alpha_k}}
       (c_{\alpha_k},u_{\alpha_k}^+)\cdots
     J_{\alpha_1\mid\varnothing}^{\epsilon_{\alpha_1}}
       (c_{\alpha_1},u_{\alpha_1}^+)
 \notag\\[-2pt]
 &:\Sigma_\varnothing^{\mathrm{out}}
   \longrightarrow\Sigma_{[k]}^{\mathrm{out}},
 \label{fixed:eq-global-forward-word}\\
 R_\alpha^\eta(\mathbf r,\mathbf u^-)
 &:=R_{\alpha_1\mid\varnothing}^{\eta_{\alpha_1}}
       (r_{\alpha_1},u_{\alpha_1}^- )\cdots
     R_{\alpha_k\mid I_{k-1}^\alpha}^{\eta_{\alpha_k}}
       (r_{\alpha_k},u_{\alpha_k}^- )
 \notag\\[-2pt]
 &:\Sigma_{[k]}^{\mathrm{out}}
   \longrightarrow\Sigma_\varnothing^{\mathrm{out}}.
 \label{fixed:eq-global-reverse-word}
\end{align}
The arguments displayed in these formulas are understood by the inactive
coordinate convention.  Because products act from the right, the reverse
word chronologically removes \(\alpha_k,\ldots,\alpha_1\).  Thus \(\alpha\) is the
matching attachment tag, not an inverse-permutation tag.

The elementary source-dagger identities proved before any global argument
are, for \(\xi\in\{0,1\}\),
\begin{align}
 \bigl(J_{i\mid I}^{\xi}(c_i,u_i)\bigr)^\dagger
 &=R_{i\mid I}^{\xi}(-c_i,-u_i),
 \label{fixed:eq-elementary-J-dagger-recalled}\\
 \bigl(R_{i\mid I}^{\xi}(r_i,u_i)\bigr)^\dagger
 &=J_{i\mid I}^{\xi}(-r_i,-u_i).
 \label{fixed:eq-elementary-R-dagger-recalled}
\end{align}
They are handle-arrow identities.  They were obtained from
\(\Theta_{i\mid I}(u)^\dagger=C(\sigma_{i\mid I}^{-1},-u)\) only after the
proved half-turn absorption relations; no equality
\(C(\sigma^{-1},-u)=C(\sigma,-u)\) is being asserted.

\begin{proposition}[Exact dagger of the two global blocks]
\label{fixed:prop-global-dagger}
For every order tag \(\alpha\in S_k\),
\begin{equation}
 \boxed{
 \bigl(J_\alpha^\epsilon(\mathbf c,\mathbf u^+)\bigr)^\dagger
 =R_\alpha^\epsilon(-\mathbf c,-\mathbf u^+).}
 \tag{DG0}\label{fixed:eq-DG0}
\end{equation}
For every order tag \(\beta\in S_k\),
\begin{equation}
 \boxed{
 \bigl(R_\beta^\eta(\mathbf r,\mathbf u^-)\bigr)^\dagger
 =J_\beta^\eta(-\mathbf r,-\mathbf u^-).}
 \tag{DG1}\label{fixed:eq-DG1}
\end{equation}
Both are literal equalities of marked Walker extended cobordisms, including
the negated total integer weights.
\end{proposition}

\begin{proof}
Contravariance reverses the written factors of
\eqref{fixed:eq-global-forward-word}.  Applying
\eqref{fixed:eq-elementary-J-dagger-recalled} factor by factor gives
\begin{align*}
 \bigl(J_\alpha^\epsilon(\mathbf c,\mathbf u^+)\bigr)^\dagger
 &=
 R_{\alpha_1\mid\varnothing}^{\epsilon_{\alpha_1}}
       (-c_{\alpha_1},-u_{\alpha_1}^+)\cdots
 R_{\alpha_k\mid I_{k-1}^\alpha}^{\epsilon_{\alpha_k}}
       (-c_{\alpha_k},-u_{\alpha_k}^+)\\
 &=R_\alpha^\epsilon(-\mathbf c,-\mathbf u^+).
\end{align*}
This is exactly the reverse word with attachment tag \(\alpha\); no inverse
permutation is introduced.  The forward block has weight
\(\sum_i(c_i+\epsilon_i u_i^+)\).  Orientation reversal negates it, and
the block on the right has weight
\(\sum_i(-c_i-\epsilon_i u_i^+)\), so the Walker weights agree exactly.

The same calculation applied to
\eqref{fixed:eq-global-reverse-word}, now using
\eqref{fixed:eq-elementary-R-dagger-recalled}, yields
\begin{align*}
 \bigl(R_\beta^\eta(\mathbf r,\mathbf u^-)\bigr)^\dagger
 &=
 J_{\beta_k\mid I_{k-1}^\beta}^{\eta_{\beta_k}}
       (-r_{\beta_k},-u_{\beta_k}^-)\cdots
 J_{\beta_1\mid\varnothing}^{\eta_{\beta_1}}
       (-r_{\beta_1},-u_{\beta_1}^-)\\
 &=J_\beta^\eta(-\mathbf r,-\mathbf u^-).
\end{align*}
Its weight is the negative of
\(\sum_i(r_i+\eta_i u_i^-)\).  This proves both formulas with the endpoint
markings and integer weights retained.
\end{proof}

For independent tags \(\alpha,\beta\in S_k\), retain the typed double
\begin{equation}
 M_{\alpha,\beta}^{\epsilon,\eta}
 (\mathbf c,\mathbf r,\mathbf u^+,\mathbf u^-)
 :=R_\beta^\eta(\mathbf r,\mathbf u^-)
   J_\alpha^\epsilon(\mathbf c,\mathbf u^+)
 \in\operatorname{End}(\Sigma_g^{\mathrm{out}}).
 \label{fixed:eq-global-double-recalled}
\end{equation}
Its already proved total weight and match data are
\begin{equation}
 \begin{aligned}
 \mathcal M:=\mathcal M(\epsilon,\eta)&=\{i\in[k]:\epsilon_i=\eta_i\},
 & b:=b(\epsilon,\eta)&=|\mathcal M|,\\
 N&=\sum_{i=1}^k
   (c_i+r_i+\epsilon_i u_i^++\eta_i u_i^-).
 \end{aligned}
 \label{fixed:eq-N-b-recalled}
\end{equation}

\begin{corollary}[Exact dagger of the mixed double]
\label{fixed:cor-double-dagger}
One has
\begin{equation}
 \boxed{
 \begin{aligned}
 &\bigl(M_{\alpha,\beta}^{\epsilon,\eta}
 (\mathbf c,\mathbf r,\mathbf u^+,\mathbf u^-)\bigr)^\dagger\\
 &\qquad=
 M_{\beta,\alpha}^{\eta,\epsilon}
 (-\mathbf r,-\mathbf c,-\mathbf u^-,-\mathbf u^+).
 \end{aligned}}
 \tag{DG2}\label{fixed:eq-DG2}
\end{equation}
The transformation sends \(N\) to \(-N\) and leaves \(b\) unchanged.
\end{corollary}

\begin{proof}
Using contravariance and then
\eqref{fixed:eq-DG0}--\eqref{fixed:eq-DG1},
\begin{align*}
 \bigl(R_\beta^\eta J_\alpha^\epsilon\bigr)^\dagger
 &=(J_\alpha^\epsilon)^\dagger(R_\beta^\eta)^\dagger\\
 &=R_\alpha^\epsilon(-\mathbf c,-\mathbf u^+)
   J_\beta^\eta(-\mathbf r,-\mathbf u^-).
\end{align*}
By the definition \eqref{fixed:eq-global-double-recalled}, this last word
is the right side of \eqref{fixed:eq-DG2}: its forward parameter block is
\(( -\mathbf r,-\mathbf u^- )\), and its reverse parameter block is
\(( -\mathbf c,-\mathbf u^+ )\).  The phase pair and the order tags are
therefore exchanged exactly as displayed.  Substitution in
\eqref{fixed:eq-N-b-recalled} gives \(-N\), while equality of the two
phase bits is symmetric, so the match count remains \(b\).
\end{proof}

The symbol \(\dagger\) in this subsection denotes source orientation
reversal only.  None of the three displayed dagger identities is a
Hermitian-adjoint identity in a target theory.

\begin{proof}[Proof of \cref{fixed:thm-main-package}]
 The local phase table and typed interchanges reduce the ordered histories
to the simultaneous trace.  Its geometric decomposition gives the
match-count topology and total weight, after which block reversal gives the
dagger identities.  These steps retain the distinct conclusions of literal
equality, marked diffeomorphism, topological connected sum, and source
orientation reversal.

The common pulled-back chart and its Walker extension are
\cref{fixed:prop-common-walker-extension}.  The localized half-turn,
capping, absorption, and elementary source-reversal statements are
\cref{fixed:prop-halfturn,fixed:prop-capping,fixed:prop-reverse-absorption,fixed:prop-elementary-dagger}.
The four-entry weighted table and the topology distinguishing its matching
entries are \cref{fixed:thm-local-table,fixed:prop-local-topology}.

The separately typed forward and reverse interchanges are
\cref{fixed:thm-interchange}; their spectator corrections are checked in
\cref{fixed:prop-spectator-maslov}.  Literal order independence and
equality-only confluence then follow from
\cref{fixed:cor-order-independence,fixed:prop-coxeter-closure}.  The ordered
history calculation and its comparison with the independently constructed
simultaneous trace are
\cref{fixed:prop-ordered-histories,fixed:prop-simultaneous-traces}.  Finally,
\cref{fixed:lem-double-order-independence,fixed:thm-match-count} give the
order-independent mixed double, its match-count topology, and its first Betti
number, while
\cref{fixed:prop-global-dagger,fixed:cor-double-dagger} give the two block
reversals and the mixed-double reversal.  These results prove the seven
clauses in their stated order.
\end{proof}

\section{Slide data and local positive-slide insertion}
\label{slide:sec-setup}
\label{slide:sec:conventions-local-input}

After all \(k\) labelled handles have been attached, a slide changes the
marking of the completed compression body.  Protected sectors specify where
each local move is defined; their common collars allow the moves to be
inserted simultaneously.  The reference chart is identified with the
terminal fixed-site chart before any slide is made.  That identification
imports no assertion about a moved marking or a face of the slide cube.

\subsection{Protected sectors and completed charts}

Fix
\[
 g\geq1,\qquad s\geq1,\qquad k\geq2s,
\]
and an injective assignment of ordered active pairs
\begin{equation}
 a\longmapsto(i_a,j_a),\qquad a\in[s],
 \label{slide:eq:active-pair-assignment}
\end{equation}
such that the \(2s\) labels \(i_a,j_a\) are all distinct.  On the outgoing
boundary of the reference chart \(\mathfrak C_\varnothing\), write
\(\bar m_t^\varnothing,\bar\ell_t^\varnothing\) for the geometric marked
curves and \(m_t,\ell_t\subset Y\) for their images in the fixed abstract
surface.  These are the rows of the terminal attachment marking from
\cref{common:sec-walker-data}; in particular, they realize
\eqref{common:eq-terminal-homology-splitting} and
\eqref{common:eq-terminal-lagrangian}.  Their one-holed-torus support
collars are pairwise disjoint and are disjoint from the old-region marking.

For each \(a\in[s]\), choose a protected genus-two sector
\(U_a\subset W\) containing exactly the complete marking data at the labels
\(i_a,j_a\).  At a vertex \(A\subseteq[s]\), the actual co-core at label
\(t\) is denoted \(D_t^A\).  The reference sector contains
\(D_{i_a}^\varnothing,D_{j_a}^\varnothing\), the prescribed positive
push-off \(D_{j_a}^{\mathrm{po}}\) of the second co-core, the positive
product-zero-framed slide band, and the dual-longitude band.  It also
contains the complete old and slid cut-cellulations, all site collars, the
outer detector collar with its framed crossing arc, the dual ribbons, and
all signed faces and face pairings.  The sector meets the closure of its
complement in a single interface disk \(E_a\), supplied with a full product
collar.

The closures of the \(U_a\), including every named collar and protected
product neighborhood, are pairwise disjoint.  Moreover, \(U_a\) is disjoint
from the feet, bands, co-cores, marked curves, framing collars, and product
neighborhoods of every label outside \(\{i_a,j_a\}\).  Labels in no active
pair are called \emph{unused}.  Thus, when direction \(a\) is inserted, the
incoming boundary and its collar, the old genus-\(g\) region, every
\(U_b\) with \(b\neq a\), and every unused handle together with a
neighborhood of its complete marking lie in the identity exterior of
\(U_a\).  This is a pointwise separation hypothesis, not merely a
disjointness assertion on homology classes.

For \(A\subseteq[s]\), define \(\mathfrak C_A\) directly: in \(U_b\), use
the complete old marked row if \(b\notin A\) and the complete positively
slid row if \(b\in A\); on the common complement, use the old row.  The
protected closures are disjoint, so these insertions are simultaneous.
This definition never passes through a history of partially attached or
partially slid handles.

Let \(\bar m_t^A,\bar\ell_t^A\) be the actual geometric rows on
\(\partial_+(W,\mathfrak C_A)\), with their orientations, product framings,
and support collars, and let \(D_t^A\) be the actual co-core disk in that
completed marking.  The abstract rows
\(m_t^A,\ell_t^A\subset Y\) are obtained by inserting the corresponding
complete coordinate row in every protected sector.  The outgoing
parameterization is the simultaneous gluing
\begin{equation}
 p_A\colon\partial_+(W,\mathfrak C_A)\longrightarrow Y,
 \qquad
 p_A(\bar m_t^A)=m_t^A,\quad
 p_A(\bar\ell_t^A)=\ell_t^A.
 \label{slide:eq:completed-vertex-parameterization}
\end{equation}
The equalities retain labels, orientations, product framings, and support
collars.  Old and slid local rows agree literally on every full interface
collar and on the common complement, so there is no independent
postcomposition of one local piece of \(p_A\).  The transported support
collars remain pairwise disjoint: the collars within one active sector
belong to its complete local model, distinct protected sectors have
disjoint closures, and every unused collar lies in the common identity
exterior.  The declared vertex Lagrangian is the subspace \(\Lambda_A\)
defined in \eqref{slide:eq:vertex-lagrangian}; its equality with
\(\Lambda\) away from the reference vertex is not assumed here.

\subsection{The terminal/reference-vertex interface}
\label{slide:subsec:fixed-site-input}

The same terminal compression body carries two bookkeeping systems.
Fixed-site notation remembers the attachment history and ends at the state
\(I=[k]\); slide notation starts with all handles present and calls its old
completed marking \(A=\varnothing\).  The following proposition is the
entire interface between those systems.

\begin{proposition}[Terminal/reference-vertex interface]
\label{slide:prop:reference-vertex-interface}
At the reference slide vertex, the completely marked compression body
\((W,\mathfrak C_\varnothing)\colon X\to Y\) is the terminal simultaneous
fixed-site trace.  In particular,
\begin{equation}
 m_t^\varnothing=m_t,\qquad
 \ell_t^\varnothing=\ell_t,\qquad
 \Lambda_\varnothing=\Lambda=\lambda_{[k]}.
 \label{slide:eq:reference-marking-interface}
\end{equation}
The equality of compression bodies retains the endpoint parameterizations,
oriented co-cores, framed rows, signed cut faces and pairings, collars,
ribbons, detector germs, and label data.  The first two displayed
equalities are equalities of embedded oriented product-framed curves in the
fixed surface \(Y\).

Let
\begin{equation}
 \sigma_t^{\mathrm{ref}}
 :=\sigma_{t\mid[k]\setminus\{t\}}
 =T_{m_t}T_{\ell_t}T_{m_t},
 \qquad
 \sigma_{t;\varnothing}
 :=T_{m_t^\varnothing}T_{\ell_t^\varnothing}T_{m_t^\varnothing},
 \label{slide:eq:old-vertex-phase-word}
\end{equation}
where each word is extended by the identity outside its specified
one-holed-torus collar.  Then
\(\sigma_{t;\varnothing}=\sigma_t^{\mathrm{ref}}\) as a supported marked
mapping class.  If \(t_1,\ldots,t_r\) are the labels for which
\(\epsilon_t=1\), in any order, set
\begin{equation}
 \sigma_{\mathrm{ref}}^\epsilon
 :=\sigma_{t_r}^{\mathrm{ref}}\cdots\sigma_{t_1}^{\mathrm{ref}}.
 \label{slide:eq:reference-phase-product}
\end{equation}
This mapping class and the associated Walker cylinder are independent of
the displayed order.  Define \(\sigma_{\mathrm{ref}}^\eta\) by the same
rule using the labels for which \(\eta_t=1\).

Define the directly completed phase-zero reference traces by giving
\((W,\mathfrak C_\varnothing)\) and its literal reverse the weights
\(c_\Sigma\) and \(r_\Sigma\), respectively.  With the slide-state
subscript \(\varnothing\), they satisfy the literal equalities
\begin{align}
 J_\varnothing^0(\mathbf c)
 &=J_{[k]}^0(\mathbf c)
  =J_{\mathrm{sim}}^0(\mathbf c)
   \colon X\longrightarrow Y,
 \label{slide:eq:reference-phasezero-forward}\\
 R_\varnothing^0(\mathbf r)
 &=R_{[k]}^0(\mathbf r)
  =R_{\mathrm{sim}}^0(\mathbf r)
   \colon Y\longrightarrow X.
 \label{slide:eq:reference-phasezero-reverse}
\end{align}
For arbitrary phase vectors, put
\begin{align}
 J_\varnothing^\epsilon(\mathbf c,\mathbf u^+)
 &:=
 C\!\left(\sigma_{\mathrm{ref}}^\epsilon,
          U^+(\epsilon)\right)J_\varnothing^0(\mathbf c),
 \label{slide:eq:old-forward-completed-trace}\\
 R_\varnothing^\eta(\mathbf r,\mathbf u^-)
 &:=
 R_\varnothing^0(\mathbf r)
 C\!\left(\sigma_{\mathrm{ref}}^\eta,
          U^-(\eta)\right).
 \label{slide:eq:old-reverse-completed-trace}
\end{align}
Then
\begin{align}
 J_\varnothing^\epsilon(\mathbf c,\mathbf u^+)
 &=J_{[k]}^\epsilon(\mathbf c,\mathbf u^+)
  =J_{\mathrm{sim}}^\epsilon(\mathbf c,\mathbf u^+),
 \label{slide:eq:reference-full-forward-interface}\\
 R_\varnothing^\eta(\mathbf r,\mathbf u^-)
 &=R_{[k]}^\eta(\mathbf r,\mathbf u^-)
  =R_{\mathrm{sim}}^\eta(\mathbf r,\mathbf u^-).
 \label{slide:eq:reference-full-reverse-interface}
\end{align}
The respective weights are
\(c_\Sigma+U^+(\epsilon)\) and
\(r_\Sigma+U^-(\eta)\).
\end{proposition}

\begin{proof}
 The interface is proved by comparing the two complete gluings piece by
piece: the reference chart uses exactly the terminal old rows on every
protected sector and on the common complement.  Once those rows, collars,
and endpoint parameterizations are identified, the phase words have the same
supported curves as the terminal fixed-site words.  Disjoint supports then
make the phase factors commute and remove the intermediate Walker seams.
The proposition thus transfers the terminal trace at the old vertex only;
slide edges require the local insertion constructed below.

The reference chart uses the complete old row in every protected sector and
the old row on the common complement.  Those are precisely the pieces of the
terminal attachment marking, with the same product coordinates on every
interface collar.  Their simultaneous gluing is therefore the terminal
parameterization, not a parameterization related to it by an unrecorded
postcomposition.  This proves the equality of compression bodies with
complete marking and all the identities in
\eqref{slide:eq:reference-marking-interface}.  The last identity also
follows directly by substituting \(m_t^\varnothing=m_t\) into
\eqref{slide:eq:vertex-lagrangian} and comparing with
\eqref{common:eq-terminal-lagrangian}.

The same equality of framed rows and support collars gives
\(\sigma_{t;\varnothing}=\sigma_t^{\mathrm{ref}}\) in
\eqref{slide:eq:old-vertex-phase-word}.  Distinct phase words have disjoint
supports.  The calculation in
\cref{common:lem-disjoint-phase-cylinders} therefore shows both that their
mapping classes commute and that every Walker correction between them
vanishes.  Hence \eqref{slide:eq:reference-phase-product} is independent of
the chosen order and its labelled cylinders combine to weight
\(U^+(\epsilon)\), or to \(U^-(\eta)\) in the reverse phase product.

At phase zero, the directly completed reference cobordism and the
fixed-site simultaneous trace have the same underlying oriented
compression body (respectively its literal reverse), the same complete
endpoint marking, and the same respective total weights \(c_\Sigma\) and
\(r_\Sigma\).  Thus they are literally the same Walker morphisms, proving
\eqref{slide:eq:reference-phasezero-forward} and
\eqref{slide:eq:reference-phasezero-reverse}.  The simultaneous-trace
clause of \cref{fixed:thm-main-package} identifies these morphisms with
every fixed-site ordered history.  Adding the identical supported phase
words, with the zero corrections just calculated, proves
\eqref{slide:eq:reference-full-forward-interface} and
\eqref{slide:eq:reference-full-reverse-interface}, including the stated
weights.
\end{proof}

The proposition transfers only the reference marking, the terminal
fixed-site phase words, the label-attached weights, and the completed
terminal traces.  It transfers no word at \(A\neq\varnothing\), no slide
edge or inverse, no edge conjugacy, no Walker seam across an edge, no
two-face, and no finite slide-order conclusion.

\subsection{Local-model identification and supported insertion}
\label{slide:subsec-model-identification}
\label{slide:subsec:local-model-identification}

We now specify the geometric input for one positive edge.  For every
\(a\in[s]\), fix orientation-preserving product coordinate identifications
that preserve the complete marking,
\begin{align}
 \chi_a^-\colon
 (U_a,E_a,\text{old local data})
 &\longrightarrow
 (U_\gamma,E_\gamma,\text{old local data}),
 \label{slide:eq:source-local-chart}\\
 \chi_a^+\colon
 (U_a,E_a,\text{slid local data})
 &\longrightarrow
 (U_\gamma^\gamma,E_\gamma,\text{slid local data}).
 \label{slide:eq:target-local-chart}
\end{align}
They use the same product coordinates on \(E_a\) and its full collar.
Under this dictionary, the local labels \(1,2\) correspond respectively to
\(i_a,j_a\), and \(D_{j_a}^{\mathrm{po}}\) corresponds to the local
\(D_2^{\mathrm{po}}\).  The positive band, dual band, cut balls, complete
cellulation, signed faces and face pairings, co-core orientations, dual
ribbons, detector, product framings, and every collar germ also agree with
their local-model counterparts.

\begin{lemma}[Local-model identification and identity extension]
\label{slide:lem:local-model-identification}
Let
\(F_\gamma\colon U_\gamma\to U_\gamma^\gamma\) be the complete-marked
positive-slide representative constructed in
\cite[Theorem~2.2 and Appendix~F]{CompleteMarkedPentagons2026}.  Then
\begin{equation}
 f_a:=(\chi_a^+)^{-1}F_\gamma\chi_a^-
 \colon U_a\longrightarrow U_a
 \label{slide:eq:transported-local-map}
\end{equation}
has the coordinate-identity product germ on the full collar of \(E_a\).
The piecewise formula
\begin{equation}
 \widehat F_a(x)=
 \begin{cases}
  f_a(x),&x\in\operatorname{int}(U_a),\\
  x,&x\in W\setminus\operatorname{int}(U_a)
 \end{cases}
 \label{slide:eq:supported-ambient-map}
\end{equation}
defines a smooth orientation-preserving diffeomorphism of \(W\), with a
smooth inverse, supported in \(U_a\).  It is the identity on the incoming
boundary and its collar, the old genus-\(g\) region, every
\(U_b\) with \(b\neq a\), every unused handle, and a neighborhood of all
corresponding complete marking data.
\end{lemma}

\begin{proof}
 The local model supplies a map preserving the complete marking, not merely an underlying
diffeomorphism.  Transport through the two collar-preserving charts gives a
map with the identity germ needed for the piecewise formula to glue smoothly.
The support-separation hypotheses then extend that local map to all of \(W\)
while fixing every other marked sector, so the same supported map can be
reused at each slide state; only the typed boundary transition changes
with \(A\).

The cited Appendix~F constructs both \(F_\gamma\) and its inverse with the
coordinate-identity germ on a full interface collar, while preserving every
item in the preceding dictionary.  Transport through
\eqref{slide:eq:source-local-chart}--
\eqref{slide:eq:target-local-chart} preserves that germ.  Consequently the
two branches in \eqref{slide:eq:supported-ambient-map}, and separately the
two inverse branches, agree on an open product neighborhood with all
derivatives.  They glue to mutually inverse smooth maps, and both branches
have positive orientation sign.  The pointwise fixation statement follows
from the separation hypotheses: the incoming boundary and collar, the old
region, every other protected sector, and every unused site lie, together
with neighborhoods of their complete markings, in the identity exterior.
\end{proof}

For \(A\subseteq[s]\) and \(a\notin A\), use the same ambient map at every
source vertex and define
\begin{equation}
 F_{a\mid A}:=\widehat F_a
 \colon(W,\mathfrak C_A)\longrightarrow
 (W,\mathfrak C_{A\cup\{a\}}).
 \label{slide:eq:completed-edge-map}
\end{equation}
Inside \(U_a\), complete local transport carries the old row to the slid
row; outside \(U_a\), every row is fixed pointwise.  Hence
\eqref{slide:eq:completed-edge-map} has the displayed source and target
types.  Its formula is independent of \(A\), since all already-slid sectors
are disjoint from its support.  Define the outgoing transition and its
weight-zero Walker lift by
\begin{equation}
 h_{a\mid A}
 :=p_{A\cup\{a\}}\circ
   (F_{a\mid A}|_{\partial_+W})\circ p_A^{-1},
 \qquad
 H_{a\mid A}:=C(h_{a\mid A},0).
 \label{slide:eq:edge-transition-cylinder}
\end{equation}
Both endpoint parameterizations are part of this type.  The zero is part of
the definition; a cylinder of another weight is not a slide edge here.

The transport also retains the residual-factor tests attached to the chosen
local representative.  A meridian-twist postfactor would change the winding
of a transported dual ribbon, while the prescribed ribbon row has winding
zero.  A separating twist about the outer collar would change the full turn
number of the framed detector crossing, while the transported detector has
turn zero.  After cutting along the two active co-cores, any remaining
cell-fixing postfactor fixes every vertex and edge of the complete
cellulation and the boundary of each disk or rectangular two-cell.
Cellwise Alexander isotopies, paired across the signed faces, make that
postfactor topologically isotopic to the identity relative to the complete
cellular marking.  This topological statement does not assert
smooth-relative uniqueness.  The smooth edge used here is the particular
representative transported in
\eqref{slide:eq:transported-local-map}.  Its calibration uses the ribbons,
detector, collars, and complete cellulation; it is not inferred from the
four homology formulas proved later.

The citation in \cref{slide:lem:local-model-identification} supplies one local
geometric representative in a complete genus-two model, with its
residual-factor calibration.  Transport through the two product-coordinate
identifications retains its identity on the full interface collar; the
separation and identity-exterior hypotheses then give the spectator fixation
proved above.  These are the inputs to the completed edge.  Walker equality,
phase and weight identities, insertion for arbitrary spectators, and
compatibility between slides are not supplied by that citation.  The
homology action, common Lagrangian, edge covariance, squares, and finite
closure are established in the subsequent sections from the chosen edge.

\section{Completed vertices, homology, and phase-zero covariance}
\label{slide:sec:vertices-homology-phasezero}

The supported representatives of \cref{slide:sec-setup} must fit together
as maps of one global marked boundary.  The completed charts
\(\mathfrak C_A\), their outgoing parameterizations \(p_A\), and the edge
maps \(F_{a\mid A}\) have already been defined.  We now check that their
meridian and longitude rows glue with the complete marking intact.  This
geometric check makes the subsequent homology action meaningful and supplies
the common rational Lagrangian that controls the Walker seams.

First glue the selected local rows to the common complement, so that each
vertex is represented by one boundary with complete marking rather than by
independent sector choices.  Next compare the meridian spans of adjacent
vertices and compute the integral homology action of an edge, including its
dual-longitude correction.  The actual inverse is then distinguished from a
mere coordinate rewrite, after which the common Lagrangian and the
phase-zero Walker identities follow.  The order is essential: the homology
formulas record the already constructed marked maps; they do not replace the
gluing and marking argument.

\subsection{Compatible vertex rows and the common Lagrangian}

Recall that \(\bar m_t^A,\bar\ell_t^A\) are the geometric curves on the
outgoing boundary of \((W,\mathfrak C_A)\), whereas
\(m_t^A,\ell_t^A\subset Y\) are their counterparts in the fixed abstract
surface.

\begin{proposition}[Compatible completed-vertex rows]
\label{slide:prop:compatible-vertex-rows}
For every subset \(A\subseteq[s]\), the sector and complement rows defining
\(p_A\) glue smoothly and orientation-preservingly, and
\begin{equation}
 p_A(\bar m_t^A)=m_t^A,
 \qquad
 p_A(\bar\ell_t^A)=\ell_t^A
 \quad (1\leq t\leq k),
 \label{slide:eq:completed-vertex-marking-row}
\end{equation}
with labels, orientations, product framings, and support collars retained.
There is no independent postcomposition of an individual glued row.  Moreover,
the vertex Lagrangian from \eqref{slide:eq:vertex-lagrangian} satisfies
\begin{equation}
 \boxed{\Lambda_A=\Lambda}
 \qquad (A\subseteq[s])
 \label{slide:eq:vertex-lagrangian-equality}
\end{equation}
as a subspace of the one fixed group \(H_1(Y;\mathbb Q)\).
\end{proposition}

\begin{proof}
 Choose the old or slid complete row in each protected sector and glue it to
the unchanged complement through the common product collars.  Disjoint
collars make this a simultaneous global marking rather than a collection of
independent choices.  The homology calculation then compares the old and
slid meridian spans in each active handle, which proves equality of the
vertex Lagrangians in the one fixed homology group.

In each protected sector, choose the complete old row or the complete slid
row according as the sector label lies outside or inside \(A\).  The two
coordinate identifications in
\eqref{slide:eq:source-local-chart}--\eqref{slide:eq:target-local-chart} use the same
product coordinates on the entire interface collar.  Both local rows agree
there, as smooth product germs, with the common complement row.  Distinct
closed sector collars are disjoint, so no triple-overlap compatibility
condition occurs.  The selected local rows therefore glue to one smooth
global parameterization.  Every piece preserves orientation, and the pieces
agree on their overlaps; hence the glued map does as well.  The construction
retains every oriented framed support collar and gives
\eqref{slide:eq:completed-vertex-marking-row}.  Since this simultaneous gluing is
the definition of \(p_A\), it leaves no further postcomposition choice.

It remains to compare meridian spans.  If \(b\notin A\), the sector
meridians are the old classes \([m_{i_b}]\) and \([m_{j_b}]\).  If
\(b\in A\), the transported positive-slide row gives
\begin{equation}
 [m_{i_b}^A]=[m_{i_b}]+[m_{j_b}],
 \qquad
 [m_{j_b}^A]=[m_{j_b}].
 \label{slide:eq:slid-vertex-meridians}
\end{equation}
Thus the slid meridian plane is contained in the old plane.  The converse
inclusion follows from
\begin{equation}
 [m_{i_b}]=[m_{i_b}^A]-[m_{j_b}^A],
 \qquad
 [m_{j_b}]=[m_{j_b}^A].
 \label{slide:eq:old-meridians-in-slid-row}
\end{equation}
The active pairs use \(2s\) distinct labels, so these calculations lie in
disjoint handle summands.  The old summand \(\lambda_g\) and every unused
meridian line are unchanged.  Taking their direct sum proves both inclusions
in \eqref{slide:eq:vertex-lagrangian-equality}.  This also covers \(k=2s\), when
the sum over unused meridians is empty.
\end{proof}

\subsection{Complete edge marking and integral homology}

The edge transition \(h_{a\mid A}\) and its weight-zero cylinder
\(H_{a\mid A}\) were defined in \eqref{slide:eq:edge-transition-cylinder}.  Their
types include both endpoint parameterizations.

\begin{proposition}[Edge marking, homology, and Lagrangian transport]
\label{slide:prop:edge-homology-lagrangian}
For every \(A\subseteq[s]\) and \(a\notin A\), the boundary transition
transports the actual embedded active rows by
\begin{align}
 h_{a\mid A}(m_{i_a}^A)&=m_{i_a}^{A\cup\{a\}},&
 h_{a\mid A}(\ell_{i_a}^A)&=\ell_{i_a}^{A\cup\{a\}},\notag\\
 h_{a\mid A}(m_{j_a}^A)&=m_{j_a}^{A\cup\{a\}},&
 h_{a\mid A}(\ell_{j_a}^A)&=\ell_{j_a}^{A\cup\{a\}},
 \label{slide:eq:edge-embedded-marking}
\end{align}
with orientations, product framings, ribbons, detector, and support collars
retained.  It fixes the complete marked row of every other label in its
product coordinates.  On integral homology,
\begin{equation}
 \begin{aligned}
 (h_{a\mid A})_*[m_{i_a}^A]
  &=[m_{i_a}^{A\cup\{a\}}]
    =[m_{i_a}^A]+[m_{j_a}^A],&
 (h_{a\mid A})_*[\ell_{i_a}^A]
  &=[\ell_{i_a}^{A\cup\{a\}}]=[\ell_{i_a}^A],\\
 (h_{a\mid A})_*[m_{j_a}^A]
  &=[m_{j_a}^{A\cup\{a\}}]=[m_{j_a}^A],&
 (h_{a\mid A})_*[\ell_{j_a}^A]
  &=[\ell_{j_a}^{A\cup\{a\}}]
    =[\ell_{j_a}^A]-[\ell_{i_a}^A].
 \end{aligned}
 \label{slide:eq:edge-integral-homology}
\end{equation}
For every \(t\notin\{i_a,j_a\}\), including active labels in other sectors
and unused labels,
\begin{equation}
 \begin{aligned}
 (h_{a\mid A})_*[m_t^A]
   &=[m_t^{A\cup\{a\}}]=[m_t^A],\\
 (h_{a\mid A})_*[\ell_t^A]
   &=[\ell_t^{A\cup\{a\}}]=[\ell_t^A].
 \end{aligned}
 \label{slide:eq:edge-spectator-homology}
\end{equation}
The map also fixes the old summand \(H_1(X;\mathbb Z)\) pointwise.

As an actual map from the target marked basis to the source marked basis, its
inverse satisfies
\begin{equation}
 \begin{aligned}
 (h_{a\mid A}^{-1})_*[m_{i_a}^{A\cup\{a\}}]
   &=[m_{i_a}^A],&
 (h_{a\mid A}^{-1})_*[\ell_{i_a}^{A\cup\{a\}}]
   &=[\ell_{i_a}^A],\\
 (h_{a\mid A}^{-1})_*[m_{j_a}^{A\cup\{a\}}]
   &=[m_{j_a}^A],&
 (h_{a\mid A}^{-1})_*[\ell_{j_a}^{A\cup\{a\}}]
   &=[\ell_{j_a}^A].
 \end{aligned}
 \label{slide:eq:actual-edge-inverse}
\end{equation}
By contrast, merely rewriting the source classes in target-vertex coordinates
inside the fixed abstract group gives
\begin{equation}
 \begin{aligned}
 [m_{i_a}^A]
   &=[m_{i_a}^{A\cup\{a\}}]-[m_{j_a}^{A\cup\{a\}}],&
 [\ell_{i_a}^A]
   &=[\ell_{i_a}^{A\cup\{a\}}],\\
 [m_{j_a}^A]
   &=[m_{j_a}^{A\cup\{a\}}],&
 [\ell_{j_a}^A]
   &=[\ell_{j_a}^{A\cup\{a\}}]+[\ell_{i_a}^{A\cup\{a\}}].
 \end{aligned}
 \label{slide:eq:source-in-target-coordinates}
\end{equation}
Equation~\eqref{slide:eq:source-in-target-coordinates} is a coordinate rewrite,
not the action of \((h_{a\mid A}^{-1})_*\).

Finally, \((h_{a\mid A})_*\) is an integral symplectic automorphism, and
\begin{equation}
 \boxed{
 (h_{a\mid A})_*\Lambda_A=\Lambda_{A\cup\{a\}}=\Lambda,
 \qquad
 (h_{a\mid A}^{-1})_*\Lambda=\Lambda.}
 \label{slide:eq:edge-lagrangian-transport}
\end{equation}
\end{proposition}

\paragraph{Supported transport on homology.}
The supported map first identifies the active complete rows and fixes the
spectators.  Its local positive slide gives the meridian shear and the dual
longitude correction; the inverse relations distinguish actual transport
from a mere coordinate rewrite.  The resulting integral symplectic map carries
the common meridian span to the next vertex Lagrangian.

\begin{proof}
By \cref{slide:lem:local-model-identification}, the supported representative
transports the complete local marking in the \(a\)-sector and is the identity
on every other row.  Conjugation by \(p_A\) and \(p_{A\cup\{a\}}\) proves
\eqref{slide:eq:edge-embedded-marking}.  The compatibility of the complete
markings from
\cref{slide:sec-setup}, including the ribbon and detector tests,
ensures that these identities specify the selected relative class and are not
inferred from homology alone.

The positive local slide has the meridian plus sign and the compensating
dual-longitude minus sign.  Transport through the orientation-preserving
coordinates, with the ordered relabelling \(1\mapsto i_a\) and
\(2\mapsto j_a\), gives \eqref{slide:eq:edge-integral-homology}.  No permutation
or orientation reversal of the ordered active pair occurs.  The identity
exterior gives \eqref{slide:eq:edge-spectator-homology} and the pointwise identity
on the old summand.  Applying the actual inverse to the four target marked
classes gives \eqref{slide:eq:actual-edge-inverse}; solving the last equalities in
\eqref{slide:eq:edge-integral-homology} inside the common abstract group instead
gives \eqref{slide:eq:source-in-target-coordinates}.  The resulting change of basis
is unitriangular on the active four-dimensional summand and the identity
elsewhere, hence is an integral automorphism.

To check symplecticity without suppressing signs, abbreviate
\(m_i=m_{i_a}^A\), \(m_j=m_{j_a}^A\),
\(\ell_i=\ell_{i_a}^A\), and \(\ell_j=\ell_{j_a}^A\).  Since
\(a\notin A\), this is the old row in the active sector.  Using
\(m_r\mathbin\cdot\ell_t=\delta_{rt}\), the matching pairings are
\begin{equation}
 (m_i+m_j)\mathbin\cdot\ell_i=1,
 \qquad
 m_j\mathbin\cdot(\ell_j-\ell_i)=1,
 \label{slide:eq:matching-symplectic-pairings}
\end{equation}
and the only nontrivial cross calculation is
\begin{equation}
 (m_i+m_j)\mathbin\cdot(\ell_j-\ell_i)
 =0-1+1-0=0.
 \label{slide:eq:cross-symplectic-pairing}
\end{equation}
The other cross pairing is \(m_j\mathbin\cdot\ell_i=0\); transformed
meridians pair mutually to zero, as do transformed longitudes.  Skew symmetry
and identity on the orthogonal complementary summands complete the integral
symplecticity check.  In particular, the minus sign in the last formula of
\eqref{slide:eq:edge-integral-homology} is forced: a plus sign would make
\eqref{slide:eq:cross-symplectic-pairing} equal to \(2\).

For the forward Lagrangian direction, retaining every summand gives
\begin{align*}
 (h_{a\mid A})_*\Lambda_A
 &=\lambda_g\oplus
   \langle[m_i]+[m_j],[m_j]\rangle_{\mathbb Q}
   \oplus
   \bigoplus_{t\notin\{i_a,j_a\}}
      \langle[m_t^A]\rangle_{\mathbb Q}\\
 &=\lambda_g\oplus
   \langle[m_i],[m_j]\rangle_{\mathbb Q}
   \oplus
   \bigoplus_{t\notin\{i_a,j_a\}}
      \langle[m_t^A]\rangle_{\mathbb Q}
 =\Lambda.
\end{align*}
The transformed active span lies in the old active span, and the reverse
inclusion uses \([m_i]=([m_i]+[m_j])-[m_j]\).  Thus neither inclusion is
implicit.  Proposition~\ref{slide:prop:compatible-vertex-rows} identifies both
endpoint Lagrangians with \(\Lambda\).  For the reverse direction,
\eqref{slide:eq:actual-edge-inverse} maps the two target active meridians to the two
source active meridians and fixes every other meridian line.  This proves the
second equality in \eqref{slide:eq:edge-lagrangian-transport} directly.
\end{proof}

\subsection{Direct phase-zero traces}

For each \(A\subseteq[s]\), let
\(J_A^0(\mathbf 0)\colon X\to Y\) be the completed forward compression body
in the chart \(\mathfrak C_A\), with outgoing parameterization \(p_A\) and
Walker weight zero.  Let
\(R_A^0(\mathbf 0)\colon Y\to X\) be its reverse, again with the completed
endpoint marking and weight zero.  These are direct constructions at the
completed vertex.  They do not factor through partially slid charts or
elementary attachment arrows.

For arbitrary external vectors \(\mathbf c,\mathbf r\in\mathbb Z^k\), set
\begin{equation}
 c_\Sigma=\sum_{t=1}^k c_t,
 \qquad
 r_\Sigma=\sum_{t=1}^k r_t,
 \label{slide:eq:phase-zero-weight-totals}
\end{equation}
and define
\begin{equation}
 \begin{aligned}
 J_A^0(\mathbf c)
   &:=C(\operatorname{id}_Y,c_\Sigma)J_A^0(\mathbf 0),\\
 R_A^0(\mathbf r)
   &:=R_A^0(\mathbf 0)C(\operatorname{id}_Y,r_\Sigma).
 \end{aligned}
 \label{slide:eq:central-phase-zero-traces}
\end{equation}
The coordinates of \(\mathbf c\) and \(\mathbf r\) remain label-attached
external data.  The complete morphisms in \eqref{slide:eq:central-phase-zero-traces}
depend on them only through the totals \(c_\Sigma\) and \(r_\Sigma\); an individual
coordinate cannot be recovered from the resulting morphism.

At the old vertex \(A=\varnothing\), the ordinary cobordisms with complete
marking underlying \eqref{slide:eq:central-phase-zero-traces} agree with the
old-vertex traces established in \cref{fixed:thm-main-package}; the endpoint rows
and the assigned totals \(c_\Sigma\) and \(r_\Sigma\) agree as well.  This comparison uses
only the old completed chart and imports no slid-site word or edge covariance.
We do not use it here to identify a Walker composite before its ordered seam
has been computed.

\subsection{Ordinary forward and reverse covariance}

For a Walker morphism \(M\), write \(\underline M\) for the same completely
marked cobordism with only its integer weight forgotten.

\begin{proposition}[Ordinary phase-zero edge covariance]
\label{slide:prop:ordinary-phase-zero-covariance}
For every \(A\subseteq[s]\), every \(a\notin A\), and all
\(\mathbf c,\mathbf r\in\mathbb Z^k\), one has
\begin{equation}
 \boxed{
 \underline H_{a\mid A}\,\underline J_A^0(\mathbf c)
 =\underline J_{A\cup\{a\}}^0(\mathbf c)}
 \label{slide:eq:forward-phase-zero-ordinary}
\end{equation}
and
\begin{equation}
 \boxed{
 \underline R_{A\cup\{a\}}^0(\mathbf r)\,
 \underline H_{a\mid A}
 =\underline R_A^0(\mathbf r)}.
 \label{slide:eq:reverse-phase-zero-ordinary}
\end{equation}
Both formulas use the same source-to-target cylinder
\(H_{a\mid A}=C(h_{a\mid A},0)\), not a cylinder of its inverse.  These are
ordinary completely marked identities; the ordered Maslov corrections and
the corresponding Walker-weighted identities will be computed separately.
\end{proposition}

\paragraph{Collar collapse and completed vertices.}
Collapse the source-to-target cylinder onto the outgoing collar of the
forward trace and use the parameterization square to identify the resulting
marked cobordism with the directly completed next vertex.  The reverse
identity is checked independently with the inverse ambient map, while the
same source cylinder and its direction are retained.  Forgetting the central
integer isolates this geometric equality; the ordered Walker corrections are
computed only afterward.

\begin{proof}
Write \(f_{a\mid A,+}=F_{a\mid A}|_{\partial_+W}\).  The definition of the
boundary transition is equivalent to
\begin{equation}
 p_{A\cup\{a\}}\circ f_{a\mid A,+}
 =h_{a\mid A}\circ p_A.
 \label{slide:eq:forward-parameterization-square}
\end{equation}
Collapse \(\underline H_{a\mid A}\) onto the outgoing collar of the
compression body representing \(\underline J_A^0(\mathbf c)\).  The exposed
outgoing row is \(h_{a\mid A}\circ p_A\).  By
\eqref{slide:eq:forward-parameterization-square}, and because
\(F_{a\mid A}\) is the identity on \(X\) and its collar, that ambient map is
an isomorphism from the collapsed representative to the directly completed
compression body at \(A\cup\{a\}\).  It matches both endpoint
parameterizations and every component of the complete marking.  Forgetting
the central integer makes the same argument valid for every \(\mathbf c\),
which proves \eqref{slide:eq:forward-phase-zero-ordinary}.  The occurrence of
\(h_{a\mid A}\), rather than its inverse, is forced by the source-to-target
direction in \eqref{slide:eq:forward-parameterization-square}.

The reverse equality is typed independently.  Reverse the orientations and
the endpoint roles, and use the orientation-preserving map
\begin{equation}
 \overline{F_{a\mid A}^{-1}}\colon
 \overline{(W,\mathfrak C_{A\cup\{a\}})}
 \longrightarrow
 \overline{(W,\mathfrak C_A)}.
 \label{slide:eq:reversed-edge-inverse}
\end{equation}
It is the identity on the common boundary \(X\) and its collar.  Collapsing
\(\underline H_{a\mid A}\) against the incoming collar of the reverse
compression body at \(A\cup\{a\}\) exposes
\(h_{a\mid A}^{-1}\circ p_{A\cup\{a\}}\).  Rearranging
\eqref{slide:eq:forward-parameterization-square} gives
\begin{equation}
 p_A\circ f_{a\mid A,+}^{-1}
 =h_{a\mid A}^{-1}\circ p_{A\cup\{a\}}.
 \label{slide:eq:reverse-parameterization-square}
\end{equation}
Consequently \(\overline{F_{a\mid A}^{-1}}\) identifies the collapsed
composite with the reverse completed compression body at \(A\), retaining
both endpoint rows and the complete marking.  Again the underline removes
the central integer and nothing else, so the argument holds for every
\(\mathbf r\).  This proves \eqref{slide:eq:reverse-phase-zero-ordinary}.  The
inverse in \eqref{slide:eq:reverse-parameterization-square} comes from the incoming
collapse of the same \(h_{a\mid A}\)-cylinder; it does not change that
cylinder to \(C(h_{a\mid A}^{-1},0)\).
\end{proof}

The arguments include the single-direction case \(s=1\), retaining all
\(k-2\) spectators; when also \(g=1\) and \(k=2\), they reduce to the local
marking, homology, Lagrangian, and ordinary covariance identities.  For
\(s=2\) and \(s=3\), the same gluing and direct-sum proofs apply sector by
sector, with no extra compatibility choice.  The unused-label sum is empty
when \(k=2s\), while for \(k>2s\) every unused row is fixed pointwise.
Arbitrary positive, zero, and negative coordinates in \(\mathbf c\) and
\(\mathbf r\) are allowed.  Finally, no argument depends on whether active
labels are numerically adjacent: the pairwise-disjoint protected sectors and
the injectivity of \(a\mapsto(i_a,j_a)\) control all supports and direct
summands.

\section{Walker-exact covariance and actual-vertex phases}
\label{slide:sec:phase-walker-covariance}

The phase-zero calculation gives the geometric skeleton.  Here we restore the
integer weights and check that the same transported Lagrangian makes the
Walker corrections agree at every actual vertex and in both directions.

The notation in this half of the paper records a completed slide vertex.
Thus \(S_A^\epsilon\) is the complete phase word at the vertex \(A\); it is
not the fixed-site local cylinder \(S_{i\mid I}\) used in the first half.
The former varies over a Boolean family of completed slides, whereas the
latter records one local phase choice at a fixed handle site.

We now restore the Walker integers that were suppressed in the ordinary
covariance identities of \cref{slide:prop:ordinary-phase-zero-covariance}.  The
calculation uses the common Lagrangian proved in the preceding section:
for every \(A\subseteq[s]\) and every \(a\notin A\),
\begin{equation}
 \Lambda_A=\Lambda,
 \qquad
 (h_{a\mid A})_*\Lambda=\Lambda,
 \qquad
 (h_{a\mid A}^{-1})_*\Lambda=\Lambda.
 \label{slide:eq:walker-common-lagrangian-data}
\end{equation}
The edge cylinder remains
\(H_{a\mid A}=C(h_{a\mid A},0)\); its weight is part of its definition.
All products below are read right-factor first, and each Maslov triple is
written in its composition order before it is simplified.

The common Lagrangian first determines the two phase-zero seam weights.
For nonzero phases, marked conjugacy transports the words built from the
actual curves and support collars at each vertex.  Checking the forward and
reverse Maslov triples separately then gives phase-cylinder covariance,
which combines with the phase-zero identities to give completed-endpoint
covariance.  Thus the weights are computed from the transported marking
data, rather than from an old phase word assigned to a moved vertex.

\subsection{The two phase-zero seams}

\begin{lemma}[Seam Lagrangians and central weights]
\label{slide:lem:phase-zero-seam-data}
At a completed vertex \(A\), the forward compression body transports its
incoming declared Lagrangian to \(\Lambda_A=\Lambda\) on the high boundary,
whereas the reverse compression body inverse-transports its outgoing declared
Lagrangian to the same high-boundary subspace.  For a completely marked
cobordism \(M\) and a displayed boundary copy \(S\), write
\(\lambda_M(S)\) for the induced boundary Lagrangian transported into the
fixed group \(H_1(Y;\mathbb Q)\) through the retained parameterization; on an
oppositely oriented target copy, this uses inverse transport.  On the two
sides of the edge cylinder one has
\begin{equation}
 \lambda_{H_{a\mid A}}(Y)=(h_{a\mid A})_*\Lambda,
 \qquad
 \lambda_{H_{a\mid A}}(\overline Y)
 =(h_{a\mid A}^{-1})_*\Lambda.
 \label{slide:eq:edge-cylinder-seam-lagrangians}
\end{equation}
Consequently, for the totals in
\eqref{slide:eq:phase-zero-weight-totals},
\begin{equation}
 \operatorname{wt}\bigl(J_A^0(\mathbf c)\bigr)=c_\Sigma,
 \qquad
 \operatorname{wt}\bigl(R_A^0(\mathbf r)\bigr)=r_\Sigma.
 \label{slide:eq:phase-zero-central-weights}
\end{equation}
\end{lemma}

\begin{proof}
 First identify both high-boundary Lagrangians with the common meridian span.
Then read the two edge-cylinder seam subspaces from the chosen source and
target parameterizations.  In each composition order the seam has three equal
entries, so the correction vanishes and only the assigned integer total
remains.

The high-boundary kernel of the forward compression body is the old
disk-kernel together with the lines of all actual co-core meridians.  Its
transported Lagrangian is therefore
\[
 \lambda_g\oplus\bigoplus_{t=1}^k
 \langle[m_t^A]\rangle_{\mathbb Q}=\Lambda_A=\Lambda.
\]
Orientation reversal gives the same complete meridian span as the
inverse-trans\-ported high-boundary Lagrangian of the reverse compression body.
These are statements about the directly completed compression bodies.  The
two identities in \eqref{slide:eq:edge-cylinder-seam-lagrangians} follow from the
source parameterization \(\operatorname{id}_Y\) and target parameterization
\(h_{a\mid A}\) of the mapping cylinder.

For the forward central factor in
\eqref{slide:eq:central-phase-zero-traces}, the seam triple in actual product order
is
\[
 (\Lambda,\Lambda,\operatorname{id}_{Y*}^{-1}\Lambda)
 =(\Lambda,\Lambda,\Lambda).
\]
Thus its weight is \(0+c_\Sigma-0=c_\Sigma\).  For the independently typed reverse
central factor, the seam triple is
\[
 (\operatorname{id}_{Y*}\Lambda,\Lambda,\Lambda)
 =(\Lambda,\Lambda,\Lambda),
\]
and its weight is \(r_\Sigma+0-0=r_\Sigma\).  These computations see
\(\mathbf c\) and \(\mathbf r\) only through their totals; their coordinates
remain label-attached external data.
\end{proof}

\begin{proposition}[Weighted phase-zero edge covariance]
\label{slide:prop:phase-zero-walker-covariance}
For every \(A\subseteq[s]\), every \(a\notin A\), and all
\(\mathbf c,\mathbf r\in\mathbb Z^k\), the two ordered corrections are
\begin{equation}
 \boxed{\mu_Y(\Lambda,\Lambda,(h_{a\mid A}^{-1})_*\Lambda)=0}
 \label{slide:eq:forward-phase-zero-walker-correction}
\end{equation}
and
\begin{equation}
 \boxed{\mu_Y((h_{a\mid A})_*\Lambda,\Lambda,\Lambda)=0}.
 \label{slide:eq:reverse-phase-zero-walker-correction}
\end{equation}
They give equalities of completely marked Walker morphisms
\begin{equation}
 \boxed{
 H_{a\mid A}J_A^0(\mathbf c)
 =J_{A\cup\{a\}}^0(\mathbf c)}
 \label{slide:eq:forward-phase-zero-walker-covariance}
\end{equation}
and
\begin{equation}
 \boxed{
 R_{A\cup\{a\}}^0(\mathbf r)H_{a\mid A}
 =R_A^0(\mathbf r)}.
 \label{slide:eq:reverse-phase-zero-walker-covariance}
\end{equation}
The common weights in the two displays are \(c_\Sigma\) and \(r_\Sigma\), respectively.
At \(A=\varnothing\), these phase-zero traces agree with the fixed-site
traces established in \cref{fixed:thm-main-package}, with the same endpoint
markings and totals.  This comparison is made only at the old completed
vertex.
\end{proposition}

\paragraph{The phase-zero collar comparison.}
The phase-zero edge identity is obtained by comparing the exposed outgoing
row after composing with the edge cylinder.  The endpoint parameterization
square makes the ambient maps agree on the complete marking, while the common
Lagrangian data make both ordered Maslov triples vanish.  Forgetting the
central integer is therefore a geometric equality before the Walker weights
are restored.

\begin{proof}
In the forward composite
\(H_{a\mid A}J_A^0(\mathbf c)\), the right factor transports the incoming
Lagrangian to \(\Lambda\), the declared seam Lagrangian is \(\Lambda\), and
the left cylinder inverse-transports its target Lagrangian to
\((h_{a\mid A}^{-1})_*\Lambda\).  This is exactly the ordered triple in
\eqref{slide:eq:forward-phase-zero-walker-correction}.  After its order has been
fixed, \eqref{slide:eq:walker-common-lagrangian-data} identifies the third entry
with \(\Lambda\), so repeated-pair vanishing gives zero.  The composite
weight is therefore
\[
 c_\Sigma+0-\mu_Y(\Lambda,\Lambda,(h_{a\mid A}^{-1})_*\Lambda)=c_\Sigma.
\]
The forward ordinary equality
\eqref{slide:eq:forward-phase-zero-ordinary} retains both endpoint markings, and
the right side has weight \(c_\Sigma\) by
\cref{slide:lem:phase-zero-seam-data}; hence it upgrades to
\eqref{slide:eq:forward-phase-zero-walker-covariance}.

The reverse product is calculated separately.  In
\(R_{A\cup\{a\}}^0(\mathbf r)H_{a\mid A}\), the right cylinder transports
the source Lagrangian to \((h_{a\mid A})_*\Lambda\), the seam Lagrangian is
\(\Lambda\), and the reverse compression body inverse-transports its
low-boundary Lagrangian to \(\Lambda\).  Thus the ordered triple is the one
in \eqref{slide:eq:reverse-phase-zero-walker-correction}; it is not a permutation
of the forward triple.  Once again
\eqref{slide:eq:walker-common-lagrangian-data} and repeated-pair vanishing give
zero, and the weight is
\[
 0+r_\Sigma-\mu_Y((h_{a\mid A})_*\Lambda,\Lambda,\Lambda)=r_\Sigma.
\]
The independently typed ordinary equality
\eqref{slide:eq:reverse-phase-zero-ordinary}, together with the weight of its right
side, proves \eqref{slide:eq:reverse-phase-zero-walker-covariance}.  In both
directions the slide cylinder contributes exactly zero.

At \(A=\varnothing\), the direct completed chart, complete compression
body, endpoint rows, and endpoint parameterizations are those used in the
fixed-site construction.  Its phase-zero theorem identifies every labelled
order with that completed trace and gives weights \(c_\Sigma\) and \(r_\Sigma\).  Equality
of the underlying cobordisms with complete marking and of these integers yields
the stated comparison.  No phase word at a slid vertex is involved.
\end{proof}

\subsection{Phase words from completed markings}

For every completed vertex \(A\) and every label \(t\in[k]\), define the
supported three-twist word from the actual oriented product-framed row at
that vertex:
\begin{equation}
 \sigma_{t;A}:=T_{m_t^A}T_{\ell_t^A}T_{m_t^A},
 \qquad
 \Theta_{t;A}(u):=C(\sigma_{t;A},u).
 \label{slide:eq:actual-vertex-phase-factor}
\end{equation}
It is extended by the identity outside the actual one-holed-torus support
collar of label \(t\).  Thus \(\sigma_{t;A}\) is defined afresh from
\(\mathfrak C_A\), rather than transported from a phase word at a different
vertex.

For \(\epsilon\in\{0,1\}^k\), put
\(I_\epsilon=\{t:\epsilon_t=1\}\).  If
\(\rho=(\rho_1,\ldots,\rho_q)\) is an ordering of \(I_\epsilon\), set
\begin{equation}
 S_{A,\rho}^{\epsilon}(\mathbf u^+)
 :=\Theta_{\rho_q;A}(u_{\rho_q}^+)\cdots
   \Theta_{\rho_1;A}(u_{\rho_1}^+).
 \label{slide:eq:labelled-phase-order-word}
\end{equation}
The labelled pair \((t,u_t^+)\) moves as one unit under an order
replacement.  When \(I_\epsilon\) is empty, the right side means
\(C(\operatorname{id}_Y,0)\).

\begin{proposition}[Supported phase words and completed traces]
\label{slide:prop:endpoint-phase-words}
For every \(A\subseteq[s]\), every
\(\epsilon,\eta\in\{0,1\}^k\), and every
\(\mathbf c,\mathbf r,\mathbf u^+,\mathbf u^-\in\mathbb Z^k\), the word
in \eqref{slide:eq:labelled-phase-order-word} is independent of \(\rho\) as a
Walker morphism.  More precisely,
\begin{equation}
 S_{A,\rho}^{\epsilon}(\mathbf u^+)
 =S_A^\epsilon(\mathbf u^+)
 :=C\!\left(\sigma_A^\epsilon,U^+(\epsilon)\right),
 \label{slide:eq:endpoint-phase-cylinder}
\end{equation}
where
\begin{equation}
 \sigma_A^\epsilon:=\prod_{t\in I_\epsilon}\sigma_{t;A},
 \qquad
 U^+(\epsilon):=\sum_{t\in I_\epsilon}u_t^+,
 \label{slide:eq:endpoint-phase-total}
\end{equation}
and the mapping-class product denotes the common product.  The same
construction, with \(I_\eta:=\{t:\eta_t=1\}\), defines
\(S_A^\eta(\mathbf u^-)=C(\sigma_A^\eta,U^-(\eta))\), including the
empty word, where
\(U^-(\eta)=\sum_{t\in I_\eta}u_t^-\).

Define the completed-endpoint traces by
\begin{equation}
 \begin{aligned}
 J_A^\epsilon(\mathbf c,\mathbf u^+)
 &:=S_A^\epsilon(\mathbf u^+)J_A^0(\mathbf c),\\
 R_A^\eta(\mathbf r,\mathbf u^-)
 &:=R_A^0(\mathbf r)S_A^\eta(\mathbf u^-).
 \end{aligned}
 \label{slide:eq:completed-endpoint-phase-traces}
\end{equation}
Their weights are
\begin{equation}
 \operatorname{wt}(J_A^\epsilon)=c_\Sigma+U^+(\epsilon),
 \qquad
 \operatorname{wt}(R_A^\eta)=r_\Sigma+U^-(\eta).
 \label{slide:eq:completed-endpoint-phase-weights}
\end{equation}
Only at \(A=\varnothing\) do we invoke the assertion that these morphisms
agree with the order-independent full phase composites established in
\cref{fixed:thm-main-package}, with the same labelled parameters.
\end{proposition}

\paragraph{Vertexwise phase words and seam cancellation.}
Build the phase word at the completed vertex from the actual marked
three-twist neighborhoods, not from a word transported from another vertex.
Disjoint supports make adjacent phase factors commute, while the common
meridian Lagrangian makes each ordered Walker seam vanish.  The direct
compression trace can then be joined to the phase word with the same
label-attached weights; only at the old vertex is this construction compared
with the previously established fixed-site word.

\begin{proof}
The support collars of distinct labels are disjoint at every completed
vertex: this holds within a transported two-label sector, between distinct
protected sectors, and between either kind of sector and every unused site.
On the symplectic plane
\[
 P_t^A
 :=\operatorname{span}_{\mathbb Q}
   \{[m_t^A],[\ell_t^A]\}
 \subset H_1(Y;\mathbb Q),
\]
the positive
three-twist convention gives
\begin{equation}
 (\sigma_{t;A})_*[m_t^A]=-[\ell_t^A],
 \qquad
 (\sigma_{t;A})_*[\ell_t^A]=[m_t^A],
 \label{slide:eq:phase-plane-action}
\end{equation}
and both \(\sigma_{t;A}\) and its inverse are the identity on every other
direct summand.

Let \(i\neq j\).  Applying the Walker product law first to the ordered
product \(\Theta_{j;A}(v)\Theta_{i;A}(u)\) gives the correction
\begin{equation}
 \mu_Y((\sigma_{i;A})_*\Lambda,\Lambda,
       (\sigma_{j;A})_*^{-1}\Lambda).
 \label{slide:eq:forward-adjacent-phase-seam}
\end{equation}
On the \(i\)- and \(j\)-planes its triples of lines are, respectively,
\begin{equation}
 (\langle\ell_i^A\rangle,\langle m_i^A\rangle,
   \langle m_i^A\rangle),
 \qquad
 (\langle m_j^A\rangle,\langle m_j^A\rangle,
   \langle\ell_j^A\rangle).
 \label{slide:eq:forward-adjacent-phase-lines}
\end{equation}
Every remaining summand has three equal entries.  Direct-sum additivity and
repeated-pair vanishing make \eqref{slide:eq:forward-adjacent-phase-seam} zero.
The opposite ordered product
\(\Theta_{i;A}(u)\allowbreak\Theta_{j;A}(v)\) has the independently
ordered correction
\begin{equation}
 \mu_Y((\sigma_{j;A})_*\Lambda,\Lambda,
       (\sigma_{i;A})_*^{-1}\Lambda),
 \label{slide:eq:reverse-adjacent-phase-seam}
\end{equation}
whose \(i\)- and \(j\)-plane triples are
\[
 (\langle m_i^A\rangle,\langle m_i^A\rangle,
   \langle\ell_i^A\rangle),
 \qquad
 (\langle\ell_j^A\rangle,\langle m_j^A\rangle,
   \langle m_j^A\rangle).
\]
It vanishes separately.  Since the two marked mapping classes have disjoint
supports, they commute pointwise, and hence
\begin{equation}
 \Theta_{j;A}(v)\Theta_{i;A}(u)
 =C(\sigma_{j;A}\sigma_{i;A},u+v)
 =\Theta_{i;A}(u)\Theta_{j;A}(v).
 \label{slide:eq:adjacent-phase-swap}
\end{equation}

There is no additional correction in a longer word.  Let
\(\kappa=(\kappa_1,\ldots,\kappa_q)\) be an ordered prefix of distinct labels,
put
\[
 K_\kappa:=\{\kappa_1,\ldots,\kappa_q\},
 \qquad
 \sigma_{\kappa;A}
 :=\sigma_{\kappa_q;A}\cdots\sigma_{\kappa_1;A},
\]
and adjoin a new label \(j\notin K_\kappa\).  Its correction is
\[
 \mu_Y((\sigma_{\kappa;A})_*\Lambda,\Lambda,
       (\sigma_{j;A})_*^{-1}\Lambda).
\]
On a plane indexed by \(t\in K_\kappa\) the three lines are
\((\langle\ell_t^A\rangle,\langle m_t^A\rangle,
\langle m_t^A\rangle)\); on the \(j\)-plane they are
\((\langle m_j^A\rangle,\langle m_j^A\rangle,
\langle\ell_j^A\rangle)\); elsewhere they coincide.  It is therefore zero.
Induction followed by finite adjacent replacements proves
\eqref{slide:eq:endpoint-phase-cylinder}, with each weight kept attached to its
label and summed only after the order is fixed.  The same proof applies to
the minus-labelled parameters.

For the forward composite in
\eqref{slide:eq:completed-endpoint-phase-traces}, the ordered internal seam is
\begin{equation}
 \mu_Y(\Lambda,\Lambda,(\sigma_A^\epsilon)_*^{-1}\Lambda)=0,
 \label{slide:eq:forward-phase-trace-seam}
\end{equation}
while the independently typed reverse seam is
\begin{equation}
 \mu_Y((\sigma_A^\eta)_*\Lambda,\Lambda,\Lambda)=0.
 \label{slide:eq:reverse-phase-trace-seam}
\end{equation}
Their repeated pairs, together with
\cref{slide:lem:phase-zero-seam-data}, prove
\eqref{slide:eq:completed-endpoint-phase-weights}.

At the old vertex, each actual curve, framing, and support collar is the
corresponding fixed-site datum, so each
\(\sigma_{t;\varnothing}\) is literally the supported three-twist word used
in \cref{fixed:thm-main-package}.  The direct completed compression
body and its endpoint rows are also the same.  The fixed-site theorem assigns
weights
\(c_\Sigma+U^+(\epsilon)\) and \(r_\Sigma+U^-(\eta)\), exactly as above.  Equality of
the marked cobordisms and Walker integers proves the old-vertex comparison.
This comparison follows the construction of the actual-vertex words and
supplies no word, edge, or covariance statement at a slid vertex.
\end{proof}

\subsection{Complete conjugacy and all-phase covariance}

\begin{proposition}[Phase-cylinder commutation across an edge]
\label{slide:prop:phase-cylinder-commutation}
Let \(A\subseteq[s]\), \(a\notin A\), and \(B=A\cup\{a\}\).  Complete
marking transport gives, for every \(t\in[k]\),
\begin{equation}
 h_{a\mid A}\sigma_{t;A}h_{a\mid A}^{-1}=\sigma_{t;B}
 \label{slide:eq:complete-phase-conjugacy}
\end{equation}
as marked mapping classes with their support collars and product framings.
Consequently,
\begin{equation}
 \boxed{
 H_{a\mid A}S_A^\epsilon(\mathbf u^+)
 =S_B^\epsilon(\mathbf u^+)H_{a\mid A}}
 \label{slide:eq:forward-phase-cylinder-commutation}
\end{equation}
and, with the reverse-trace typing,
\begin{equation}
 \boxed{
 S_B^\eta(\mathbf u^-)H_{a\mid A}
 =H_{a\mid A}S_A^\eta(\mathbf u^-)}.
 \label{slide:eq:reverse-phase-cylinder-commutation}
\end{equation}
Every side of the first equality has weight \(U^+(\epsilon)\), and every
side of the second has weight \(U^-(\eta)\).
\end{proposition}

\paragraph{Naturality of the complete markings.}
Transport the complete meridian, longitude, framing, and support-collar data
through the edge map.  Naturality of the three twists gives the
conjugacy of the marked mapping classes; the two directions are then checked
separately by writing their ordered Maslov triples.  The common Lagrangian
forces the relevant repeated pair, so the edge transports the phase word
without adding a new central weight.

\begin{proof}
An orientation-preserving marked diffeomorphism conjugates a positive\linebreak[4] Dehn
twist about an oriented product-framed curve to the positive twist about the
transported curve.  For \(t=i_a,j_a\),
\cref{slide:prop:edge-homology-lagrangian} transports the actual embedded meridian
and longitude, their framings, and their complete support collars from the
row at \(A\) to the row at \(B\).  For every other label, the supported edge
fixes a neighborhood of the complete marking pointwise.  Applying twist
naturality to all three factors proves
\eqref{slide:eq:complete-phase-conjugacy}; this is framed marking conjugacy, not an
inference from homology.  Multiplication in any of the verified supported
orders gives
\begin{equation}
 h_{a\mid A}\sigma_A^\epsilon
 =\sigma_B^\epsilon h_{a\mid A},
 \qquad
 h_{a\mid A}\sigma_A^\eta
 =\sigma_B^\eta h_{a\mid A}.
 \label{slide:eq:product-phase-conjugacy}
\end{equation}

It remains to compare the Walker integers.  The two corrections in the
forward-typed equality, in the orders in which the factors occur, are
\begin{align}
 \mu_Y((\sigma_A^\epsilon)_*\Lambda,\Lambda,
       (h_{a\mid A}^{-1})_*\Lambda)&=0,
 \label{slide:eq:forward-phase-commutation-left-correction}\\
 \mu_Y((h_{a\mid A})_*\Lambda,\Lambda,
       (\sigma_B^\epsilon)_*^{-1}\Lambda)&=0.
 \label{slide:eq:forward-phase-commutation-right-correction}
\end{align}
The first vanishes because its last two entries agree by
\eqref{slide:eq:walker-common-lagrangian-data}; the second vanishes because its
first two entries agree.  Thus the two sides of
\eqref{slide:eq:forward-phase-cylinder-commutation} are
\begin{align*}
 C(h_{a\mid A},0)C(\sigma_A^\epsilon,U^+(\epsilon))
 &=C(h_{a\mid A}\sigma_A^\epsilon,U^+(\epsilon)),\\
 C(\sigma_B^\epsilon,U^+(\epsilon))C(h_{a\mid A},0)
 &=C(\sigma_B^\epsilon h_{a\mid A},U^+(\epsilon)),
\end{align*}
and \eqref{slide:eq:product-phase-conjugacy} identifies their marked mapping
classes.

For the reverse-trace typing, the two corrections are separately
\begin{align}
 \mu_Y((h_{a\mid A})_*\Lambda,\Lambda,
       (\sigma_B^\eta)_*^{-1}\Lambda)&=0,
 \label{slide:eq:reverse-phase-commutation-left-correction}\\
 \mu_Y((\sigma_A^\eta)_*\Lambda,\Lambda,
       (h_{a\mid A}^{-1})_*\Lambda)&=0.
 \label{slide:eq:reverse-phase-commutation-right-correction}
\end{align}
The first has equal first and second entries, while the second has equal
second and third entries.  These are the corrections for
\(C(\sigma_B^\eta,U^-(\eta))\allowbreak C(h_{a\mid A},0)\) and
\(C(h_{a\mid A},0)\allowbreak C(\sigma_A^\eta,U^-(\eta))\), respectively, in their
actual order.  They vanish independently, and the second equality in
\eqref{slide:eq:product-phase-conjugacy} identifies the marked maps.  This proves
\eqref{slide:eq:reverse-phase-cylinder-commutation} with unchanged phase weight and
zero slide weight.
\end{proof}

\begin{proposition}[All-phase completed-endpoint edge covariance]
\label{slide:prop:all-phase-edge-covariance}
For every \(A\subseteq[s]\), every \(a\notin A\), all
\(\epsilon,\eta\in\{0,1\}^k\), and all
\(\mathbf c,\mathbf r,\mathbf u^+,\mathbf u^-\in\mathbb Z^k\),
\begin{equation}
 \boxed{
 H_{a\mid A}J_A^\epsilon(\mathbf c,\mathbf u^+)
 =J_{A\cup\{a\}}^\epsilon(\mathbf c,\mathbf u^+)}
 \label{slide:eq:all-phase-forward-edge-covariance}
\end{equation}
and
\begin{equation}
 \boxed{
 R_{A\cup\{a\}}^\eta(\mathbf r,\mathbf u^-)
 H_{a\mid A}
 =R_A^\eta(\mathbf r,\mathbf u^-)}.
 \label{slide:eq:all-phase-reverse-edge-covariance}
\end{equation}
Their common weights are, respectively,
\(c_\Sigma+U^+(\epsilon)\) and \(r_\Sigma+U^-(\eta)\).
\end{proposition}

\begin{proof}
 At each vertex, disjoint support collars make the elementary phase maps
commute on the marked surface, so their labelled products depend only on the
active set and their total weight.  The edge carries those phase maps to the
next vertex, and the phase-zero covariance then supplies the completed trace
identity.  The argument keeps the forward and reverse composites separately
typed.

In the displayed calculation below, the fixed arguments
\((\mathbf c,\mathbf r,\mathbf u^+,\mathbf u^-)\) are suppressed from the
symbols \(J\), \(R\), and \(S\), but are unchanged at every equality.
Using the completed-endpoint definition, the forward phase-cylinder
commutation, and then phase-zero covariance gives the typed chain
\begin{align*}
 H_{a\mid A}J_A^\epsilon
 &=H_{a\mid A}S_A^\epsilon J_A^0\\
 &=S_{A\cup\{a\}}^\epsilon H_{a\mid A}J_A^0\\
 &=S_{A\cup\{a\}}^\epsilon J_{A\cup\{a\}}^0
 =J_{A\cup\{a\}}^\epsilon.
\end{align*}
Every step is an equality of Walker morphisms by
\cref{slide:prop:phase-cylinder-commutation,slide:prop:phase-zero-walker-covariance}, so
no correction is suppressed.  Its common weight is
\(c_\Sigma+U^+(\epsilon)\).

The reverse calculation is independently typed:
\begin{align*}
 R_{A\cup\{a\}}^\eta H_{a\mid A}
 &=R_{A\cup\{a\}}^0S_{A\cup\{a\}}^\eta H_{a\mid A}\\
 &=R_{A\cup\{a\}}^0H_{a\mid A}S_A^\eta\\
 &=R_A^0S_A^\eta
 =R_A^\eta,
\end{align*}
with common weight \(r_\Sigma+U^-(\eta)\).  Throughout both calculations the
parameters remain label-indexed.  The resulting complete morphisms retain
only the total base weight and the active phase-weight sum; they neither
transport nor recover an individual summand.
\end{proof}

\section{Literal squares, finite order, and telescoping}
\label{slide:sec:squares-order-closure}

The cube is the point at which local compatibility becomes a global relation.
We first compare the supported maps as smooth maps of the common compression
body, then transport that equality to the outgoing boundary and finally to
Walker cylinders.  The order and telescoping statements are consequences of
that pointwise geometry.

For reference, the edge notation records successive views of one supported
move.  The imported local model \(F_\gamma\) is transported to \(f_a\),
extended by the identity to the ambient map \(\widehat F_a\), and then typed
at its source vertex as \(F_{a\mid A}\).  Its outgoing boundary map is
\(h_{a\mid A}\), and \(H_{a\mid A}=C(h_{a\mid A},0)\) is the corresponding
weight-zero Walker cylinder.  The set \(A\) records which other disjoint
slides have already been completed; it does not change the supported ambient
map in direction \(a\).

We now assemble the pairwise-disjoint edge directions into the finite cube.
The geometric statement comes first.  By
\eqref{slide:eq:completed-edge-map}, every edge in direction \(a\) is represented by
the same ambient map \(\widehat F_a\), independently of the source vertex, and
the closed protected sectors---including their full product collars---are
pairwise disjoint.  We will use these facts to prove equality of the two
smooth composites pointwise on the common compression body.  The outgoing and
Walker squares will then follow from that equality; they are not inferred from
commuting homology matrices.

Throughout the section, composition is right-factor first.  We also retain
the common-Lagrangian identities
\begin{equation}
 (h_{a\mid A})_*\Lambda=\Lambda,
 \qquad
 (h_{a\mid A}^{-1})_*\Lambda=\Lambda
 \label{slide:eq:square-common-lagrangian}
\end{equation}
from \cref{slide:prop:edge-homology-lagrangian}.

\subsection{The pointwise smooth square}

\begin{proposition}[Literal disjoint-support square]
\label{slide:prop:literal-disjoint-square}
Let \(A\subseteq[s]\), and let \(a,b\notin A\) be distinct.  Then, as
literal smooth maps on the common underlying compression body \(W\),
\begin{equation}
 \boxed{
 F_{b\mid A\cup\{a\}}\circ F_{a\mid A}
 =
 F_{a\mid A\cup\{b\}}\circ F_{b\mid A}.}
 \label{slide:eq:literal-disjoint-square}
\end{equation}
Both sides are the map \(\Phi_{a,b}\colon W\to W\) given pointwise by
\begin{equation}
 \Phi_{a,b}(x)=
 \begin{cases}
  \widehat F_a(x),&x\in\operatorname{int}(U_a),\\
  \widehat F_b(x),&x\in\operatorname{int}(U_b),\\
  x,&x\in
  W\setminus\bigl(\operatorname{int}U_a\cup
                   \operatorname{int}U_b\bigr).
 \end{cases}
 \label{slide:eq:common-pointwise-square-map}
\end{equation}
The branches in \eqref{slide:eq:common-pointwise-square-map} agree on full product
neighborhoods of the interfaces.  In particular, \(\Phi_{a,b}\) is smooth,
and \eqref{slide:eq:literal-disjoint-square} is an equality of complete-marked
relative maps from \(\mathfrak C_A\) to
\(\mathfrak C_{A\cup\{a,b\}}\), with every spectator marking fixed.
\end{proposition}

\begin{proof}
 Disjoint supports allow the two fixed ambient maps to be evaluated pointwise:
on the first support only the \(a\)-map acts, on the second only the \(b\)-map
acts, and outside both supports the identity remains.  The full product
collars make these descriptions agree smoothly at the interfaces, yielding a
literal equality of marked maps before any homology or Walker calculation.

The four active labels \(i_a,j_a,i_b,j_b\) are distinct, but the support
hypothesis is stronger than this label condition: the closures of \(U_a\)
and \(U_b\), with every protected neighborhood and full product collar, are
disjoint.  By \cref{slide:lem:local-model-identification}, the map
\(\widehat F_a\) carries \(U_a\) to itself and is the identity on a full
neighborhood of the complement of its support.  The same holds with \(a\)
and \(b\) interchanged.

If \(x\in U_a\), then \(\widehat F_b\) fixes both \(x\) and
\(\widehat F_a(x)\in U_a\).  Hence
\[
 (\widehat F_b\widehat F_a)(x)=\widehat F_a(x)
 =(\widehat F_a\widehat F_b)(x).
\]
The same argument on \(U_b\) gives the common value
\(\widehat F_b(x)\).  Outside the two interiors both maps are the identity.
On an interface collar these descriptions overlap, but the supported map has
the identity product germ on an open neighborhood of the collar.  Thus the
three branches in \eqref{slide:eq:common-pointwise-square-map} agree smoothly, not
merely along the interface disk.

Finally,
\[
 F_{a\mid A}=F_{a\mid A\cup\{b\}}=\widehat F_a,
 \qquad
 F_{b\mid A}=F_{b\mid A\cup\{a\}}=\widehat F_b
\]
as underlying maps.  The two composites therefore equal
\(\Phi_{a,b}\) pointwise.  Each route begins with the same completed source
chart and ends with the same completed target chart.  The literal equality
also retains every label, framing, collar, ribbon, detector, cellulation, and
spectator row carried by the two constituent edges.  No comparison isotopy or
homological uniqueness assertion is used.
\end{proof}

\begin{proposition}[Outgoing square]
\label{slide:prop:outgoing-square}
With the cube-compatible endpoint parameterizations,
\begin{equation}
 \boxed{
 h_{b\mid A\cup\{a\}}h_{a\mid A}
 =
 h_{a\mid A\cup\{b\}}h_{b\mid A}.}
 \label{slide:eq:outgoing-square}
\end{equation}
This is equality of the actual marked outgoing maps on \(Y\), with the
source row \(p_A\) and target row \(p_{A\cup\{a,b\}}\) retained.
\end{proposition}

\begin{proof}
Expanding the left side from \eqref{slide:eq:edge-transition-cylinder} gives
\begin{align*}
 h_{b\mid A\cup\{a\}}h_{a\mid A}
 &=p_{A\cup\{a,b\}}
   \bigl(F_{b\mid A\cup\{a\}}|_{\partial_+W}\bigr)
   p_{A\cup\{a\}}^{-1}
   p_{A\cup\{a\}}
   \bigl(F_{a\mid A}|_{\partial_+W}\bigr)p_A^{-1}\\
 &=p_{A\cup\{a,b\}}
   \bigl((F_{b\mid A\cup\{a\}}F_{a\mid A})
         |_{\partial_+W}\bigr)p_A^{-1}.
\end{align*}
The middle parameterizations cancel literally.  Expanding the other route
gives
\[
 p_{A\cup\{a,b\}}
 \bigl((F_{a\mid A\cup\{b\}}F_{b\mid A})
       |_{\partial_+W}\bigr)p_A^{-1}.
\]
The middle maps agree by \cref{slide:prop:literal-disjoint-square}, which proves
\eqref{slide:eq:outgoing-square}.  This argument is exactly where the simultaneous,
cube-compatible construction of the rows is needed: an independent
postcomposition of an intermediate \(p_A\) would destroy the literal
cancellation.
\end{proof}

\subsection{The weight-zero Walker square}

The equality of outgoing maps does not by itself determine the Walker
integers.  We therefore calculate the two products separately, in the order
prescribed by \eqref{common:eq-walker-product}.

\begin{lemma}[The two square corrections]
\label{slide:lem:square-walker-corrections}
For the left route through the square, the actual ordered correction is
\begin{equation}
 \mu_Y\!\left(
   (h_{a\mid A})_*\Lambda,
   \Lambda,
   (h_{b\mid A\cup\{a\}}^{-1})_*\Lambda
 \right)
 =\mu_Y(\Lambda,\Lambda,\Lambda)=0.
 \label{slide:eq:left-square-walker-correction}
\end{equation}
For the right route, the separately derived correction is
\begin{equation}
 \mu_Y\!\left(
   (h_{b\mid A})_*\Lambda,
   \Lambda,
   (h_{a\mid A\cup\{b\}}^{-1})_*\Lambda
 \right)
 =\mu_Y(\Lambda,\Lambda,\Lambda)=0.
 \label{slide:eq:right-square-walker-correction}
\end{equation}
\end{lemma}

\begin{proof}
 Compute the two routes separately in right-factor-first order: each route
places its image, seam, and inverse-image Lagrangians in its own Maslov
triple, and only then does the common Lagrangian reduce that triple to a
repeated pair.  The right route is not obtained by permuting or reversing the
left calculation; these two independent zero corrections are the input to
the literal Walker square.

On the left route, the first applied cylinder is \(H_{a\mid A}\) and the
second is \(H_{b\mid A\cup\{a\}}\).  Walker multiplication therefore puts
the image through the first map in the first Maslov slot, the declared seam
Lagrangian in the second slot, and the inverse image through the second map
in the third slot.  This gives the ordered triple in
\eqref{slide:eq:left-square-walker-correction} before simplification.  Applying
\eqref{slide:eq:square-common-lagrangian} to the two source-state-tagged edges
turns it into \((\Lambda,\Lambda,\Lambda)\), whose Maslov index vanishes.

On the right route, the first applied cylinder is \(H_{b\mid A}\) and the
second is \(H_{a\mid A\cup\{b\}}\).  A new application of the multiplication
formula gives the triple in \eqref{slide:eq:right-square-walker-correction}.  It is
not obtained by permuting or formally reversing the first calculation.
Equation~\eqref{slide:eq:square-common-lagrangian} again makes all three entries
equal, so this correction also vanishes.
\end{proof}

\begin{proposition}[Literal Walker square]
\label{slide:prop:walker-square}
In the Walker endomorphism set of \((Y,\Lambda)\),
\begin{equation}
 \boxed{
 H_{b\mid A\cup\{a\}}H_{a\mid A}
 =
 H_{a\mid A\cup\{b\}}H_{b\mid A}.}
 \label{slide:eq:walker-square}
\end{equation}
Both composites have actual integer weight zero.
\end{proposition}

\begin{proof}
Every edge cylinder has weight zero by definition.  Hence the two composite
weights are, respectively,
\begin{align*}
 0+0-
 \mu_Y\!\left(
   (h_{a\mid A})_*\Lambda,\Lambda,
   (h_{b\mid A\cup\{a\}}^{-1})_*\Lambda
 \right)&=0,\\
 0+0-
 \mu_Y\!\left(
   (h_{b\mid A})_*\Lambda,\Lambda,
   (h_{a\mid A\cup\{b\}}^{-1})_*\Lambda
 \right)&=0
\end{align*}
by \cref{slide:lem:square-walker-corrections}.  Their underlying marked outgoing
maps agree by \cref{slide:prop:outgoing-square}.  Equality of that map together
with equality of the retained integer is precisely the equality of Walker
cylinders in \eqref{slide:eq:walker-square}; no projectivization or target
evaluation is involved.
\end{proof}

\subsection{Finite order independence}

Let \(\mathfrak S_s\) denote the set of orders of the slide directions.  For
\(\omega=(\omega_1,\ldots,\omega_s)\in\mathfrak S_s\), set
\[
 A_q^\omega:=\{\omega_1,\ldots,\omega_q\},
 \qquad
 A_0^\omega:=\varnothing.
\]
Define the ordered total cylinder and its prefixes by
\begin{equation}
 H_\omega
 :=H_{\omega_s\mid A_{s-1}^\omega}\cdots
   H_{\omega_1\mid\varnothing},
 \qquad
 H_{\omega,\leq q}
 :=H_{\omega_q\mid A_{q-1}^\omega}\cdots
   H_{\omega_1\mid\varnothing},
 \label{slide:eq:ordered-total-cylinder}
\end{equation}
where \(H_{\omega,\leq0}:=C(\operatorname{id}_Y,0)\).  Let
\(\varphi_{\omega,\leq q}\) denote the underlying marked map of
\(H_{\omega,\leq q}\), with
\(\varphi_{\omega,\leq0}=\operatorname{id}_Y\).

\begin{lemma}[Zero weight of every prefix]
\label{slide:lem:prefix-zero-weight}
For every \(\omega\in\mathfrak S_s\) and \(0\leq q\leq s\),
\begin{equation}
 (\varphi_{\omega,\leq q})_*\Lambda=\Lambda,
 \qquad
 H_{\omega,\leq q}=C(\varphi_{\omega,\leq q},0).
 \label{slide:eq:prefix-lagrangian-and-weight}
\end{equation}
In particular, every prefix has Walker weight zero.
\end{lemma}

\begin{proof}
 The prefix induction is typed at every stage: assume the current marked map
preserves the common Lagrangian and has weight zero, then append the next edge
on the left.  The edge’s common-Lagrangian property forces the ordered Walker
triple to be a repeated pair, so the correction stays zero and the induction
retains both assertions.

The assertion is immediate for the empty prefix.  Suppose it holds through
\(q-1\).  The next edge map
\(h_{\omega_q\mid A_{q-1}^\omega}\) preserves \(\Lambda\) by
\eqref{slide:eq:square-common-lagrangian}, so its composite with
\(\varphi_{\omega,\leq q-1}\) does as well.  Before simplification, the Walker
correction for adjoining this edge on the left is
\[
 \mu_Y\!\left(
   (\varphi_{\omega,\leq q-1})_*\Lambda,
   \Lambda,
   (h_{\omega_q\mid A_{q-1}^\omega}^{-1})_*\Lambda
 \right).
\]
The induction hypothesis and \eqref{slide:eq:square-common-lagrangian} reduce this
ordered triple to \((\Lambda,\Lambda,\Lambda)\).  Its index is zero; the old
prefix and the new edge both have weight zero.  This proves
\eqref{slide:eq:prefix-lagrangian-and-weight} at \(q\).
\end{proof}

\begin{proposition}[Order-independent total slide cylinder]
\label{slide:prop:finite-order-independence}
All expressions in \eqref{slide:eq:ordered-total-cylinder} have one common value:
\begin{equation}
 \boxed{H_\omega=:H_{[s]}\qquad(\omega\in\mathfrak S_s).}
 \label{slide:eq:finite-order-independent-cylinder}
\end{equation}
This is literal equality in the Walker category, and the common cylinder has
weight zero.  The subscript \([s]\) records the terminal set of slide
directions; it is not the handle-label set \([k]\).
\end{proposition}

\begin{proof}
 An adjacent interchange is replaced by the already proved literal
weight-zero Walker square.  The reached vertex is the same after the two
factors, so every later tagged edge is unchanged; reducing arbitrary order
words by adjacent inversions then identifies all total cylinders with the
reference order.

First suppose two order words differ by interchanging adjacent entries at
positions \(q,q+1\).  Let \(P\) be the set of the preceding \(q-1\) slide
directions, and call the adjacent entries \(a,b\).  The two affected
right-factor-first fragments are
\[
 H_{b\mid P\cup\{a\}}H_{a\mid P}
 \quad\text{and}\quad
 H_{a\mid P\cup\{b\}}H_{b\mid P}.
\]
They are literally equal by \cref{slide:prop:walker-square}.  After either fragment
has been applied, the reached vertex is \(P\cup\{a,b\}\).  Every later left
factor therefore has the same source-state tag on both sides, and every
earlier right factor is unchanged.  Substitution gives equality of the two
full Walker composites.

Any order can be reduced to \((1,\ldots,s)\) by finitely many adjacent
interchanges: move \(1\) left to the first position, then move \(2\) left
within the remaining suffix, and continue.  The inversion number decreases
at every step, so the procedure terminates.  Repeated substitution of the
literal square equality identifies every \(H_\omega\) with the reference-order
composite, and hence with every other \(H_{\omega'}\).  Taking \(q=s\) in
\cref{slide:lem:prefix-zero-weight} proves that this common value has weight zero.
\end{proof}

The preceding proof uses adjacent replacement only as a method for proving
equality.  The next statement records the resulting Coxeter-shaped closure
without adding swap morphisms to the construction.

\begin{proposition}[Equality-only Coxeter-shaped closure]
\label{slide:prop:equality-only-coxeter-closure}
For an order expression, let \(\tau_q\) mean only the replacement of the
entries in positions \(q,q+1\) by the opposite order, using the literal
Walker equality \eqref{slide:eq:walker-square}.  With \(1\) denoting the unchanged
equality path, the following precisely ranged replacement diagrams close:
\begin{align}
 \tau_q^2&=1
 &&(1\leq q\leq s-1),
 \label{slide:eq:replacement-involution}\\
 \tau_q\tau_r&=\tau_r\tau_q
 &&(1\leq q,r\leq s-1,\ |q-r|>1),
 \label{slide:eq:replacement-distant}\\
 \tau_q\tau_{q+1}\tau_q
 &=\tau_{q+1}\tau_q\tau_{q+1}
 &&(1\leq q\leq s-2).
 \label{slide:eq:replacement-three-term}
\end{align}
These formulas concern paths of equality substitutions.  There is no mapping
cylinder \(\tau_q\), no retained swap map or comparison isotopy, and no
\(\mathfrak S_s\)-action.
\end{proposition}

\begin{proof}
 Each \(\tau_q\) is only a local equality substitution at the subset tag
determined by the preceding entries.  Involution, distant commutation, and
the three-term relation follow by comparing the resulting order words;
their stated ranges handle the low-dimensional cases without introducing a
swap cylinder or a symmetric-group action.

Fix an order expression.  A single \(\tau_q\)-step substitutes
\eqref{slide:eq:walker-square} at the prefix set determined by the entries before
positions \(q,q+1\).

For \eqref{slide:eq:replacement-involution}, the first substitution changes the
adjacent substring \((a,b)\) to \((b,a)\); applying the same literal equality
in the opposite direction returns to \((a,b)\).  This uses neither an inverse
slide nor a cylinder representing \(\tau_q\).

For \eqref{slide:eq:replacement-distant}, the two affected pairs occupy disjoint
positions.  Replacing one pair does not change the set of indices preceding
the other pair; it changes only their order.  Both routes therefore use the
same two square equalities in opposite succession and end at the identical
order expression.

For \eqref{slide:eq:replacement-three-term}, it is enough to display the affected
three consecutive entries.  The two routes are
\[
 (a,b,c)\longmapsto(b,a,c)\longmapsto(b,c,a)
 \longmapsto(c,b,a)
\]
and
\[
 (a,b,c)\longmapsto(a,c,b)\longmapsto(c,a,b)
 \longmapsto(c,b,a).
\]
At every arrow, the entries before the affected pair determine the exact
subset tag, and the two entries are distinct because the word is an order of
\([s]\).  Hence each arrow is an instance of
\eqref{slide:eq:walker-square}, and both replacement routes have the same initial
and terminal Walker expressions.

For \(s=1\), all three families are vacuous.  For \(s=2\), only the
involution family occurs, with \(q=1\); the distant and three-term ranges are
empty.  Thus the displayed ranges introduce no exceptional low-dimensional
case and no action.
\end{proof}

\subsection{Telescoping to the terminal vertex}

\begin{proposition}[Phase-zero and all-phase telescoping]
\label{slide:prop:telescoped-covariance}
For arbitrary base-weight vectors
\(\mathbf c,\mathbf r\in\mathbb Z^k\),
\begin{equation}
 \boxed{
 H_{[s]}J_\varnothing^0(\mathbf c)=J_{[s]}^0(\mathbf c),
 \qquad
 R_{[s]}^0(\mathbf r)H_{[s]}=R_\varnothing^0(\mathbf r).}
 \label{slide:eq:telescoped-phase-zero-covariance}
\end{equation}
For every \(\epsilon,\eta\in\{0,1\}^k\) and arbitrary
\(\mathbf u^+,\mathbf u^-\in\mathbb Z^k\),
\begin{equation}
 \boxed{
 H_{[s]}J_\varnothing^\epsilon(\mathbf c,\mathbf u^+)
 =J_{[s]}^\epsilon(\mathbf c,\mathbf u^+)}
 \label{slide:eq:telescoped-forward-all-phase}
\end{equation}
and
\begin{equation}
 \boxed{
 R_{[s]}^\eta(\mathbf r,\mathbf u^-)H_{[s]}
 =R_\varnothing^\eta(\mathbf r,\mathbf u^-).}
 \label{slide:eq:telescoped-reverse-all-phase}
\end{equation}
The common weights in \eqref{slide:eq:telescoped-phase-zero-covariance} are \(c_\Sigma\)
and \(r_\Sigma\).  Those in \eqref{slide:eq:telescoped-forward-all-phase} and
\eqref{slide:eq:telescoped-reverse-all-phase} are
\(c_\Sigma+U^+(\epsilon)\) and \(r_\Sigma+U^-(\eta)\), respectively.  The vectors remain
label-attached throughout the substitutions; the completed Walker morphisms
retain only the base totals and active phase-weight sums described in
\cref{slide:prop:endpoint-phase-words}.
\end{proposition}

\paragraph{Route replacement and telescoping.}
Choose one order only as a temporary route through the already constructed
edge family.  The phase-zero and all-phase covariance identities replace each
successive edge-plus-trace composite by the trace at the next vertex, while
finite order independence replaces the chosen total edge word by the terminal
one.  Because every replacement is already a Walker equality with its weight
retained, the telescoping changes the endpoint but introduces no new seam
correction.

\begin{proof}
Fix \(\omega\in\mathfrak S_s\), abbreviate \(A_q=A_q^\omega\), and use the
prefixes from \eqref{slide:eq:ordered-total-cylinder}.  For \(1\leq q\leq s\),
the two phase-zero edge equalities of
\cref{slide:prop:phase-zero-walker-covariance} are
\[
 H_{\omega_q\mid A_{q-1}}J_{A_{q-1}}^0(\mathbf c)
 =J_{A_q}^0(\mathbf c),
 \qquad
 R_{A_q}^0(\mathbf r)H_{\omega_q\mid A_{q-1}}
 =R_{A_{q-1}}^0(\mathbf r).
\]
Successive substitution gives
\begin{equation}
 H_{\omega,\leq q}J_\varnothing^0(\mathbf c)
 =J_{A_q}^0(\mathbf c),
 \qquad
 R_{A_q}^0(\mathbf r)H_{\omega,\leq q}
 =R_\varnothing^0(\mathbf r).
 \label{slide:eq:phase-zero-prefix-telescoping}
\end{equation}
At \(q=s\), the reached set is \([s]\), and
\cref{slide:prop:finite-order-independence} replaces
\(H_{\omega,\leq s}\) by \(H_{[s]}\).  This proves
\eqref{slide:eq:telescoped-phase-zero-covariance}.

The all-phase edge identities of \cref{slide:prop:all-phase-edge-covariance} give,
with the same source-state tags,
\[
 H_{\omega_q\mid A_{q-1}}
 J_{A_{q-1}}^\epsilon(\mathbf c,\mathbf u^+)
 =J_{A_q}^\epsilon(\mathbf c,\mathbf u^+)
\]
and
\[
 R_{A_q}^\eta(\mathbf r,\mathbf u^-)
 H_{\omega_q\mid A_{q-1}}
 =R_{A_{q-1}}^\eta(\mathbf r,\mathbf u^-).
\]
The identical finite substitution yields
\[
 H_{\omega,\leq q}J_\varnothing^\epsilon(\mathbf c,\mathbf u^+)
 =J_{A_q}^\epsilon(\mathbf c,\mathbf u^+)
\]
and
\[
 R_{A_q}^\eta(\mathbf r,\mathbf u^-)
 H_{\omega,\leq q}
 =R_\varnothing^\eta(\mathbf r,\mathbf u^-).
\]
Taking \(q=s\) proves
\eqref{slide:eq:telescoped-forward-all-phase}--
\eqref{slide:eq:telescoped-reverse-all-phase}.  Every step is already an equality
of Walker morphisms with its integer weight retained, so telescoping creates
no additional seam correction.  The zero weight of \(H_{[s]}\), together
with the endpoint-weight calculation in
\cref{slide:prop:endpoint-phase-words}, gives the four weights stated above.
\end{proof}

When \(s=1\), there is no two-face and the order statement is tautological;
the telescoped identities reduce to the single-edge covariances.  For
\(s\geq2\), every replacement used above involves distinct directions with
disjoint protected sectors.  Nothing in the argument supplies a relation for
shared-label or overlapping slides, a retained permutation action, or a
general slide sequence outside this fixed finite family.

\paragraph{Assembly of the disjoint cube.}
The final theorem packages the construction in the order forced by its
geometry.  First, the protected local model gives compatible vertices and
supported edge maps with a common Lagrangian.  Second, the phase-zero and
all-phase calculations supply the edge covariances and their Walker weights.
Third, disjoint supports give literal two-faces, while prefix substitutions
and finite route replacement remove order dependence.  Finally, the endpoint
telescoping identities assemble these local equalities into the stated cube
and preserve the theorem's equality-only scope.

\begin{proof}[Proof of
\cref{slide:thm-complete-marked-disjoint-slide-cube}]
The protected-sector construction, reference interface, local-model
identification, and identity extension are established in\newline
\cref{slide:prop:reference-vertex-interface,slide:lem:local-model-identification}.
\Cref{slide:prop:compatible-vertex-rows,slide:prop:edge-homology-lagrangian}
then prove complete compatibility of the vertices and edges, the actual
inverse, the signed integral symplectic formulas, and both directions of the
common-Lagrangian assertion.

Ordinary phase-zero covariance is
\cref{slide:prop:ordinary-phase-zero-covariance}; its two independently
ordered Walker lifts are
\cref{slide:lem:phase-zero-seam-data,slide:prop:phase-zero-walker-covariance}.
The actual-vertex phase words, their fixed-site reference comparison,
conjugacy preserving the complete markings, four phase-cylinder corrections, and all-phase
covariance are proved in
\cref{slide:prop:endpoint-phase-words,slide:prop:phase-cylinder-commutation,slide:prop:all-phase-edge-covariance}.

For two distinct directions,
\cref{slide:prop:literal-disjoint-square,slide:prop:outgoing-square}
establish the pointwise and outgoing squares before
\cref{slide:lem:square-walker-corrections,slide:prop:walker-square}
establish the literal weight-zero Walker square.  The prefix calculation,
finite route replacement, equality-only closure, and endpoint telescoping are
\cref{slide:lem:prefix-zero-weight,slide:prop:finite-order-independence,slide:prop:equality-only-coxeter-closure,slide:prop:telescoped-covariance}.
These results prove the six clauses of the theorem without importing any
several-slide assertion from the two-site companion construction.
\end{proof}

\section{The optional ordinary rootwise scalar}
\label{common:sec-ordinary-scalar}

Only after the source cobordism has been identified do we ask what an
ordinary root-of-unity theory sees.  The source topology determines the scalar
calculation; the target theory is used here as a consequence, not as a
substitute for the geometric coherence proof.

All results through \cref{slide:sec:squares-order-closure} are statements in the
source category.  Only in this section do we apply a target theory.  By
\cref{fixed:thm-main-package}, the order-independent fixed-site double has
the marked source topology
\begin{equation}
 M^{\epsilon,\eta}
 \cong
 C(\operatorname{id}_{\Sigma_g^{\mathrm{out}}},N)
 \mathbin{\#}
 \left(
  \mathop{\#}_{t\in\mathcal M(\epsilon,\eta)}
  (S^1\times S^2,0)
 \right),
 \qquad
 b=\lvert\mathcal M(\epsilon,\eta)\rvert .
 \label{common:eq-source-double-topology}
\end{equation}
The separating spheres and the indexed match set in this formula are proof
witnesses.  Neither is retained as part of the resulting marked cobordism.

Fix an odd prime \(p\geq5\) and a primitive \(p\)-th root \(\zeta_p\).  Set
\begin{equation}
 A_p=-\zeta_p^{(p+1)/2},
 \qquad
 A_p^2=\zeta_p,
 \qquad
 K_p=\mathbb Q(\zeta_p).
 \label{common:eq-ordinary-root-data}
\end{equation}
Choose once and globally a correlated pair
\(D_p^{\mathrm{GM}},\kappa_p\neq0\) in a finite extension
\(\widetilde K_p/K_p\) such that
\begin{equation}
 (D_p^{\mathrm{GM}})^2
 =-\frac{p}{(A_p^2-A_p^{-2})^2},
 \qquad
 \kappa_p^2=A_p^{-6-p(p+1)/2}.
 \label{common:eq-ordinary-normalization}
\end{equation}
This is the ordinary BHMV--Gilmer--Masbaum normalization
\cite{BHMV1995,GilmerMasbaum2007,GilmerMasbaum2013}.  Let \(Z_p\) denote
the normalized ordinary BHMV theory and put
\[
 V_{p,g}^{\mathrm{out}}=Z_p(\Sigma_g^{\mathrm{out}}),
 \qquad
 \widetilde V_{p,g}^{\mathrm{out}}
 =\widetilde K_p\otimes_{K_p}V_{p,g}^{\mathrm{out}}.
\]
In this scalar-extended theory, increasing a Walker weight by one multiplies
the TQFT map by \(\kappa_p\)
\cite[arXiv v3, Section~11, p.~24]{GilmerMasbaum2013}.  The BHMV surgery
normalization gives a factor \(D_p^{\mathrm{GM}}\) for an internal connected
sum with one weight-zero \(S^1\times S^2\)
\cite{BHMV1995,GilmerMasbaum2007}.  The two signed choices belong to one
global normalization and are never selected independently at different
sites.

\Needspace{4\baselineskip}
\begin{corollary}[Optional ordinary scalar]
\label{common:cor-ordinary-scalar}
On \(\widetilde V_{p,g}^{\mathrm{out}}\),
\begin{equation}
 \boxed{
 Z_p(M^{\epsilon,\eta})
 =\kappa_p^N(D_p^{\mathrm{GM}})^b
  \operatorname{id}_{\widetilde V_{p,g}^{\mathrm{out}}}.}
 \label{common:eq-ordinary-scalar}
\end{equation}
This is an ordinary, unrefined, rootwise, scalar-extended conclusion.
\end{corollary}

\begin{proof}
 The geometric theorem first identifies the mixed double as an identity
 cylinder together with the actual matching \(S^1\times S^2\) summands.  The
ordinary functor then evaluates these two topological pieces separately:
Walker weight contributes \(\kappa_p\), while each genuine connected-sum
factor contributes the same globally chosen \(D_p^{\mathrm{GM}}\).  This is
why the exponent \(b\) counts the geometric match set and why the conclusion
remains an optional rootwise scalar rather than a refined state-level result.

Apply the normalized ordinary functor to
\eqref{common:eq-source-double-topology}.  The identity cylinder of weight
\(N\) acts by \(\kappa_p^N\) times the identity for every
\(N\in\mathbb Z\).  The connected-sum rule contributes one copy of the same
globally chosen \(D_p^{\mathrm{GM}}\) for each of the \(b\) actual
\(S^1\times S^2\) factors.  Successive application therefore gives
\((D_p^{\mathrm{GM}})^b\); no sign is selected independently at a site.
Multiplying the two contributions proves the formula.
\end{proof}

\begin{remark}[No refined exponentiation]
\label{common:rem-no-refined-power}
The refined genus-one-to-two scalar factor belongs to a different,
retained-label finite-coefficient theorem.  No input used here constructs
refined carriers in genus at least three, simultaneous refined handle maps,
cross-handle finite covariance, a refined connected-sum rule, or sewing.
Consequently neither \eqref{common:eq-source-double-topology} nor
\eqref{common:eq-ordinary-scalar} implies, defines, or even types a
\(b\)-fold power of such a refined factor.
\end{remark}

\section{Boundary cases, reusable interfaces, and exact nonclaims}
\label{common:sec-scope-boundary}

The final section records how the theorems behave at their parameter
boundaries and which interfaces can safely be reused.  It is a mathematical
scope statement: the nonclaims below prevent the local source relations from
being read as stronger global or operator-level coherence.

\subsection{Quantified boundary cases}

\begin{proposition}[Fixed-site boundary cases]
\label{fixed:prop-boundary-cases}
Theorem~\ref{fixed:thm-main-package} includes \(g=1\), \(k=1\), the all-zero
and all-one phase vectors, complementary phase vectors, empty phase words,
and arbitrary positive, zero, or negative active weights.  If
\(\epsilon=\eta\), then \(b=k\); if
\(\eta=\mathbf1-\epsilon\), where \(\mathbf1=(1,\ldots,1)\), then \(b=0\).
For \(k=1\), the four
preferred-weight entries of the local table are
\((\mathcal D,1,1,\mathcal D)\).
\end{proposition}

\begin{proof}
These cases are direct substitutions in
\[
 b=\#\{t:\epsilon_t=\eta_t\},
 \qquad
 \beta_1(M^{\epsilon,\eta})=2g+b,
\]
and in the four-entry local table.  The proofs of the Walker equalities are
integer identities involving only weight sums and vanishing Maslov
corrections, so zero and negative active coordinates require no separate
convention.
\end{proof}

\begin{proposition}[Slide-cube boundary cases]
\label{slide:prop-boundary-cases}
Theorem~\ref{slide:thm-complete-marked-disjoint-slide-cube} includes
\(g=1\), \(s=1\), \(k=2s\), every unused spectator when \(k>2s\), the
empty phase word, zero and negative base or phase weights, the reference
vertex \(A=\varnothing\), and the terminal vertex \(A=[s]\), without an
additional hypothesis.
\end{proposition}

\begin{proof}
 The slide boundary cases reduce to the already proved one-edge identities when
\(s=1\).  Extra spectators lie in the identity exterior, while zero or negative
weights remain covered by the same integer identities.  The reference and
terminal vertices are constructed directly, and the edge quantifier itself
explains why the terminal vertex has no outgoing edge.

The old summand is used only through \(g\geq1\).  If \(s=1\), there is one
slide order; the assertions involving two distinct directions are vacuous,
whereas order independence and telescoping reduce to the proved one-edge
identities.  If \(k=2s\), the unused-spectator sum is empty.  If \(k>2s\),
the identity exterior fixes every extra site, its complete marking, and its
homology plane pointwise.

For the zero phase assignment, the supported phase product is the
weight-zero identity cylinder, so the all-phase identities reduce literally
to their phase-zero forms.  Every weight calculation is an identity in
\(\mathbb Z\), hence permits zero and negative coordinates.  The completed
construction defines the reference and terminal vertices directly.  Edges
are asserted only for \(a\notin A\), so the terminal vertex has no outgoing
edge, exactly as the quantifiers require.
\end{proof}

\subsection{Input and output interfaces}

The fixed-site part of this paper ends with the completed forward and reverse
traces, their literal order independence, the source-reversal formulas, and
the match-count topology of their double.  These outputs are used at the
reference slide vertex only.  A fixed-site attachment arrow is never renamed
as a slide edge.

The local positive-slide input from
\cite[Theorem~2.2 and Appendix~F]{CompleteMarkedPentagons2026} ends with one
constructed two-site map and
its complete geometric calibration.  The identification in
\cref{slide:subsec-model-identification} transports that map into a supplied
protected sector and verifies that the incoming boundary, old region, other
sectors, and unused handles lie in its identity exterior.  Spectator
insertion is a conclusion of that identification and of the separation
hypotheses; it is not a conclusion of the imported two-site construction.
That construction contributes no phase, Walker-weight, several-slide,
square, or finite-order assertion.

The reusable slide output is precisely the directly completed Boolean family
\(\{\mathfrak C_A\}_{A\subseteq[s]}\), its supported positive edges and
signed integral homology actions, the common Lagrangian, phase-zero and
all-phase Walker covariance, literal disjoint two-faces, and the
order-independent terminal cylinder with its telescoped endpoint identities.
A later application may cite this result only after supplying the same
complete marking and pairwise-disjoint protected-sector hypotheses.

\subsection{Exact nonclaims}

The two main theorems do not assert any of the following:
\begin{enumerate}
\item a negative slide or the opposite band orientation;
\item isotopy independence for arbitrary choices of slide band;
\item shared-label, overlapping, intersecting, or nested slide sectors;
\item a braid relation for overlapping slides;
\item an arbitrary slide sequence, slide groupoid, or higher coherence;
\item a vertex or arrow with only part of a local slide completed;
\item a slide cylinder of nonzero Walker weight;
\item birth, death, cancellation, stabilization, or Cerf relations;
\item a cap-adjoined functor, a cap-absorption statement for a slide edge, or
      any same-fixed-cap absorption beyond the fixed-site identities in
      \cref{fixed:thm-main-package};
\item a realization-kernel, faithfulness, fullness, or completeness theorem;
\item a finite refined carrier or a physical slide operator;
\item unrestricted Heegaard or Reidemeister--Singer descent;
\item a gluing, sewing, monoidal, or TQFT theorem;
\item a closed three-manifold invariant;
\item a WRT comparison; or
\item a comparison with \(\widehat Z\) or with Habiro completion.
\end{enumerate}

The inverse \(F_{a\mid A}^{-1}\) is available only as the literal inverse of
the constructed positive edge, with its stated source and target complete
markings.  It is not an arbitrary negative-band transition.  Likewise, the
adjacent-replacement symbols used in the slide-cube proof name substitutions
of literal Walker equalities between order expressions.  They are not
mapping cylinders, comparison isotopies, retained swap maps, or generators
of a permutation-group action.

The disjoint cube and the overlapping-slide pentagon answer different
coherence questions.  The present square comes from supported maps whose
protected closures are disjoint.  The companion theorem treats a prescribed
overlapping-support configuration.  Neither result, alone or together,
extends the present theorem to shared labels, intersecting bands, or an
unrestricted handleslide calculus.

\subsection{Geometric conclusion}

Within those boundaries, the paper supplies two complete source-level
coherence mechanisms.  At one fixed handle site, doubling reduces to a
match-count calculation and a corresponding Walker-weight identity.  For
pairwise-disjoint slide sectors, the completed vertices form a Boolean
family whose supported maps commute pointwise, whose Walker faces commute
literally, and whose terminal cylinder is independent of the order of the
slides.  These two mechanisms are the reusable geometric output: one controls
local phase choices, and the other controls disjoint global assembly without
replacing the separate overlapping-slide pentagon.

\bibliographystyle{alpha}
\bibliography{references}

@unpublished{Walker1991,
  author = {Walker, Kevin},
  title = {On {Witten}'s 3-Manifold Invariants},
  note = {Preliminary version},
  year = {1991}
}

@book{FarbMargalit2012,
  author = {Farb, Benson and Margalit, Dan},
  title = {A Primer on Mapping Class Groups},
  series = {Princeton Mathematical Series},
  volume = {49},
  publisher = {Princeton University Press},
  address = {Princeton, NJ},
  year = {2012}
}

@article{BHMV1995,
  author = {Blanchet, Christian and Habegger, Nathan and Masbaum, Gregor and Vogel, Pierre},
  title = {Topological Quantum Field Theories Derived from the {Kauffman} Bracket},
  journal = {Topology},
  volume = {34},
  number = {4},
  pages = {883--927},
  year = {1995},
  doi = {10.1016/0040-9383(94)00051-4}
}

@article{GilmerMasbaum2007,
  author = {Gilmer, Patrick M. and Masbaum, Gregor},
  title = {Integral Lattices in {TQFT}},
  journal = {Annales scientifiques de l'\'Ecole Normale Sup\'erieure},
  volume = {40},
  number = {5},
  pages = {815--844},
  year = {2007},
  doi = {10.1016/j.ansens.2007.07.002},
  eprint = {math/0411029},
  archiveprefix = {arXiv}
}

@article{GilmerMasbaum2013,
  author = {Gilmer, Patrick M. and Masbaum, Gregor},
  title = {Maslov Index, Lagrangians, Mapping Class Groups and {TQFT}},
  journal = {Forum Mathematicum},
  volume = {25},
  number = {5},
  pages = {1067--1106},
  year = {2013},
  doi = {10.1515/form.2011.143},
  eprint = {0912.4706v3},
  archiveprefix = {arXiv},
  url = {https://arxiv.org/abs/0912.4706v3}
}

@misc{CompleteMarkedPentagons2026,
	author = {Sun, Hao-Yu},
	title  = {Marked Positive Handleslide Pentagons in
	Compression Bodies: Relative Coherence},
	year   = {2026},
	note   = {Hexagon preprint,
	\href{https://hexagonmath.org/2610.00227v1}
	{hexagon:2610.00227v1}}
}

@article{HatcherThurston1980,
  author = {Hatcher, Allen and Thurston, William},
  title = {A Presentation for the Mapping Class Group of a Closed Orientable Surface},
  journal = {Topology},
  volume = {19},
  number = {3},
  pages = {221--237},
  year = {1980},
  doi = {10.1016/0040-9383(80)90009-9}
}

@article{JuhaszThurstonZemke2021,
  author = {Juh\'{a}sz, Andr\'{a}s and Thurston, Dylan P. and Zemke, Ian},
  title = {Naturality and Mapping Class Groups in Heegaard Floer Homology},
  journal = {Memoirs of the American Mathematical Society},
  volume = {273},
  number = {1338},
  year = {2021},
  doi = {10.1090/memo/1338},
  eprint = {1210.4996v4},
  archiveprefix = {arXiv},
  url = {https://arxiv.org/abs/1210.4996v4}
}

@misc{Qin2025,
  author = {Qianhe Qin},
  title = {Loops of handleslides for sutured diagrams},
  year = {2025},
  eprint = {2508.04042},
  archivePrefix = {arXiv},
  primaryClass = {math.GT},
  note = {Version 1, 6 August 2025},
  url = {https://arxiv.org/abs/2508.04042v1}
}
\end{document}